\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\begin{document}
\title[Terminating sums and analytic primitives]{Analytic primitives, weighted prime dilation and the endpoint of a hypergeometric sum}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\hypersetup{pdftitle={Analytic primitives, weighted prime dilation and the endpoint of a hypergeometric sum},pdfauthor={Vedran Menđušić and Santiago Pineda Montoya}}
\date{30 December 2026}
\begin{abstract}
We characterize the image of a hypergeometric difference operator
of arbitrary rank over a Tate algebra. Finite sums at terminating
parameters cut out its range, with derivatives for repeated parameters.
The inverse preserves the coefficient norm and removes exactly the
rank from the degree at each nonzero integral precision. We apply
the criterion to a dilation of the Vandermonde convolution. Two upper
parameters and the endpoint vary independently. We obtain an exact
formula retaining both boundary binomials and express all coefficients
by regularized multiple harmonic sums. Their analytic projections
recover the algebra of $p$-adic multiple zeta values. A local
obstruction treats every collision pattern with at least two free
parameters in rank at least three. On the full cubic diagonal Dixon's
formula supplies the missing derivative tests. Moving the lower
parameters gives four families of exact identities, including a
fifth power of $p$ for a weighted Dougall sum at $p\ge7$.
For homogeneous forms and polynomial weights, a test using
$O(\log p)$ coefficients gives the classification in every rank
exceeding the index degree by at least three. Besides telescoping
we obtain reflected families and a cubic equal-sum case. We certify this test for all
$78\,496$ primes from $5$ through $1\,000\,000$, including irregular primes. We exclude every upper integer offset greater
than one among nonnegative offsets and treat the remaining endpoint
conditions, including repeated roots. We evaluate the entire
even part of the first double sum in single values. A specialization gives a
direct proof of an all-length supercongruence for central binomial cubes.
At three a separate calculation gives exact valuations and a simple
zero in the first difference. A third digit of Sun's full-sum congruence determines two exceptional residue classes under a unit condition.
\end{abstract}
\maketitle
\tableofcontents
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[main:image]{\ref*{main:image}~image of the operator}
$\cdot$ \hyperref[main:beta]{\ref*{main:beta}~endpoint convolution}.\par\endgroup\medskip

\section{Analytic primitives in arbitrary rank}
The common object is the image of
$\mathcal L_{A,D}\colon Q\mapsto A(Y)Q(Y+1)-D(Y)Q(Y)$
on a restricted power series algebra. The input $f$ can be any
restricted series. A sum enters only when its consecutive differences
give such an $f$. Three questions must be separated. Does $f$ belong
to the image? Can a scalar depending only on the parameters place
a difference of two dilated sums in the image? Does the resulting
primitive contain the factors required by a change of endpoint?
Theorem~\ref{main:image} answers the first question for independent
upper variables, including all collisions within the prescribed
multiplicities. Sections~\ref{sec:weights8} and~\ref{sec:gapthree}
treat dependent homogeneous forms in the second question.
Theorems~\ref{wt:criterion} and~\ref{thm:offsets12} address the last
one. Section~\ref{sec:sparse13} removes the dependence on the
rank from the required prime tests. Corollary~\ref{c:cert16} verifies them through $1\,000\,000$. Theorem~\ref{t:adapt17} bounds the residual tests in terms of runs of irregular indices. For $p\ge11$ a Wronskian
of translates in Theorem~\ref{t:wr15} gives a sufficient gap
$p/6+O(\sqrt p)$ even with irregular indices. Dependence of the forms matters. A test proved before
specialization need not remain necessary after specialization.

For a prime $p$ write $v_p(p)=1$. A restricted series over $\Z_p$
has coefficients tending to zero as the total degree tends to infinity.
Angle brackets denote rings of these series. Reduction modulo $p^h$
gives a polynomial. Divisibility by $p^h$ refers to every coefficient.

Consider independent parameters $X,Z$. When does a given restricted
series $f$ admit a restricted primitive $Q$ in
\[
 f(X,Z,Y)=(Y+X)(Y+Z)Q(X,Z,Y+1)-Y^2Q(X,Z,Y)?
\]
Multiplication by $(X)_k(Z)_k/(k!)^2$ at $Y=k$ makes the right
side telescope. Here $(X)_k=\prod_{j=0}^{k-1}(X+j)$, with empty
product one. At $X=-m$ and $Z=-n$ the finite sum must vanish.
We prove that these tests suffice. Merging the upper parameters
changes the test from a value to a value and a derivative.

\subsection{The operator in arbitrary rank}
Fix independent variables $\mathbf X=(X_1,\ldots,X_t)$ with
positive multiplicities $e_1+\cdots+e_t=r\ge1$, and a finite list of
auxiliary variables $\mathbf U$. Put
\[
 A(Y)=\prod_{i=1}^t(Y+X_i)^{e_i},\qquad D(Y)=Y D_0(Y),
\]
where $D_0$ is monic of degree $r-1$ in $Y$ with coefficients in
$\Z_p[\mathbf U]$ and total degree at most $r-1$. For instance
$D_0=\prod_{\nu=1}^{r-1}(Y+B_\nu-1)$ allows arbitrary lower
parameters $B_\nu$. Define
\[
 \mathcal L Q=A(Y)Q(Y+1)-D(Y)Q(Y),\qquad
 \mathcal M_m f=\sum_{k=0}^m
 \left(\prod_{j=0}^{k-1}A(j)\right)
 \left(\prod_{j=k+1}^{m}D(j)\right) f(k).
\]
Only $Y$ is suppressed in $f(k)$ and $Q(Y)$. Clearing the lower
denominators before specialization allows $D(j)=0$.

\begin{maintheorem}\label{main:image}
In $\Z_p\langle\mathbf X,\mathbf U,Y\rangle$, a series $f$ has
a primitive $Q$ under $\mathcal L$ if and only if
\begin{equation}\label{eq:test}
             A(m)\mid\mathcal M_m f\qquad(m=0,1,2,\ldots).
\end{equation}
The primitive is unique. For every $h\ge1$, $f$ vanishes modulo
$p^h$ if and only if $Q$ does. Otherwise
$\deg(Q\bmod p^h)=\deg(f\bmod p^h)-r$ in total degree.
\end{maintheorem}
The criterion concerns a full family. In Section~\ref{sec:dixon}
the distinction is visible already in rank three. Three independent
variables or two distinct variables do not admit the scalar transfer
of Theorem~\ref{thm:words}. Three equal variables do, with the
factor $\exp(B(3X/2)-3B(X/2))$ from the factorial logarithm
of Section~\ref{sec:three}. A specialization may admit
solutions that do not extend to the parameter space.

\subsection{The application to binomial sums}
For $p\ge5$ and positive integers $a,b,N$ define
\[
 c_k(a)=\frac{(a)_k}{k!},\quad T_N(a,b)=\sum_{0\le k<N}c_k(a)c_k(b),
 \qquad P(a,b)=\frac{\binom{p(a+b)}{pa}}{\binom{a+b}{a}}.
\]
For odd $s\ge3$ use the normalization
\begin{equation}\label{eq:avg}
 L_s=\frac{1}{s-1}\lim_{\ell\to\infty}
 \frac1{p^\ell}\sum_{\substack{1\le i<p^\ell\\p\nmid i}}i^{1-s}.
\end{equation}
We prove convergence below. This is the unit average for
$L_p(s,\omega^{1-s})$ with $\omega$ the Teichm\"uller character,
as in Shapiro \cite[Lemma 4.1]{Shapiro}. Here $\omega$ takes a unit
to the unique $(p-1)$st root of unity congruent to it modulo $p$.

\begin{maintheorem}\label{main:beta}
There is a unique restricted integral $W(X,Z,Y)$ satisfying
\begin{equation}\label{eq:beta}
 P(a,b)T_{pN}(pa,pb)-T_N(a,b)
   =p^3 N^2 c_N(a)c_N(b)\,W(a,b,N)
\end{equation}
for every positive triple. It is symmetric in $X,Z$, has radius
greater than one and satisfies
\[
 W(X,Z,Y)=2L_3(X+Z+Y)+\text{terms of total degree at least three}.
\]
Its coefficients belong to the algebra of regularized harmonic sums
defined in Section~\ref{sec:period}.
\end{maintheorem}
Both binomial factors can contain arbitrarily many powers of $p$.
For $a=b=N=n$ both become $\binom{2n}n/2$. In Section~\ref{sec:application}
this gives a coefficientwise assertion about
$\sum_{k<n}(21k+8)\binom{2k}k^3$. Theorem~\ref{thm:adjoint} identifies the period algebra by
recovering a Frobenius action from the coefficients of these sums.
By Theorem~\ref{thm:hoffman}, Taylor orders one and two already
generate this algebra when the indices after the first run through
words on two letters. Theorem~\ref{thm:affine} allows simultaneous
motion of lower and upper parameters. In particular a single
three-parameter identity explains the derivative cancellations
on the Dixon diagonal. The converse question is whether a
single scalar can work without a classical summation formula.
Corollary~\ref{cor:classificationfive} reduces that question for
homogeneous integer forms to a test at five. Equality of the
first $r-1$ power sums then explains all ranks $r\ge4$ apart
from an additional reflection in rank five. This link to the
ideal Prouhet--Tarry--Escott problem concerns a criterion for
a given pair of lists. Existence of integer solutions in each
rank is a separate question.
Theorems~\ref{thm:weightgap8} and \ref{thm:fiveweight8} show why
a polynomial weight changes this picture. The relevant number is
the difference between the rank and the degree in the summation
index. For difference at least four the failure of proportionality
forces a quadratic quotient, and then a reflection. Theorems~\ref{thm:offset8}
and \ref{thm:digit8} specify which offsets survive and how an
ideal power-sum identity controls the first digit.
Theorem~\ref{thm:parity}
gives a uniform formula in odd weight by reflecting the primitive.
Theorem~\ref{thm:threebeta} handles $p=3$ separately. A zero congruent to $138$ modulo $243$
controls the additional gain after a second dilation.
In Theorem~\ref{thm:sunerror} we turn to the error in the original
congruence. Its exceptional classes come from a quadratic at primes
covered by the unit condition. At $37$ the next test is a cubic with
no root in the residue field.

\subsection{Relation to existing methods}
Gosper's algorithm \cite{Gosper} addresses indefinite summation
by a hypergeometric term. We work in a Tate algebra and retain all
upper parameters. Negative integer parameters, also used in creative
microscoping by Guo and Zudilin \cite{GZ}, give a necessary and
sufficient test here. The application uses Andersen's identity
recorded by Sun \cite[Lemma 4.1]{Sun}. Zhang, Zhang and Wu \cite{ZZW}
study a harmonic refinement of the central binomial sum.
The central cube question in Section~\ref{sec:application} is
due to Zhi-Wei Sun. Zhi-Hong Sun's work on interpolation and
weighted Ramanujan-type sums~\cite{SunI,SunL,SunQ}, the joint
study of local splitting with Li~\cite{LS} and the earlier
multiplier formulas~\cite{PriorMult} concern arithmetic
specializations. Our object in Sections~\ref{sec:gapthree}
and~\ref{sec:alloffsets12} is existence of a restricted scalar
identity in the parameters at every cutoff. A congruence
at one cutoff does not by itself imply such an identity, and
our criterion alone does not evaluate the arithmetic constants
in those congruences. We make no assertion of priority for
individual one-variable congruences.
\section*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[node distance=6mm and 5mm,
 b/.style={draw,rounded corners=2pt,fill=white,
 text width=41mm,align=center,font=\small,minimum height=11mm},
 a/.style={-{Stealth[length=2mm]},draw=urlgreen,thick}]
\node[b](a){Terminating tests\\in every rank};
\node[b,right=of a](b){Factorial logarithm\\on the unit disc};
\node[b,thick,fill=black!5,below=of a](c){Integral primitive\\and degree bound};
\node[b,below=of b](d){Vandermonde\\at negative integers};
\node[b,thick,fill=black!5,below=of c](e){Independent cutoffs\\and parameters};
\node[b,below=of d](f){Regularized\\harmonic sums};
\node[b,thick,fill=black!5,below=of e](g){Central binomial cube\\at every length};
\node[b,below=of f](h){Taylor coefficients\\of every order};
\draw[a](a)--(c);\draw[a](b)--(d);\draw[a](d)--(e);
\draw[a](c)--(e);\draw[a](e)--(g);\draw[a](e)--(f);
\draw[a](f)--(h);\draw[a](g)--(h);
\end{tikzpicture}
\end{center}
Grey boxes mark the main steps. The left path controls integral precision. The right path identifies
the coefficients. Only the second task needs a notion of period.
For the separate gap estimate use the factorial logarithm,
the necessary interval in Lemma~\ref{lem:interval13} and the
short interval of Lemma~\ref{l:band14}. The Wronskian argument
does not require the density input.

\section{Division in a falling factorial basis}\label{sec:divide}
We prove Theorem~\ref{main:image}. Each successive coefficient of
a primitive can be recovered from one new test. The issue is
convergence on the closed polydisc, where dividing by an integer
without a bound would be unsafe.

\subsection{The exact obstruction at the next integer}
Write $E_j(Y)=Y(Y-1)\cdots(Y-j+1)$, $E_0=1$. Changing from powers
to $E_j(Y)$ or $E_j(Y-1)$ and back uses triangular integral matrices
with diagonal one. On restricted series these changes are well
defined by reduction to polynomials at every precision. They preserve
the filtration by total degree.

For a primitive, cancellation in adjacent terms gives
\[
 \mathcal M_m(\mathcal L Q)=
              \left(\prod_{j=0}^m A(j)\right)Q(m+1).
\]
The lower boundary is zero since $D(0)=0$. This proves necessity.
Conversely expand $f=\sum_{j\ge0}f_j E_j(Y)$ and seek
$Q=\sum_{j\ge0}q_j E_j(Y-1)$. For each column one has
\begin{equation}\label{eq:column}
 \mathcal L E_i(Y-1)=
       \big(A(Y)-(Y-i)D_0(Y)\big) E_i(Y).
\end{equation}
The polynomial in parentheses has $Y$-degree at most $r-1$,
total degree at most $r$, and value $A(i)$ at $Y=i$.
Thus the expansion uses only $E_i,\ldots,E_{i+r-1}$.
The coefficient of $E_j$ has parameter degree at most $r+i-j$.

Suppose columns $i<m$ have been subtracted, leaving $g$ with
$g_0=\cdots=g_{m-1}=0$ in the $E$ basis. The tests persist under
subtraction. Since $g(k)=0$ for $k<m$ and $g(m)=m!g_m$,
\[
                A(m)\mid m!\prod_{j<m}A(j)\,g_m.
\]
Expand in $X_i+m$. Modulo this variable the factor preceding $g_m$
is nonzero in a domain, even if $p\mid m!$. Thus the order of
vanishing of $g_m$ in this variable is at least $e_i$. Doing this
for each $i$ shows $A(m)\mid g_m$ integrally, since the translated
variables are independent. Set $q_m=g_m/A(m)$ and use
\eqref{eq:column}. This constructs each coefficient uniquely.
Repeated parameters require vanishing of the Taylor coefficients
of orders $0$ through $e_i-1$ at $X_i=-m$.

\subsection{Convergence and the exact degree loss}
Fix $h\ge1$. If $f$ reduces to zero, all $q_m$ do, since
multiplication by the monic product $A(m)$ is injective over
the polynomial ring modulo $p^h$. Otherwise let
$d=\deg(f\bmod p^h)$. Assume inductively that $\deg q_i\le d-r-i$
after reduction for $i<m$, giving degree $-\infty$ to zero.
The contribution from column $i$ to $g_m$ has degree at most
\[
                 (d-r-i)+(r+i-m)=d-m.
\]
The same bound holds for $f_m$. The top form of $A(m)$ is the
monomial $\prod_i X_i^{e_i}$ with coefficient one. Hence
$\deg q_m\le d-r-m$. This proves $q_m=0\bmod p^h$ as soon as
$m>d-r$. Thus $Q$ is restricted and $\mathcal L Q=f$ since the
identity holds at every precision. Conversely multiplication and
translation in $\mathcal L$ can increase total degree by at most
$r$, proving equality. This finishes the proof.

\begin{corollary}\label{cor:degree}
If each coefficient of $f$ of degree $d$ has valuation at least
$\lambda(d)$ for a nondecreasing function $\lambda$, then every
coefficient of the primitive of degree $d$ has valuation at least
$\lambda(d+r)$. In particular overconvergence is preserved.
\end{corollary}
\begin{proof}
For a nonzero coefficient of valuation $v$ take $h=v+1$.
A term of degree at least $d+r$ of $f$ survives at that precision.
Its valuation lies between $\lambda(d+r)$ and $v$.
\end{proof}

\subsection{Why diagonal values can be insufficient}
At rank two with a repeated variable and $D=Y^2$, take
$f(X,Y)=X+2Y$. For $X=-m$ the test is a scalar multiple of
$\sum_{k=0}^m(2k-m)\binom mk^2=0$ by reversal.
Yet $\mathcal M_0 f=X$ is not divisible by $X^2$,
so this series admits no primitive. With distinct variables,
vanishing at $X=-m$ for all $Z=-n$ suffices for the first factor
by the identity theorem. Symmetry gives the other factor when $f$
is symmetric. The identity theorem on the disc follows by expanding
at an accumulation point and taking the first nonzero term.
Iteration gives uniqueness on a Cartesian product of infinite sets
in $\Z_p$.

A polynomial approximation of degree $d$ modulo $p^h$ also allows
a finite decision procedure over the residue ring. In each column
divide by the monic linear factors of $A(m)$ and check every remainder.
It suffices to do this for $0\le m\le d$. Indeed successful division
has the degree bound just proved, so all later columns and residual
coefficients vanish. This procedure uses the columns directly.
Cancelling $m!$ in the test after reduction could give a false positive.

\section{Three independent variables}\label{sec:three}
We now prove the analytic assertions of Theorem~\ref{main:beta}.
For the rest of the paper $p\ge5$. A series is called overconvergent
if it converges on a polydisc of common radius strictly greater
than one. All constructions below preserve this property.

\subsection{The factorial logarithm}
Write $h_s=\sum_{i=1}^{p-1}i^{-s}$, and let $\Delta g(Y)=g(Y+1)-g(Y)$.
Choose $B(0)=0$ and
\[
 \Delta B(Y)=\sum_{i=1}^{p-1}\log(1+pY/i)
 =\sum_{s\ge1}(-1)^{s-1}p^s h_s Y^s/s .
\]
To see existence, expand $Y^s$ integrally in the falling factorials
of Section~\ref{sec:divide} and replace $E_j$ by $E_{j+1}/(j+1)$.
This is a primitive vanishing at zero. The $s$th term after this
operation has degree at most $s+1$ and valuation at least
\[
 s+v_p(h_s)-v_p(s)-\lfloor\log_p(s+1)\rfloor.
\]
Summing in $\mathbb F_p^\times$ gives $p\mid h_s$ unless
$p-1\mid s$, and pairing $i$ with $p-i$ gives
$2h_1\equiv-p h_2\bmod p^2$. These bounds give valuation at least
three for $s=1,\ldots,6$ (use $5\mid h_5$ when $p=5$).
For $s\ge7$ the lower bound $s-2\log_5(s+1)$ is greater than three
and grows linearly. Thus $B$ is overconvergent and divisible by
$p^3$. A primitive is unique up to a constant by evaluation at integers.
Replacing $i$ by $p-i$ in the product inside the logarithm gives
$\Delta B(-1-Y)=\Delta B(Y)$. Hence $B$ is odd.

Write $b_s=[Y^s]B$. For odd $s\ge3$ differentiation $s-1$ times
and summation at $0,\ldots,p^{\ell-1}-1$ give
\[
 \frac{B^{(s-1)}(p^{\ell-1})-B^{(s-1)}(0)}{p^{\ell-1}}
 =-(s-2)!\frac{p^s}{p^\ell}
        \sum_{\substack{1\le i<p^\ell\\p\nmid i}} i^{1-s}.
\]
The left side tends to $s!b_s$. Thus \eqref{eq:avg} exists and
$b_s=-p^s L_s/s$.

Put $U(X,Y)=\exp(B(X+Y)-B(X)-B(Y))$ and $P(X,Z)=U(X,Z)$.
The exponential converges on a slightly enlarged polydisc since
its argument has coefficient norm at most $p^{-3}$ on the unit
polydisc. For $n\ge0$ direct multiplication gives
\[
 \exp B(n)=\frac{(pn)!}{p^n n!((p-1)!)^n}.
\]
This proves the stated binomial formula for $P$ as well as
$P(-m,-n)P(m,n)=1$.

\subsection{A single block and both terminating faces}
Define
\begin{align*}
 J(X,Z,Y)&=\sum_{i=1}^{p-1}(Y+i/p)^{-2}
       \prod_{j=1}^{i-1}\left(1+\frac{X}{Y+j/p}\right)
                         \left(1+\frac{Z}{Y+j/p}\right),\\
 F(X,Z,Y)&=P(X,Z)U(X,Y)U(Z,Y),\\
 f(X,Z,Y)&=F(X,Z,Y)\{1+(X+Y)(Z+Y)J(X,Z,Y)\}-1 .
\end{align*}
The series $J$ is overconvergent and divisible by $p^3$.
Indeed modulo $p^3$ only $p^2h_2$ remains, which vanishes.
Thus $p^3\mid f$. Separating multiples of $p$ in the rising
factorial yields for $k\ge0$ and $1\le i<p$
\[
 c_{pk}(pX)=c_k(X)U(X,k),\qquad
 c_{pk+i}(pX)=c_{pk}(pX)\frac{X+k}{k+i/p}
        \prod_{j=1}^{i-1}\left(1+\frac X{k+j/p}\right).
\]
The first equality follows for positive integers by the preceding
factorial formula and hence everywhere by continuity. The second
is a product identity also at zeros. Consequently
\begin{equation}\label{eq:block}
 c_k(X)c_k(Z) f(X,Z,k)
  =P(X,Z)\sum_{i=0}^{p-1}c_{pk+i}(pX)c_{pk+i}(pZ)-c_k(X)c_k(Z).
\end{equation}

At $X=-m,\ Z=-n$, $m,n\ge0$, sum from $k=0$ to $m$.
Since $c_k(-m)=(-1)^k\binom mk$, the right side is
\[
 P(-m,-n)\binom{pm+pn}{pm}-\binom{m+n}m=0.
\]
Here the terms beyond $pm$ vanish and both convolutions follow
by extracting the coefficient of $t^m$ in $(1+t)^m(1+t)^n$ or its
dilated version. With $D=Y^2$ the left side multiplied by $(m!)^2$
is $\mathcal M_m f(-m,-n)$. Varying $n$ proves divisibility by
$X+m$. Interchanging $X,Z$ proves divisibility by $Z+m$ and hence
by their product. Theorem~\ref{main:image} and
Corollary~\ref{cor:degree} give a unique overconvergent integral
$Q=p^3W$ with $\mathcal LQ=f$. It is symmetric by uniqueness.
Sum \eqref{eq:block} for $0\le k<N$ and use
\[
 (X+k)(Z+k)c_k(X)c_k(Z)=(k+1)^2c_{k+1}(X)c_{k+1}(Z).
\]
The surviving endpoint proves \eqref{eq:beta}. The formula on
positive triples determines $W$ by the identity theorem.

\subsection{The first nonzero terms}
The equation on the face $Y=-X$ reads
\begin{equation}\label{eq:face}
 -X^2Q(X,Z,-X)=\exp(B(Z+X)+B(Z-X)-2B(Z))-1 .
\end{equation}
Its first terms give zero constant, linear term $-6b_3 Z$ and
zero quadratic on this face. The other face interchanges $X,Z$.
At $X=Z=0$ we have $\Delta Q(0,0,Y)=-\Delta B''(Y)$ by the formula
for $J$. Both primitives vanish at zero, so $Q(0,0,Y)=-B''(Y)$.
Thus the linear term is $-6b_3(X+Z+Y)$. A quadratic vanishing
on both faces is a multiple of $(X+Y)(Z+Y)$, and its $Y^2$
coefficient is zero by oddness of $B$. This proves the asserted
expansion after division by $p^3$.

\begin{proposition}\label{prop:cubic}
Writing $Q^{[j]}$ for the part of total degree $j$, one has
\begin{align*}
 Q^{[3]}=-b_5\big(&20(X^3+Z^3)+\tfrac{55}2 XZ(X+Z)\\
        &+\{\tfrac{55}2(X^2+Z^2)+45XZ\}Y
           +\tfrac{55}2(X+Z)Y^2+20Y^3\big).
\end{align*}
\end{proposition}
\begin{proof}
We first compute on $X=Z=x$. Suppress the repeated parameters,
writing $q(y),F(y),J(y)$ for the restrictions of $Q,F,J$.
Set $z=-x-y$ and $T(y)=F(y)J(y)$. Oddness gives $F(z)=F(y)$.
Also $T(z)=T(y-1)$. Indeed put $u_j=p(x+y-1)+j$ and
$v_j=p(y-1)+j$. The ratio $F(y)/F(y-1)$ is $\prod_{j=1}^{p-1}(u_j/v_j)^2$.
Changing $i$ to $p-i$ in $J(z)$ gives
$\sum_i p^2 u_i^{-2}\prod_{j>i}(v_j/u_j)^2$.
Multiplication by that ratio yields $J(y-1)$.

Subtract the two difference equations at $y,z$. The result is
$\mathcal L(q(y)+q(z+1)-T(y-1))=0$ with repeated parameter $x$.
Injectivity gives $q(y+1)+q(z)=T(y)$ and therefore
\[
 y^2q(y)+(x+y)^2q(-x-y)=1-F(y).
\]
In degree five the right member equals
$-b_5\{30x^5+2((x+y)^5-x^5-y^5)\}$.
Write the cubic of $q$ as $a x^3+b x^2y+cxy^2-20b_5y^3$.
The coefficients of $xy^4,x^4y,x^5$ give respectively
\[
 2c=-110b_5,\qquad 2a-3b+4c=-110b_5,\qquad a-b+c=-50b_5.
\]
Thus $(a,b,c)=(-95,-100,-55)b_5$.
The proposed polynomial restricts to this cubic and has restriction
$-b_5(20Z^3+10X^2 Z)$ on $Y=-X$ by \eqref{eq:face}.
Symmetry gives the other face. Any discrepancy is divisible
by $(Y+X)(Y+Z)$ and by $(X-Z)^2$ since it is symmetric and
zero on $X=Z$. Their product has degree four, which proves uniqueness.
\end{proof}
This determines the cubic before imposing any relation between
the cutoff and the parameters. To compute arbitrary orders we
next separate the terms at indices divisible by $p$.

\section{The periods of the convolution}\label{sec:period}
We use the word period for a specified class of coefficients at
a fixed prime. No comparison with a motivic period ring is assumed.
The analogy with the algebra of harmonic sums studied by Rosen
\cite{Rosen} and Jarossay \cite{Jar} concerns products and removal of
singular indices. Furusho and Jarossay \cite{FJ} give a formula for
$p$-adic multiple zeta values using binomial multiple harmonic sums.
Our comparison in Theorem~\ref{thm:adjoint} goes in both directions.
It first extracts coefficients of the adjoint Frobenius action
and then reconstructs the normalized associator.

\subsection{An analytic part of an ordered sum}
For a word $I=(i_1,\ldots,i_d)$ of positive integers and an integer
$N\ge1$ write
\[
 H_I(N)=\sum_{0<n_1<\cdots<n_d<N}\prod_{j=1}^d n_j^{-i_j},
 \qquad
 \mathcal A_I(N)=\sum_{\substack{0<t_1<\cdots<t_d<N\\ t_j\in p^{-1}\Z}}
                  \prod_{j=1}^d t_j^{-i_j}.
\]
In $H$ all indices are integers. Order refers to the usual order on
the rationals. Both empty words have value one. Let $\mathcal O$ be
the ring of one-variable overconvergent series over $\Q_p$, and
$\mathcal K$ its fraction field. Appending $b$ to $I$ is denoted
by $(I,b)$.

\begin{lemma}\label{lem:projection}
There is a unique finite expansion
$\mathcal A_I(N)=\sum_J F_{I,J}(N)H_J(N)$ with $F_{I,J}\in\mathcal O$.
On the algebra of such expansions, extraction of the empty coefficient
is a ring homomorphism $\pi$ which fixes $\mathcal O$.
\end{lemma}
\begin{proof}
If $g\in\mathcal K$ and $\Delta g=\sum_{j=1}^s d_j Y^{-j}$
with $d_j\in\Q_p$, every $d_j$ is zero. For fixed $j$ add the
coefficients of $(Y-n)^{-j}$ in the Laurent expansions at $n\in\Z$.
Only finitely many can be nonzero since the denominator has finitely
many zeros on $\Z_p$ by compactness and isolation. The coefficients
telescope in $\Delta g$. Also $\Delta g=0$ implies $g$ is constant
by evaluation at sufficiently large integers and the identity theorem.

If the $H_J$ were dependent over $\mathcal K$ at all sufficiently
large integers, minimize the maximum length and then the number
of words of that length in a relation. Length zero is impossible.
Divide by a leading coefficient and take the difference, using
\[
                 \Delta H_{I,b}(N)=H_I(N)N^{-b}.
\]
The new relation has fewer longest terms, so every coefficient is
zero. Thus the original normalized leading coefficients are constants.
For each word one letter shorter, the difference of its coefficient
equals a finite linear combination of negative powers with the
negatives of those leading constants. The Laurent argument forces
all of them to vanish, a contradiction.

For existence use induction in length. In the block from $N$ to
$N+1$ a nonempty suffix of the word is inserted at
$N,N+1/p,\ldots,N+(p-1)/p$ in strictly increasing order. Thus
$\Delta\mathcal A_I$ is a finite sum of $H_J(N)f(N)$ with
$f\in\mathcal O[Y^{-1}]$, using only shorter prefixes.
To sum such a term from $1$ to $N-1$, a pole $Y^{-b}$ gives
$H_{J,b}$. For an analytic term take $\Delta g=f$, $g(1)=0$.
The falling factorial construction costs at most $s+1$ in norm
on a monomial of degree $s$, preserving overconvergence after
any small decrease of radius. Summation by parts gives
\[
 \sum_{n=1}^{N-1}H_{I,b}(n)f(n)=g(N)H_{I,b}(N)
   -\sum_{n=1}^{N-1}H_I(n)n^{-b}g(n+1).
\]
This strictly shortens the harmonic word. The empty case gives
$g(N)$, and the initial value $\mathcal A_I(1)$ is a constant.
This proves existence. Finally multiplying two ordered sums merges
the ordered lists, adding exponents at equal indices. The empty
word occurs only for two empty lists, proving multiplicativity.
\end{proof}

Write $\mathcal D_I=\pi\mathcal A_I$, and define $\mathcal H_p$
to be the $\Q$-algebra generated by $[Y^j]\mathcal D_I$ for all
nonempty words and $j\ge0$. For a single letter one obtains
$\mathcal D_{(1)}(Y)=B'(Y)-B'(0)$ by adding the nonintegral indices
in each block. In particular $b_s\in\mathcal H_p$ for $s\ge2$.

\subsection{From the analytic projection to Frobenius}\label{sec:adjoint}
The projection on the empty harmonic word has a useful interpretation.
After passing to a generating series in the cutoff, one can isolate a
single coefficient of the Frobenius action by taking a residue. This
also fixes the order of the two indices in a double zeta value.

Our starting points are the analytic independence and regularization
of harmonic sums in \"Unver \cite[Propositions 2.3 and 2.7, Definition
2.5]{UnverA}, the harmonic Frobenius and adjoint coefficients studied
by Jarossay \cite{JarA}, and the comparison theorems of Furusho
\cite{FuruA}. We give the argument for the precise projection used here.
In particular, the analytic coefficients will depend on the upper
limit of summation as well as on the running index.

For the Frobenius calculation and the double-value formulas only,
reserve $P,K,C$ for the three noncommutative series below. These
local symbols will be dropped when we return to scalar sums.
Use two noncommuting letters $\mathsf a,\mathsf b$. For a word
$I=(i_1,\ldots,i_d)$ write $|I|=\sum_t i_t$ and put
\[
 w(I)=\mathsf a^{i_d-1}\mathsf b\cdots
       \mathsf a^{i_1-1}\mathsf b,\qquad w(\varnothing)=1.
\]
Brackets $[w]$ extract a word coefficient. Use the two associators
\[
 P=\Phi^{\rm De}_p(p\mathsf a,p\mathsf b),\qquad
 K=\Phi^{\rm KZ}_p(\mathsf a,\mathsf b),\qquad C=P^{-1}\mathsf b P .
\]
Here $P$ is the scaled Deligne associator and $K$ is the Coleman
Knizhnik--Zamolodchikov associator. With the increasing summation
convention, for $i_d>1$,
\[
 [w(I)]P=(-1)^d p^{|I|}\zeta_p^{\rm De}(I),\qquad
 [w(I)]K=(-1)^d\zeta_p^{\rm KZ}(I).
\]
Both series have constant coefficient one, have zero coefficients on
nonconstant pure powers of either letter and satisfy the shuffle
product. Thus coefficients with an initial $\mathsf b$ or a final
$\mathsf a$ are determined by shuffle regularization.

\begin{theorem}\label{thm:adjoint}
For every nonempty $I$ and every $j\ge0$ one has
\begin{equation}\label{eq:adjoint}
 [Y^j]\mathcal D_I=(-1)^d[\mathsf a^j\mathsf b\,w(I)]C.
\end{equation}
Consequently $\mathcal H_p$ equals the $\Q$-algebra of Deligne
$p$-adic multiple zeta values and also that of the Coleman
$p$-adic multiple zeta values. These identifications preserve the
weight filtration, assigning weight $j+|I|$ to the coefficient on
the left. No injectivity of a period map is needed.
\end{theorem}

\begin{proof}
Let $G(\mathsf a,\mathsf b;z)$ be the solution at zero of the
Knizhnik--Zamolodchikov equation after removal of its right factor
$\exp(\mathsf a\log z)$. Its value at zero is one. The equation
before removing this factor is left multiplication by
$\mathsf a/z+\mathsf b/(z-1)$ for the derivative in $z$.
For $n\ge1$ and a nonempty $J=(J',b)$ this gives
\begin{equation}\label{eq:adpolylog}
 [z^n w(J)]G=(-1)^{\ell(J)}n^{-b}H_{J'}(n),
\end{equation}
where $\ell(J)$ is length. Indeed the right correction to the
derivative ends in $\mathsf a$. Each leading $\mathsf a$ divides a
coefficient by $n$, and a leading $\mathsf b$ takes the negative
sum over smaller indices and divides by $n$, starting with the
constant empty word.

By \cite[Theorems 2.8 and 2.14 and the discussion following
Definition 2.13]{FuruA},
\begin{align}
 K(p\mathsf a,p\mathsf b)&=P K(\mathsf a,C),\label{eq:adKZ}\\
 G(p\mathsf a,p\mathsf b;z)&=U(z)G(\mathsf a,C;z^p).
 \label{eq:adFrob}
\end{align}
Here $K(\mathsf a,C)$ means substitution for the second letter,
$U=G^\dagger_0(p\mathsf a,p\mathsf b;z)$, and $U(0)=1$.
The right exponential factors cancel because
$\log(z^p)=p\log z$. Each word coefficient of $U$ is
overconvergent on the complement of the residue disc at $1$,
including the disc at infinity.

\smallskip
\noindent\emph{Local analyticity of the coefficient sequences.}
Fix one such coefficient $u(z)$. In the coordinate $(1-z)^{-1}$
the domain is the closed unit disc. Hence for some $\eta>0$ and
constant $c$ we have
\[
 u(z)=\sum_{m\ge0}c_m(1-z)^{-m},\qquad v_p(c_m)\ge\eta m-c.
\]
For positive $n$ this gives
$u_n=[z^n]u=\sum_{m\ge1}c_m\binom{n+m-1}{m-1}$.
Choose $h=p^e$ with $1/(h(p-1))<\eta$. On substituting $n=a+hT$,
each coefficient of the numerator
$\prod_{i=1}^{m-1}(a+i+hT)$ has valuation at least
$\sum_{r=1}^e\lfloor(m-1)/p^r\rfloor$. Indeed for each $r\le e$
at least that many factors are divisible by $p^r$.
Division by $(m-1)!$ loses beyond this bound at most
$(m-1)/(h(p-1))$. The positive linear margin in $m$, together
with the degree bound $m-1$, gives a series of radius greater
than one in $T$. This holds for every integer $a$, also for
$u_{pn}$ by substitution. We use this interpolation only for
positive indices. For the finitely many words at issue choose one
common $h$.

\smallskip
\noindent\emph{Projection on a progression.}
We may restrict the cutoff to $N=hM$, $M$ a positive integer.
The $H_J(hM)$ remain independent over the fraction field of
overconvergent series in $M$. To see this, repeat the minimal
relation argument of Lemma~\ref{lem:projection}, now differencing in
$M$. The contribution one letter shorter in the difference of
$H_{J,b}(hM)$ is
\[
 H_J(hM)\sum_{r=0}^{h-1}(hM+r)^{-b}.
\]
Selecting more than one point in the new block gives still shorter
words. The leading coefficients of a normalized minimal relation
would again be constant. The only integer pole of the displayed
rational multiplier is at $M=0$, with principal part $h^{-b}M^{-b}$.
Summing Laurent coefficients over the integers therefore forces all
those constants to vanish. This proves independence and shows that
restriction commutes with projection. Meromorphic multipliers are
allowed after clearing denominators.

We claim that for $b\ge1$ the expression
\begin{equation}\label{eq:adconv}
 \sum_{k=1}^{N-1}H_J(k) k^{-b}u_{p(N-k)}
\end{equation}
has an expansion in $H_L(N)$ with coefficients overconvergent in
$M$, including at zero. Indeed, as a function of $k=a+hT$, the
multiplier is overconvergent in $(T,M)$ except possibly at $k=0$.
On the class $a=0$ subtract its finite principal part in $k$, with
coefficients overconvergent in $M$. Subtract the same rational
function on every other class, where it is analytic since
$0<a<h$ implies $|a|_p>|h|_p$. Summing the subtracted terms gives
ordinary $H_{J,r}(N)$ times analytic coefficients.

For the remaining multiplier $f(k,M)$ solve
$g(k+1,M)-g(k,M)=f(k,M)$ with $g(1,M)=0$ on these classes.
First solve for $g(1+hT,M)$ by taking an antidifference in $T$
of $\sum_{r=1}^h f(r+hT,M)$. The falling factorials
$T^{\underline{s}}=T(T-1)\cdots(T-s+1)$ have integral changes
of basis to and from monomials. Their antidifferences
$T^{\underline{s+1}}/(s+1)$ cost at most $s+1$ in norm, so any
small shrinkage of radius preserves convergence in both variables.
Finite addition gives the other classes. In particular $g(N,M)$
is overconvergent in $M$. If $J$ is empty this gives the desired
sum. For $J=(J',r)$ summation by parts gives
\[
 g(N,M)H_J(N)-
 \sum_{k=1}^{N-1}H_{J'}(k) k^{-r}g(k+1,M).
\]
The second term has the same type of multiplier with a shorter
word. This proves the claim by induction.

\smallskip
\noindent\emph{The residue.}
In \eqref{eq:adFrob} extract the coefficient of
$z^{pN}\mathsf a^{a-1}\mathsf b\,w(I)$ for $a\ge1$. The left
side is $(-1)^{d+1}\mathcal A_I(N) N^{-a}$ by
\eqref{eq:adpolylog} and
$\mathcal A_I(N)=p^{|I|}H_I(pN)$.
On the right let $k$ denote the exponent of $z^p$ in the last
factor. For $k=0$ we have an analytic sequence from $U$.
For $0<k<N$ the input words to $G$ must end in $\mathsf b$,
since substitution leaves a final $\mathsf a$ unchanged. Thus
\eqref{eq:adpolylog} and \eqref{eq:adconv} show that the projected
contribution is analytic in $M$. For $k=N$ the first factor is
one. Only input words $\mathsf a^{b-1}\mathsf b$ survive
projection, because longer harmonic words have empty coefficient
zero. We obtain, modulo series analytic at $M=0$,
\[
 (-1)^{d+1}N^{-a}\mathcal D_I(N)
 \equiv -\sum_{b=1}^a N^{-b}
     [\mathsf a^{a-b}\mathsf b\,w(I)] C .
\]
The upper limit follows from the first occurrence of $\mathsf b$
in the target word. Taking the coefficient of $M^{-1}$ cancels
$h^{-1}$ on the two sides and proves \eqref{eq:adjoint} at $j=a-1$.

\smallskip
\noindent\emph{Recovering the associators.}
The series $C$ is primitive for the coproduct in which each letter is
primitive, since $P$ is group-like. Its component with exactly one
$\mathsf b$ is $\mathsf b$ itself. Thus \eqref{eq:adjoint}
recovers every coefficient ending in $\mathsf b$. The sum of
coefficients on the shuffle of any two nonempty words is zero for
$C$. Shuffling one $\mathsf a$ into a word ending in
$t-1$ copies of $\mathsf a$ recovers the coefficient with $t$
trailing copies, with multiplicity $t$. Every other term has fewer
trailing copies. Pure powers are already known.

Write $P_n$ for the part of length $n$. From $\mathsf b P=PC$,
\[
 \mathsf b P_n-P_n\mathsf b=(P(C-\mathsf b))_{n+1}.
\]
The right side uses only shorter components of $P$. A homogeneous
polynomial of degree $n$ commuting with $\mathsf b$ is a multiple of
$\mathsf b^n$. Indeed for $n>0$ the commutation first forces every word to start
with $\mathsf b$, and left cancellation gives induction. For
$n>0$ the pure coefficient of $P_n$ is zero, so rational linear
algebra recovers $P_n$. Conversely $P$ gives $C$ by inversion.
Finally, \eqref{eq:adKZ} in degree $n>0$ has the form
$(p^n-1)K_n=P_n$ plus products determined in lower degrees, since
$C_n$ uses $P$ only through degree $n-1$. The two associators
therefore generate the same algebra. Shuffle regularization
removes trailing $\mathsf a$ and then leading $\mathsf b$ by
the same insertion argument using the zero single-letter
coefficients. All operations preserve weight, with length $n+1$
in $C$ assigned weight $n$.
\end{proof}

\subsection{A formula for every double value}
An especially simple family of coefficients suffices in depth two.
Use the abbreviations
\[
 d_I=p^{|I|}\zeta_p^{\rm De}(I),\qquad
 k_I=\zeta_p^{\rm KZ}(I)
\]
for admissible indices, omitting parentheses on subscripts. For a
single integer $s\ge2$ these read $d_s=p^s\zeta_p^{\rm De}(s)$ and
$k_s=\zeta_p^{\rm KZ}(s)$. Then
\begin{equation}\label{eq:adsingle}
 d_s=(p^s-1)k_s=-s b_s=
 \begin{cases}p^s L_s& s\ \text{odd},\\0&s\ \text{even}.\end{cases}
\end{equation}
Indeed the terms with one $\mathsf b$ in \eqref{eq:adKZ} give the
first equality. In \eqref{eq:adjoint} with $I=(1)$ and $j=s-1$,
only the last $\mathsf b$ can supply the central letter of
$P^{-1}\mathsf bP$. Hence
$[Y^{s-1}]\mathcal D_{(1)}=-d_s$. Now use
$\mathcal D_{(1)}=B'-B'(0)$ and the factorial logarithm formula.

\begin{corollary}\label{cor:doubleall}
For all $a,b\ge2$ and $n=a+b$,
\begin{align}
 [Y^{b-1}]\mathcal D_{1,a}&=d_b d_a-d_{a,b},\label{eq:addouble}\\
 d_{a,b}&=(p^n-1)k_{a,b}
 -\sum_{t=0}^{a-2}(-1)^t\binom{b+t-1}{t}d_{b+t} k_{a-t}\notag\\
 &\quad
 -(-1)^a\sum_{s=2}^{b-1}\binom{n-s-1}{a-1} k_s d_{n-s}.
 \label{eq:adconvert}
\end{align}
In particular, $[Y^j]\mathcal D_{1,2}=-p^{j+3}\zeta_p^{\rm De}(2,j+1)$
for \emph{every} $j\ge1$.
\end{corollary}
\begin{proof}
Set $W=\mathsf a^{b-1}\mathsf b\mathsf a^{a-1}\mathsf b$.
In $[W\mathsf b]C$ the first possible central $\mathsf b$
would leave a nonconstant pure power on the left, and the second
would leave a lone $\mathsf b$ on the right. Only the last contributes.
Thus \eqref{eq:adjoint} gives $[W]P^{-1}$, which is
$-[W]P+d_b d_a$ by formal inversion. This proves \eqref{eq:addouble}.

For \eqref{eq:adconvert}, compare $[W]$ in \eqref{eq:adKZ}. Besides
$d_{a,b}$ and $k_{a,b}$ we obtain contributions from proper cuts
of $W$ between the two occurrences of $\mathsf b$. For $r,t\ge0$
put $c_{r,t}=[\mathsf a^r\mathsf b\mathsf a^t]P$ and set $d_1=k_1=0$.
Shuffle with a single $\mathsf a$ gives, for $t>0$,
\[
 t c_{r,t}=-(r+1)c_{r+1,t-1},\qquad
 c_{r,t}=(-1)^{t+1}\binom{r+t}{t}d_{r+t+1}.
\]
Consequently the total from the proper cuts is
$\sum_{t=0}^{a-2}(-1)^t\binom{b+t-1}{t}d_{b+t} k_{a-t}$.

There are also input words $\mathsf a^{s-1}\mathsf b$ in
$K(\mathsf a,C)$ for $2\le s\le b$. Their contribution uses
\[
 [\mathsf a^r\mathsf b\mathsf a^{a-1}\mathsf b]C
    =-c_{r,a-1}-\mathbf 1_{r=0} d_a,\qquad r=b-s.
\]
For $r=0$ this vanishes by parity, and for $r>0$ multiplying by
$-k_s$ gives $(-1)^a\binom{n-s-1}{a-1}k_s d_{n-s}$.
These exhaust all terms since each occurrence of $C$ has at least
one $\mathsf b$.
\end{proof}

\subsection{Two Taylor orders suffice at every weight}
The preceding recovery of an associator uses coefficients of
arbitrary order in $Y$. We now restrict both the orders and
the allowed letters. This refinement uses the motivic Hoffman
basis. Our convention puts the largest summation index last.

Let $\mathcal A$ be the algebra of motivic multiple zeta values
modulo the ideal generated by $\zeta^{\mathfrak m}(2)$, and write
$\zeta^{\mathfrak a}(I)$ for the resulting class.
We use Brown's basis theorem \cite[Theorem~1.1]{BrownH} and the
$p$-adic period homomorphism on $\mathcal A$ sending these classes
to Coleman values, as described in \cite[\S1.5]{RosenP}.
For a nonempty list $I=(i_1,\ldots,i_d)$ of twos and threes define
\[
 T_I=[Y^{i_d-1}]\mathcal D_{1,i_1,\ldots,i_{d-1}}.
\]
For $d=1$ the subscript is simply $1$. In particular $T_{(3)}$
is $-p^3L_3$. The index $1$ at the start is essential.

\begin{theorem}\label{thm:hoffman}
The $T_I$ generate $\mathcal H_p$ over $\Q$. The assertion respects
weight, assigning weight $|I|$ to $T_I$. More precisely, there
are specified lifts $T_I^{\mathfrak a}\in\mathcal A$ satisfying
\[
 T_I^{\mathfrak a}\equiv -(p^{|I|}-1)\zeta^{\mathfrak a}(I)
         \pmod{(\mathcal A_{>0})^2}.
\]
These lifts generate $\mathcal A$. Hence the dimension of the
weight-$n$ span of their monomials equals
$[t^n](1-t^2)/(1-t^2-t^3)$ before specialization. After
specialization this is an upper bound.
\end{theorem}
\begin{proof}
Make a series $K^{\mathfrak a}$ by putting the classes
$(-1)^d\zeta^{\mathfrak a}(I)$ at the admissible words of $K$
and using the same shuffle regularization at the ends.
Construct $P^{\mathfrak a}$ recursively with constant $1$ by
\[
 K^{\mathfrak a}(p\mathsf a,p\mathsf b)=P^{\mathfrak a}
 K^{\mathfrak a}(\mathsf a,C^{\mathfrak a}),\qquad
 C^{\mathfrak a}=(P^{\mathfrak a})^{-1}\mathsf b P^{\mathfrak a}.
\]
In length $n$, the conjugate uses only components of $P^{\mathfrak a}$
of lengths at most $n-1$. The missing coefficient in $P^{\mathfrak a}$
therefore occurs with coefficient one, has weight $n$ and specializes
to that of $P$ by \eqref{eq:adKZ}. Modulo products of positive
weights the new component equals $(p^n-1)K_n^{\mathfrak a}$, since every
nontrivial substitution in a nonconstant input word introduces
a second positive weight. This defines lifts by finite algebraic
operations in each length.

Take $W=w(I)$ and put $T_I^{\mathfrak a}=(-1)^d[W\mathsf b]C^{\mathfrak a}$.
This specializes to $T_I$ by \eqref{eq:adjoint}.
Modulo products the conjugate is
$\mathsf b+\mathsf b(P^{\mathfrak a}-1)-(P^{\mathfrak a}-1)\mathsf b$.
As $W$ begins in $\mathsf a$, only the last term contributes.
This gives the claimed sign and congruence. The images of Hoffman's
words span each weight of the quotient by Brown's theorem. The
factor $p^n-1$ is invertible in $\Q$, so the new classes span modulo
products. Every such product in weight $n$ uses strictly smaller positive
weights, proving generation by induction. Finally the full motivic
algebra has Hilbert series $1/(1-t^2-t^3)$ by the same basis,
and multiplication by the weight-two generator is injective by
Brown's polynomial factor decomposition \cite[\S2]{BrownH}.
Passing to the quotient gives the numerator $1-t^2$. Applying
the period map and Theorem~\ref{thm:adjoint} finishes the proof.
\end{proof}

For example at weight eight the two motivic dimensions consist
of one product direction and one further direction. The argument
uses arbitrarily long words. It does not assert that two coefficients
of a single one-variable function suffice, nor does it prove
injectivity of the numerical specialization.

\subsection{A formula at every order}
In rank $r$ take $D(Y)=Y^r$ and list the upper variables with
multiplicities as $x_1,\ldots,x_r$. Put $C_k(\mathbf x)=\prod_i c_k(x_i)$
and write $\sigma_j$ for the elementary symmetric polynomial of
degree $j$ in this list. For a word $w$ on $1,\ldots,r$ put
$\sigma_w=\prod_{j\in w}\sigma_j$, counting repeated letters.
The following formula separates the summation problem from the
problem of finding a suitable terminating identity.

\begin{theorem}\label{thm:words}
Suppose a restricted series $P(\mathbf x)$ independent of the cutoff
and an overconvergent primitive $Q$ satisfy for every $N\ge1$
\[
 P(\mathbf x)\sum_{0\le k<pN} C_k(p\mathbf x)
     -\sum_{0\le k<N}C_k(\mathbf x)=N^r C_N(\mathbf x)Q(\mathbf x,N).
\]
Then $P-1$ is divisible by $\sigma_r$ and, as a formal identity in
the upper variables with analytic coefficients in $Y$,
\begin{equation}\label{eq:words}
 Q(\mathbf x,Y)=\frac{P(\mathbf x)-1}{\sigma_r}
       +P(\mathbf x)\sum_{w}\sigma_w\mathcal D_{w,r}(Y).
\end{equation}
Only words with sum of letters at most $d$ contribute through
upper degree $d$ in the sum.
\end{theorem}
\begin{proof}
For $k>0$ the factor $C_k$ contains $\sigma_r$. Taking $N=1$
gives the divisibility. After separating $k=0$ divide by $\sigma_r$.
For $k=pt$ in the long sum the resulting term is
\[
 t^{-r}\prod_{\substack{0<u<t\\u\in p^{-1}\Z}}
  (1+\sigma_1/u+\cdots+\sigma_r/u^r).
\]
The short sum uses the integer lattice. The endpoint becomes
$Q(\mathbf x,N)\prod_{j=1}^{N-1}(1+\sigma_1/j+\cdots+\sigma_r/j^r)$.
Expand in the upper variables and apply $\pi$ in each finite degree.
All positive-index terms of the short sum contain nonempty integer
words. The endpoint product projects to one. The long sum gives
the displayed expression, including the empty prefix. Uniqueness
of the expansion proves the formula, with no need to interchange
$\pi$ and an infinite sum in a fixed degree.
\end{proof}

For Theorem~\ref{main:beta} we have $\sigma_1=X+Z$, $\sigma_2=XZ$.
The logarithm of $P$ involves only $b_s$ with $s\ge3$, so its
coefficients lie in $\mathcal H_p$. Equation~\eqref{eq:words} proves
the remaining assertion of that theorem. This formula provides a
finite set of harmonic coefficients for every requested Taylor term.
It does not ensure that each coefficient reduces to single values.

\subsection{An infinite reduction for the first double period}
The symmetry of the primitive determines infinitely many coefficients
at once. Write $D_{12}(Y)=\mathcal D_{1,2}(Y)$.

\begin{theorem}\label{thm:parity}
For every prime $p\ge5$,
\[
 \frac{D_{12}(Y)+D_{12}(-Y)}2
 =-3b_3-\frac14 B'''(Y)-\frac{B''(Y)}{2Y}
       -\frac{B'(Y)-B'(0)}{2Y^2}.
\]
In particular $D_{12}(0)=-9b_3$ and for every odd $s\ge5$,
\[
 [Y^{s-3}]D_{12}(Y)=-\frac{s(s^2-s+2)}4 b_s
        =\frac{s^2-s+2}4 p^s L_s .
\]
\end{theorem}
\begin{proof}
Write $q(x,Y)=Q(x,x,Y)$. Equation~\eqref{eq:words} in degrees
zero and one gives
\[
 q(0,Y)=-B''(Y),\qquad
 \partial_xq(0,Y)=6b_3+2D_{12}(Y).
\]
Here the contribution $6b_3$ comes from $(P(x,x)-1)/x^2$.
Differentiate the reflection in Proposition~\ref{prop:cubic},
\[
 Y^2q(x,Y)+(x+Y)^2 q(x,-x-Y)=1-F(x,x,Y).
\]
At $x=0$ the derivative of the right side is $-2(B'(Y)-B'(0))$.
The square contributes $2YB''(Y)$, and differentiation through
the reflected argument gives $Y^2 B'''(Y)$. The other two terms
sum to $Y^2(12b_3+2D_{12}(Y)+2D_{12}(-Y))$.
Solving gives the first identity. Oddness of $B$ removes both
apparent poles. For $s\ge5$ the multiplier of $-b_s$ equals
\[
 \frac{s(s-1)(s-2)}4+\frac{s(s-1)}2+\frac{s}2
      =\frac{s(s^2-s+2)}4.
\]
At $s=3$ one must also retain the separate constant $-3b_3$.
\end{proof}

There is an analogous parity constraint in every upper degree.
Put $R(x,t)=(t-x/2)^2 q(x,t-x/2)$. Then
$R(x,t)+R(x,-t)=1-F(x,x,t-x/2)$ exactly. The right side uses
only the single coefficients of $B$. This determines the part
even in the centered variable for every degree in $x$. For the complementary part,
\eqref{eq:addouble} gives
$[Y^{2j-1}]D_{12}=-p^{2j+2}\zeta_p^{\rm De}(2,2j)$ for $j\ge1$.
In particular the fifth coefficient involves the double value
with indices $(2,6)$. Reduction to single values after numerical
specialization is a further question.

\subsection{A restriction on extending Vandermonde to all ranks}
The criterion in Theorem~\ref{main:image} works in all ranks.
Its application requires a terminating identity. The following
obstruction shows that this last requirement has content.

\begin{proposition}\label{prop:rank3}
For $r\ge3$ independent upper parameters, the identity of
Theorem~\ref{thm:words} is impossible with scalar $P$ and $Q$
everywhere regular on the unit polydisc, even without integrality.
\end{proposition}
\begin{proof}
Set $\mathbf x=(-1,u,Z,1,\ldots,1)$ with $u\in\Z_p^\times$.
At $N=2$ the endpoint vanishes and the short sum equals $1-uZ$.
The long sum is
\[
 R_u(Z)=\sum_{k=0}^{p}(-1)^k\binom pk
       c_k(pu)c_k(pZ)c_k(p)^{r-3}.
\]
It is integral coefficientwise. Indeed for $0<k<p$ the denominator
is a unit, while
$c_p(pZ)=Z\prod_{j=1}^{p-1}(1+pZ/j)\equiv Z\bmod p$.
Consequently $R_u(Z)\equiv1-uZ\bmod p$. Now $R_u(1/u)$ is a
nonzero Laurent polynomial in $u$. For $k\ge1$ the highest
possible exponent in its $k$th term is $k-1$ since $c_k(p/u)$
begins with $(p/k)u^{-1}$. The term $k=p$ alone attains $p-1$
with nonzero coefficient. Select any unit outside its finite zero
set. The polynomial $R_u$ has a simple root $z$ in the residue
class of $1/u$. Indeed each digit lifts uniquely by solving a
linear congruence with slope $-u$ modulo $p$. Thus $z\ne1/u$.
At this point $P R_u(z)=0$ and $1-uz\ne0$, a contradiction.
\end{proof}
This obstruction uses free variation of the parameters. We next
allow collisions and see exactly why a cubic diagonal behaves
differently. Transfers involving several components require a
separate analysis.

\section{Collisions of upper parameters and a cubic convolution}
\label{sec:dixon}
The obstruction of Proposition~\ref{prop:rank3} used independent
parameters. We now allow any pattern of equalities among them.
The first obstruction is local, coming from two ideals in the
power series ring. With only one parameter the obstruction changes,
and in rank three all the terminating derivatives can be obtained
from a single complex summation formula.

\subsection{An obstruction at two intersecting divisors}
Let $\mathbf x$ denote a list of $r$ entries in $t$ distinct
independent variables $X_i$, with multiplicities $e_i$. As before
$C_k=\prod_i c_k(X_i)^{e_i}$ and $A(Y)=\prod_i(Y+X_i)^{e_i}$.
We ask for a scalar $P$ independent of $N$ and a scalar $Q$ in
the identity of Theorem~\ref{thm:words}. Both must be restricted
analytic, with coefficients allowed in $\Q_p$.
\begin{theorem}\label{thm:collision}
If $r\ge3$ and $t\ge2$ no such identity exists.
For $t=1$ it is necessary that $b_s=0$ for every odd $3\le s<r$.
In particular there is no identity on the full diagonal of rank
$r\ge4$ when $L_3\ne0$, and none of rank $r>p$ for any $p\ge5$.
\end{theorem}
\begin{proof}
The one-block product of Section~\ref{sec:three} with $r$ factors
has the form $C_k(\mathbf x)(1+f(\mathbf x,k))$ after multiplication
of the long block by $P$, where
\begin{align*}
 f&=P\exp(R)(1+A(Y)J_r)-1,\\
 R&=\sum_i e_i(B(X_i+Y)-B(X_i)-B(Y)),\\
 J_r&=\sum_{a=1}^{p-1}(Y+a/p)^{-r}
 \prod_{j=1}^{a-1}\prod_i(1+X_i/(Y+j/p))^{e_i}.
\end{align*}
Subtract consecutive cutoffs and cancel the nonzero polynomial
$C_k$ in the ring of analytic functions. By the identity principle
$f=A(Y)Q(Y+1)-Y^rQ(Y)$. Hence in the formal completion at the origin
\[
 P-1\in(\textstyle\prod_i X_i^{e_i}),\qquad
                 \log P+R\in(A(Y),Y^r).
\]
The first relation follows at $Y=0$ and justifies the formal
logarithm in the second.

If some $e_i\ge2$, put $X_i=-Y$ and take the coefficient of $Y$.
The logarithm contributes zero and the $i$th summand of $R$ vanishes
by oddness. This would force
$\sum_{j\ne i}e_j(B'(X_j)-B'(0))=0$. Yet $B'$ is nonconstant
since $\Delta B$ has nonzero quadratic coefficient $-p^2 h_2/2$.
Independence gives a contradiction for $t\ge2$.
If every multiplicity is one, put $X_1=-Y$ and $X_2=0$.
The logarithm vanishes and the same argument works since $r\ge3$.

For $t=1$ take the component of total degree $s<r$. The ideal
has none, and $\log P$ starts in degree at least $r$. The coefficient
of $X^{s-1}Y$ for $s>1$ is $rsb_s$, proving the restriction.
Finally $b_p\ne0$. The contribution to $[Y^p]B$ from the
$(p-1)$st term of $\Delta B$ is $-p^{p-2}h_{p-1}/(p-1)$,
of valuation $p-2$. Smaller indices give zero. Index $p$ has
valuation at least $p-1$ because $p\mid h_p$. For $s>p$ the
lower bound $s-2\lfloor\log_p(s+1)\rfloor$ is at least $p-1$,
as is seen first on $p+1\le s<p^2-1$ and then on each
successive power interval. Thus cancellation is impossible.
\end{proof}
\subsection{The diagonal of rank three}
There is a genuine exception to the failure in higher rank.
The very same three derivatives required by the image criterion
are accessible because an infinite sum terminates to third order.
Define
\[
             P_3(X)=\exp\{B(3X/2)-3B(X/2)\}.
\]
\begin{theorem}\label{thm:dixon}
There exists a unique overconvergent $Q_3\in p^3\Z_p\langle X,Y\rangle$
such that for every $N\ge1$
\begin{equation}\label{eq:dixon}
 P_3(X)\sum_{k<pN}c_k(pX)^3-\sum_{k<N}c_k(X)^3
       =N^3 c_N(X)^3 Q_3(X,N).
\end{equation}
Here both sums start at $k=0$. The scalar is unique even among
restricted analytic functions. Moreover
$Q_3(0,0)=-p^3 L_3$, and the coefficients of $Q_3$ belong to
$\mathcal H_p$.
\end{theorem}

\begin{proof}
Use the preceding block with $r=3$, $t=1$, $P=P_3$. Then
$f$ is divisible by $p^3$, since $J_3$ and $B$ are. By
Theorem~\ref{main:image} it suffices for each $m\ge0$ to prove
\[
 P_3(X)\sum_{k=0}^{p(m+1)-1} c_k(pX)^3
       \equiv \sum_{k=0}^m c_k(X)^3\pmod{(X+m)^3}.
\]
Indeed the difference is $\mathcal M_m f/(m!)^3$, and integral
division by the monic $(X+m)^3$ loses no precision. These tests are
identities of Taylor coefficients in characteristic zero.

\smallskip
\noindent\emph{Reduction to a ratio at negative integers.}
Dixon's classical summation \cite{Dixon} with equal upper
parameters gives the following complex analytic identity for
$\operatorname{Re} z<2/3$,
\[
 D(z)=\sum_{k\ge0}c_k(z)^3
     =\cos(\pi z/2)\frac{\Gamma(1-3z/2)}{\Gamma(1-z/2)^3}.
\]
The cosine is obtained by applying Euler reflection to the
quotient $\Gamma(1+z/2)\Gamma(1-z/2)/
(\Gamma(1+z)\Gamma(1-z))$. The summands are locally bounded by
a constant times $k^{3\operatorname{Re}z-3}$ by the gamma ratio,
including at nonpositive integers by the entire factor
$1/\Gamma(z)$. Normal convergence permits differentiation.
Terms beyond $m$ vanish to order three at $z=-m$, and terms beyond
$pm$ do so for $D(pz)$. We need the ratio $D(z)/D(pz)$ through
degree two at even $m$, and through degree one at odd $m$ because
both sums then have a simple zero. We show that the required jets
are rational and equal the corresponding jets of $P_3$ in $\Q_p$.
No comparison of transcendental complex and $p$-adic constants
will be used.

\smallskip
\noindent\emph{Values of the ratio.}
For $m=2a$ one has $D(-m)=(-1)^a(3a)!/(a!)^3$. The signs cancel
in the ratio and the factorial formula gives $P_3(-m)$. This
already gives uniqueness by density of the even integers.
For odd positive $m$, denote the odd double factorial by $m!!$
and put
\[
 G(m)=\prod_{\substack{1\le j\le pm\\j\ \mathrm{odd},\ p\nmid j}}j,
 \qquad H=2^{p-1}(p-1)!,\qquad \epsilon=(-1)^{(p-1)/2}.
\]
The ratio of the gamma factors at $-m$ in $D$ is
$2(3m)!!/(\pi (m!!)^3)$, while the ratio of the two cosine
derivatives is $\epsilon/p$. Separating odd multiples of $p$
in $(pm)!!=p^{(m+1)/2}m!!G(m)$ gives
\[
              \lim_{z\to-m}\frac{D(z)}{D(pz)}
                       =\epsilon\,\frac{G(m)^3}{G(3m)}.
\]
Since $G(m+2)/G(m)=H\exp(\Delta B(m/2))$ by the even
offsets from $pm$, we have
$G(m)=C H^{(m-1)/2}\exp B(m/2)$ with $C$ independent of odd $m$.
For $m=p^j$, subtraction from $pm$ exchanges the even and odd
units. There are $(p-1)m/2$ of each. Thus
\[
 \epsilon G(m)^2\equiv ((p-1)!)^m\exp B(m)\pmod{p^{j+1}}.
\]
Divide by $((p-1)!)^m$ first. The left side becomes
$\epsilon C^2 2^{(p-1)m}\exp(2B(m/2))/H$.
Now $j\to\infty$ gives $\epsilon C^2/H=1$,
since $2^{(p-1)p^j}\to1$. This proves the required odd value.

\smallskip
\noindent\emph{The derivative tests.}
Write $\psi=\Gamma'/\Gamma$. The logarithmic derivative of the
cosine ratio is zero at both parities after removable cancellation.
Since $\psi(u+1)-\psi(u)=1/u$, the logarithmic derivative of
$D(z)/D(pz)$ at $-m$ is
\[
 \frac32\left(\sum_{j=1}^{pm}\frac{p}{pm/2+j}
                   -\sum_{j=1}^m\frac{1}{m/2+j}\right)
   =\frac32\big(B'(3m/2)-B'(m/2)\big).
\]
Indeed the multiples of $p$ cancel, and the others form $m$
blocks of $(\Delta B)'$. This equals $(\log P_3)'(-m)$.
For $m=2a$ we also need the second logarithmic derivative.
Put $H_u^{(2)}=\sum_{j=1}^u j^{-2}$. The cosine contributes
$-\pi^2/4$ to $(\log D)''$ and the gamma factors contribute
$(9-3)\psi'(1)/4=\pi^2/4$ in addition to the finite sums.
Consequently the second logarithmic derivative of the ratio is
\[
 \frac94(p^2 H_{3pa}^{(2)}-H_{3a}^{(2)})
     -\frac34(p^2 H_{pa}^{(2)}-H_a^{(2)}).
\]
Since $(\Delta B)''(Y)=-\sum_{i=1}^{p-1}p^2/(pY+i)^2$
and $B''$ is odd, this is $(\log P_3)''(-2a)$.
The value and logarithmic derivatives give the required ordinary
Taylor coefficients, completing both parity tests.

\smallskip
\noindent\emph{The primitive.}
Apply the image criterion and Corollary~\ref{cor:degree}, then
sum the blocks to obtain \eqref{eq:dixon}. Formula~\eqref{eq:words}
shows that the coefficients are in $\mathcal H_p$. In degree
zero in $X$ it gives $Q_3(0,Y)=3b_3+\mathcal D_{(3)}(Y)$.
The last term is the antidifference vanishing at zero of
$\sum_{i=1}^{p-1}(Y+i/p)^{-3}$, since it sums the noninteger
indices on $0<t<N$. This gives the constant stated.
\end{proof}

For example $X=N=n$ in \eqref{eq:dixon} retains the factor
$n^3\binom{2n}n^3/8$ at every length. Rank one also admits a scalar,
since $P=1$ passes all the terminating tests by the binomial theorem.
Together with Theorem~\ref{main:beta} this classifies the patterns
of repeated, otherwise independent, parameters when $L_3\ne0$.
Affine constraints other than collisions can lead to different tests.

\subsection{Moving the lower parameters}\label{sec:moving}
The obstruction in Theorem~\ref{thm:collision} uses the fixed lower
factor $Y^r$. Moving the lower factors with the upper ones makes
several independent parameters possible. The terminating tests can
even become simpler before restricting to a diagonal.

Let $\mathbf x$ be independent variables. Let $U_i,V_i$ be
homogeneous linear forms over $\Z_p$ in these variables, $1\le i\le r$,
with $V_1=0$. Take $\epsilon_i\in\{0,1\}$ and put
\[
 \alpha_i=U_i+\epsilon_i,\quad
 A(Y)=\prod_i(Y+\alpha_i),\quad D(Y)=\prod_i(Y+V_i),\quad
 c_k=\prod_i\frac{(\alpha_i)_k}{(1+V_i)_k}.
\]
We write $c_k(\mathbf x)$ when specifying the argument. Suppose each
$U_i$ has a unit coefficient and $A(j)$ and $A(m)$ have no common
linear factor over $\Q_p$ for distinct nonnegative integers $j,m$.
For a homogeneous polynomial $\Omega(\mathbf x,Y)$ of degree $\ell$
over $\Z_p$, set $S_N(\mathbf x)=\sum_{k<N,\ k\ge0}c_k(\mathbf x)
\Omega(\mathbf x,k)$. Write $r_0=\#\{i:\epsilon_i=0\}$.

\begin{lemma}\label{lem:affine}
Assume $r_0\ge\ell$ and let $P(\mathbf x)$ be integral and
overconvergent. Suppose that for each $m\ge0$,
\[
 p^{-\ell}P(\mathbf x) S_{p(m+1)}(p\mathbf x)-S_{m+1}(\mathbf x)
\]
vanishes generically along each factor of $A(m)$ to its multiplicity
there. Here the lower products are required to be generically
nonzero on each such hyperplane. Then a unique integral
overconvergent $Q$ satisfies
\begin{equation}\label{eq:affine}
 p^{-\ell}P(\mathbf x)S_{pN}(p\mathbf x)-S_N(\mathbf x)
        =D(N)c_N(\mathbf x)Q(\mathbf x,N),\qquad N\ge1 .
\end{equation}
Identities hold after clearing denominators, hence also wherever
the displayed products are defined.
\end{lemma}

\begin{proof}
The proof in Section~\ref{sec:divide} applies to these $A,D$.
To see this, translate one primitive linear factor to a variable
by an invertible integral affine change. Each earlier $A(j)$
remains nonzero on its zero set, so the same order argument cancels
the earlier product. Different factors at $m$ can be removed
successively, since a factor already removed is nonzero modulo
the next distinct one. The highest homogeneous part $\prod_i U_i$
is nonzero modulo $p$. Multiplication by it is injective also
modulo $p^h$, by first dividing a hypothetical nonzero kernel
element by its common power of $p$ and reducing modulo $p$.
This proves the degree and convergence statements without any
independence assumption on the lower variables.

For the block with index $Y=k$, define
\[
 R=\sum_i\big(B(Y+U_i)-B(U_i)-B(Y+V_i)+B(V_i)\big).
\]
The nonmultiples of $p$ give $c_{pk}(p\mathbf x)=c_k(\mathbf x)e^{R}$
by the difference equation of $B$. The complete set of nonzero
residues in each block is the same for offsets $0$ and $1$.
For $1\le t<p$ the remaining factor is
\[
 J_t=p^{r_0}\prod_{\epsilon_i=0}(Y+U_i)
 \prod_{i=1}^r
 \frac{\prod_{j=1}^{t-1+\epsilon_i}(j+p(Y+U_i))}
      {\prod_{j=1}^{t}(j+p(Y+V_i))}.
\]
Subtract consecutive cutoffs on the left of \eqref{eq:affine}
and remove $c_k$. The result is evaluation at $Y=k$ of
\[
 f=(Pe^R-1)\Omega(\mathbf x,Y)
 +Pe^R\sum_{t=1}^{p-1} J_t p^{-\ell}\Omega(p\mathbf x,pY+t).
\]
It is integral and overconvergent. Multiplying the assumed
terminating difference by $\prod_{j=1}^m D(j)$ gives
$\mathcal M_m f$. Thus the hypotheses supply \eqref{eq:test}
in integral coordinates. Apply division and telescope. For
uniqueness, subtract consecutive cutoffs in two putative identities
and cancel $c_k$ at generic arguments. Equality extends to every
$Y$ by interpolation and the primitive is unique.
\end{proof}

\subsection{Four families from classical summations}
For a list $\mathbf b=(b_1,\ldots,b_s)$ and $b_J=\sum_{j\in J}b_j$
write
\[
 \nabla_{\mathbf b} B(t)=\sum_{J\subseteq\{1,\ldots,s\}}
                         (-1)^{|J|} B(t-b_J).
\]
Each item below specifies the upper list $\boldsymbol\alpha$, the
lower shifts $\mathbf V$ (including the factorial), the weight
$\Omega$ and $P$ by its logarithm. Unconstrained symbols are
independent variables.

\begin{theorem}\label{thm:affine}
In each of the following four families \eqref{eq:affine} holds
with $Q\in p^3\Z_p\langle\mathbf x,Y\rangle$ overconvergent.
All its Taylor coefficients belong to $\mathcal H_p$.
\begin{enumerate}
\item Pfaff--Saalsch\"utz. Put $u=b+c-x-y$. Then
\begin{align*}
 \boldsymbol\alpha&=(x,y,1+u), &\mathbf V&=(0,b,c),\\
 \Omega&=1, & \log P&=-\nabla_{x,y}B(b)-\nabla_{x,y}B(c).
\end{align*}
\item Dixon. Take
\begin{align*}
 \boldsymbol\alpha&=(a,b,c),&\mathbf V&=(0,a-b,a-c),\\
 \Omega&=1,&\log P&=\nabla_{b,c}B(a)-\nabla_{b,c}B(a/2).
\end{align*}
\item The very well poised \({}_5F_4\). Take
\begin{align*}
 \boldsymbol\alpha&=(a,b,c,d), &\mathbf V&=(0,a-b,a-c,a-d),\\
 \Omega&=a+2Y, &\log P&=\nabla_{b,c,d}B(a).
\end{align*}
\item Dougall's terminating \({}_7F_6\). For $\mathbf b=(b_1,\ldots,b_4)$,
put $u=2a-\sum b_i$, $v=a-u$ and take
\begin{align*}
 \boldsymbol\alpha&=(a,b_1,b_2,b_3,b_4,1+u),\\
 \mathbf V&=(0,a-b_1,a-b_2,a-b_3,a-b_4,v),\\
 \Omega&=(a+2Y)(v+Y),\qquad \log P=\nabla_{\mathbf b}B(a).
\end{align*}
Here $Q\equiv-3p^4h_4(Y+v)\bmod p^6$. In particular $p^5$
divides $Q$ for $p\ge7$.
\end{enumerate}
\end{theorem}
\begin{proof}
All four systems have pairwise nonproportional upper directions
and generically nonvanishing lower products on each upper face.
On $\alpha_i=-m$ the last possible nonzero index is $m$ on the short
side and $pm$ or $p(m+1)-1$ on the long side according as $\epsilon_i$
is zero or one. Use the complete summations in \cite[\S16.4,
(3)--(5), (9), (10)]{DLMFsum}. Write $H=(p-1)!$. We have
\[
 \frac{(1+pT)_{pM}}{(1+T)_M}
    =p^M H^M e^{B(T+M)-B(T)},\qquad
 \frac{(1+pT)_{pM-1}}{(1+T)_{M-1}}
    =p^{M-1} H^M e^{B(T+M)-B(T)}
\]
for $M\ge1$. The first follows by blocks and the second by
removing the last factors. At $M=0$ only the first is needed.
We take the short product divided by the long one after removal
of the homogeneous prefactor. The powers of $p$ and $H$ cancel.

\smallskip\noindent\emph{The balanced triple.}
At $x=-m$, Pfaff--Saalsch\"utz and reversal of one pair give
\[
 S_{m+1}=\frac{(1+b-y)_m(1+c-y)_m}{(1+b)_m(1+c)_m}.
\]
The first product rule gives exactly the two differences at $b,c$.
Symmetry treats $y=-m$. At $1+u=-m$ the summation gives
\[
 S_{m+1}=\frac{(1+b-x)_m(1+b-y)_m}{(1+b)_m(1+b-x-y)_m}.
\]
Use the second rule with $M=m+1=-u$. The logarithm of the required
scalar is $\nabla_{x,y} B(b+M)-\nabla_{x,y}B(b)$.
Since $b+M=x+y-c$, complementing the subsets and using oddness
of $B$ gives the desired expression.

\smallskip\noindent\emph{The Dixon triple.}
At $b=-m$ Dixon gives
\[
 S_{m+1}=\frac{(1+a)_m(1+a/2-c)_m}
                  {(1+a-c)_m(1+a/2)_m}.
\]
The first product rule gives the stated difference. Interchange
$b,c$ for the third face. At $a=-m$ both sums vanish for odd $m$.
For $m=2k$, put $b=-s,c=-t$ with integers $s,t>2k$. The even
terminating formula, after cancelling gamma factors, gives
\[
 S_{2k+1}=(-1)^k\frac{(2k)!(s-2k)!(t-2k)!(s+t-k)!}
                       {k!(s-k)!(t-k)!(s+t-2k)!}.
\]
Indeed $\Gamma(b+k)/\Gamma(b+2k)=1/(b+k)_k$, with a
similar factor at $c$, and the remaining ratio contributes
$(b+c+k)_k$. The sign is unchanged under multiplication by $p$.
Replace $(pn)!/n!$ by $(pH)^n e^{B(n)}$ for each argument and
use $B(-n)=-B(n)$. The resulting logarithm is
$\nabla_{b,c}B(-2k)-\nabla_{b,c}B(-k)$.
These integer pairs form a uniqueness set after denominators are
cleared.

\smallskip\noindent\emph{The two very well poised sums.}
For the third family and $d=-m$, the summation is
\[
 S_{m+1}=a\frac{(1+a)_m(1+a-b-c)_m}{(1+a-b)_m(1+a-c)_m}.
\]
The factor $a$ absorbs the parameter $1+a/2$ over $a/2$.
The first product rule gives the required third difference, and
permutation treats $b,c$. For the fourth family the identity
$(v+k)/(1+v)_k=v/(v)_k$ restores the lower parameter $v$.
At $b_4=-m$, Dougall's product reads
\[
 S_{m+1}=av\prod_{J\subseteq\{1,2,3\}}(1+a-b_J)_m^{(-1)^{|J|}} .
\]
Since $1+u=1+2a-b_1-b_2-b_3+m$, this is precisely the balanced
specialization. Apply the first rule, cancelling $av$ against
$p^{-2}(pa)(pv)$. The fourth difference follows. We may choose
any $b_i$ as the terminating entry. When $1+u=-m$ the same product
applies with $b_4$ now the balancing entry. The second rule with
$M=-u$ gives
\[
 \nabla_{b_1,b_2,b_3} B(a)-\nabla_{b_1,b_2,b_3} B(a-u).
\]
For $J\subseteq\{1,2,3\}$, $a-u-b_J=-(a-b_{J^c})$
where the complement is in the four indices. Oddness gives the
missing terms of the fourth difference.

At $a=-m$ in either family, first restore the lower parameter $v$
in the fourth family. Apart from $a+2k$ and a constant the summand
is $(-m)_k/k!$ times three or five ratios
\[
 \frac{(z)_k}{(1-m-z)_k}
 =(-1)^k\frac{(z)_k(z)_{m-k}}{(z)_m}.
\]
The total sign is positive, and reversal $k\mapsto m-k$ negates
the weight. Thus the sums vanish on both sides, including $m=0$.
All these computations are identities at generic parameters, so
Lemma~\ref{lem:affine} applies.

\smallskip\noindent\emph{Precision.}
Both $R$ and $\log P$ are in $p^3$ by the bound for $B$.
The partial blocks have order at least $r_0-\ell$, respectively
$2,3,3,3$. In the first case their term of order two is proportional
to $\sum_{t=1}^{p-1}t^{-2}$, zero modulo $p$.
For the fourth family and $p\ge7$, $B$ is linear plus cubic
modulo $p^4$ by the bound in Section~\ref{sec:three} (the
difference terms of degrees at least three are zero at that
precision). The fourth difference kills both terms, and $R$
vanishes to the same precision because
$\sum U_i=\sum V_i=3a$ and $\sum U_i^2=\sum V_i^2$.
The partial blocks at order three are proportional to
$2\sum_{t=1}^{p-1}t^{-3}$, also zero modulo $p$. Division
preserves each bound.

\smallskip\noindent\emph{A stronger digit for Dougall.}
For the fourth family we can in fact compute the complete
reduction
\begin{equation}\label{eq:dougall6}
 Q(\mathbf x,Y)\equiv-3p^4 h_4(Y+v)\pmod{p^6}
                  \qquad(p\ge5).
\end{equation}
This gives divisibility by $p^5$ when $p\ge7$ and by $5^4$ at five.

First, $\deg(f\bmod p^6)\le7$. Indeed the bound in
Section~\ref{sec:three} for the $s$th term in $B$ is at least
six for $s\ge7$. For $s=7,8,9$ this follows directly, using
$p\mid h_7$ at seven, and for $s\ge10$ use
$s-2\log_5(s+1)>6$. At $s=6$ the same bound holds unless $p=7$.
In that case the only possible term of degree seven modulo $7^6$
is a multiple of $7^5Y^7$. Its contribution to $R$ and to
$\log P$ vanishes at this precision by additivity of seventh
powers in characteristic seven. Even degrees are absent from $B$.
Thus $R+\log P$ has degree at most five modulo $p^6$.
Its exponential agrees with $1+R+\log P$ there because this
logarithm is in $p^3$. In the partial blocks the initial factor
has degree five and valuation at least three. Every further
degree costs a factor of $p$ from the product expansions and the
scaled weight. This proves the asserted degree bound.
The division loses six degrees, so $Q\bmod p^6$ is affine linear.

Write $T=a\prod_i b_i$. At $N=1$ the endpoint is $T(1+u)$.
After division by $T$ the zero-index term on the left is
$(P-1)v/\prod_i b_i$, of parameter degree at least two, since
the fourth difference of the odd series $B$ starts in degree
five and is divisible by every $b_i$. In the remaining indices,
all complete factors at $j<t$ have zero linear term because
$\sum U_i=\sum V_i=3a$. The last ratio contributes
$1+p(u-3a)/t$ through degree one. Thus, writing $O_{\ge2}$
for terms of parameter degree at least two, we get
\begin{align*}
 (1+u)Q(\mathbf x,1)
 &=p^3\sum_{t=1}^{p-1}t^{-5}(pa+2t)(pv+t)
                  (1+p(u-3a)/t)+O_{\ge2}\\
 &=2p^3 h_3-3p^4 a h_4+O_{\ge2}.
\end{align*}
Pairing $t$ with $p-t$ gives
$2h_3\equiv-3p h_4\bmod p^3$ since $h_5\equiv0\bmod p$.
Dividing by $1+u$ to first order now gives
$Q(\mathbf x,1)\equiv-3p^4h_4(1+v)\bmod p^6$.

Finally divide the full identity by $T$ and put $\mathbf x=0$.
All integer indices cancel and the remaining identity is
\[
 NQ(\mathbf 0,N)=2p^3
    \sum_{\substack{1\le t<pN\\p\nmid t}} t^{-3}.
\]
Subtract the values of $Q$ at $N=2$ and $N=1$. Expanding
$(t+p)^{-3}$ through the quadratic term and using
$p\mid h_5$ gives slope $-3p^4 h_4\bmod p^6$. This proves
\eqref{eq:dougall6}.

\smallskip\noindent\emph{Periods.}
Put $T_0=\prod_{\epsilon_i=0}U_i$ and
\[
 W(z)=\prod_i\frac{1+U_i z}{1+V_i z},\qquad
 W_1(z)=\frac{\prod_{\epsilon_i=1}(1+U_i z)}
                    {\prod_i(1+V_i z)} .
\]
For $k>0$ one has exactly
\[
 c_k=T_0 k^{-r_0} W_1(1/k)\prod_{j=1}^{k-1} W(1/j),\qquad
 D(N)c_N=T_0\prod_{\epsilon_i=1}(N+U_i)
                    \prod_{j=1}^{N-1}W(1/j).
\]
In the long sum the normalized summands have this same expansion
on the lattice $p^{-1}\Z$ with $k$ replaced by $k/p$ and $j$
likewise. The constant index contributes $(P-1)\Omega(\mathbf x,0)$,
divisible by $T_0$ by \eqref{eq:affine} at $N=1$.
All $P$ have coefficients in $\mathcal H_p$, since the differences
kill the linear term of $B$ and their arguments have rational
coefficients. Division of a homogeneous polynomial by a rational
linear factor known to divide it preserves this algebra, by a
rational change of coordinates.

Divide by $T_0$ and expand at $\mathbf x=0$. Since $\ell<r_0$,
the final exponent of each nonconstant summand is strictly positive,
even after multiplication by the weight. Only finitely many harmonic
words occur at fixed parameter degree. Applying $\pi$ removes the
nonempty short words and the nonconstant terms in the endpoint
product of $W$'s. It replaces the long words by $\mathcal D_I$.
Thus every coefficient of $\prod_{\epsilon_i=1}(Y+U_i)Q$
belongs to $\mathcal H_p$. Divide homogeneous parts in all variables,
including $Y$, by those rational factors. This proves the claim.
\end{proof}

At $a=b=c=X$ the second logarithm becomes
$B(3X/2)-3B(X/2)$, and both moving shifts vanish. This is a second
proof of Theorem~\ref{thm:dixon}. The three simple terminating tests
on the larger space supply all confluent tests on the diagonal by
specialization. The derivative calculation above makes explicit
what the collision retains.

\subsection{An unconditional obstruction on every higher diagonal}
\label{sec:diagseven}
The local obstruction above depended on the possible vanishing
of $L_3$. A global test at one positive parameter removes that
dependence for repeated independent variables. The key is to vary
the cutoff near zero after specializing the parameters to one.

\begin{theorem}\label{thm:allcollision}
For each $p\ge5$, in the setting of Theorem~\ref{thm:collision},
scalar transfer holds precisely in ranks one and two and on
the full diagonal of rank three.
\end{theorem}
\begin{proof}
The positive cases and all cases with at least two independent
variables have already been treated. For $r\ge4$ set the common
upper parameter equal to $1$. Define rational polynomials
\[
 g(Z)=\prod_{j=1}^{p-1}(1+Z/j)^r,\qquad
 F(0)=0,\qquad F(Z+1)-F(Z)=g(Z).
\]
Existence and uniqueness of $F$ follow by antidifferencing falling
factorials. Using the one-factor notation $c_k(x)=(x)_k/k!$ we have
$c_k(1)=1$ and $c_k(p)^r=g(k)$. The proposed
identity would give
\[
             P(1)F(pN)-N=N^r Q(1,N).
\]
Both sides are analytic at zero and agree at $N=p^i$ for all
$i\ge0$, so their series at zero coincide. Comparing the linear
and cubic terms gives $P(1)p F'(0)=1$ and $F'''(0)=0$.

We prove that the rational number $F'''(0)$ is nonzero by working
over $\mathbb C$. This argument uses the same kernel as the
logistic representation of the Bernoulli polynomials
\href{https://arxiv.org/abs/1009.2396}{recorded by Vignat,
\S2, Corollary 1}. For completeness integrate
$\pi^2 F''(z)/\sin^2(\pi z)$ on the positively oriented rectangle
with vertical sides at $\pm1/2$ and horizontal sides at imaginary
parts $\pm T$. The horizontal integrals tend to zero by exponential
decay. The only residue is $F'''(0)$, because
$\pi^2/\sin^2(\pi z)=z^{-2}+O(1)$. Translating the right edge by
$-1$ in the integral gives
\[
 F'''(0)=\frac{1}{2\pi i}\int_{-1/2-i\infty}^{-1/2+i\infty}
             \frac{\pi^2 g''(z)}{\sin^2(\pi z)}\,dz .
\]
Move this line to real part $-p/2$. Every integer crossed is
a zero of $g''$ of order at least $r-2\ge2$, cancelling the double
pole. The result is
\[
 F'''(0)=\frac{\pi}{2}\int_{\mathbb R}
          \frac{g''(-p/2+it)}{\cosh^2(\pi t)}\,dt .
\]
Pairing $j$ with $p-j$ gives
\[
 g(-p/2+it)=
 \frac{(-1)^{r(p-1)/2}}{((p-1)!)^r}
 \prod_{j=1}^{(p-1)/2}\big(t^2+(p/2-j)^2\big)^r .
\]
The polynomial product has positive coefficients in $t^2$,
including its linear coefficient in $t^2$. Its second derivative
in $t$ is strictly positive everywhere. Differentiating on the
left twice introduces a minus sign, so the integrand has constant
strict sign. This contradicts $F'''(0)=0$.
\end{proof}

\subsection{Unweighted homogeneous parameters}
\label{sec:unweighted}
We next replace the pattern of coincidences by general linear
relations. Work in independent variables $\mathbf x$ and take
homogeneous linear forms $U_i,V_i$ over $\Z_p$, with $V_1=0$ and
each $U_i$ nonzero as a form. Use the notation of
Section~\ref{sec:moving} with $\Omega=1$ and all $\epsilon_i=0$.
Here scalar transfer means \eqref{eq:affine} with restricted analytic
$P,Q$ over $\Q_p$, as an identity after clearing denominators.
There are no primitivity or coprimality hypotheses on the forms.
In rank three write
\[
 (U_1,U_2,U_3)=(x,y,z),\qquad (V_1,V_2,V_3)=(0,b,c).
\]
The lower hypergeometric parameters are $1+b,1+c$.

\begin{theorem}\label{thm:threeclass}
If $b_3b_5\ne0$, scalar transfer in rank three holds if and only if
one of the following identities of linear forms holds,
\begin{align}
 x+y+z&=b+c,\label{eq:sumplane}\\
 \{x,y,z\}&=\{a,a-b,a-c\}\quad\text{as multisets for some }a .
 \label{eq:dixonlist}
\end{align}
Both sufficient conditions work for every $p\ge5$, with an
overconvergent $Q$ divisible by $p^3$. The nonvanishing hypothesis
is satisfied at five.
\end{theorem}

\subsubsection*{Passing to a contiguous upper parameter}
The second family is a specialization of Dixon in
Theorem~\ref{thm:affine}. For the first take $x,y,b,c$ independent
and $z=b+c-x-y$. Put
\[
 A-D=tY+v,\quad t=xy+xz+yz-bc,\quad v=xyz,\quad
 H=zt-v=-z(z-b)(z-c).
\]
Let $\widetilde S_N$ be the sum with $z$ replaced by $1+z$.
Since $(1+z)_k/(z)_k=(z+k)/z$ and
$\sum_{k<N}c_k(A(k)-D(k))=D(N)c_N$, one has
\[
             zt\widetilde S_N=H S_N+D(N)c_N .
\]
Use the scalar $P$ and primitive $\widetilde Q$ of the first
family of Theorem~\ref{thm:affine}. Under dilation $zt,H,D(N)$
each picks up $p^3$ when $N$ is dilated as well. Using
$c_{pN}(p\mathbf x)=c_N e^{R(\mathbf x,N)}$ from
Lemma~\ref{lem:affine}, subtraction yields
\begin{align*}
 H\big(P S_{pN}(p\mathbf x)-S_N(\mathbf x)\big)&=D(N)c_N G(\mathbf x,N),\\
 G(\mathbf x,Y)&=t(z+Y)\widetilde Q(\mathbf x,Y)
                       -(P e^{R(\mathbf x,Y)}-1).
\end{align*}
The apparent poles on dividing by $H$ are removable. Indeed
subtract consecutive lengths and cancel $c_k$ at generic arguments.
Interpolation gives $\mathcal L G=H f$, where $f$ is the
unweighted block in Lemma~\ref{lem:affine}.
On any of $z=0,b,c$ we can cancel $Y+z$ in the resulting equation,
obtaining
\[
 (Y+x)(Y+y)G(Y+1)=(Y+\mu)(Y+\nu)G(Y)
\]
with $\mu,\nu$ the two remaining lower shifts.
On this hyperplane $x,b,c$ are still free and $y=b+c-z-x$.
At $Y=-x$ the right multiplier is a nonzero polynomial, hence
$G(-x)=0$. Successively $Y=-x-j$, $j\ge1$, gives $G(-x-j)=0$.
The identity principle gives $G=0$ on the hyperplane.
Each linear factor of $H$ is therefore removable by an integral
linear change and division by one variable. The other two factors
are distinct, so the same vanishing holds after each division.
These operations preserve overconvergence and the factor $p^3$
in $G$. Now $Q=G/H$ gives the identity even on the exceptional
hyperplanes by specialization. This proves both sufficiency
statements. In particular at $b=c=0$ there is a two-parameter
solution with $z=-x-y$ and
\[
 P=\exp\{2B(x+y)-2B(x)-2B(y)\}.
\]
This case is outside the independent-variable obstruction.

\subsubsection*{What the first two odd degrees force}
For necessity write $B_0=b+c$, $C_0=bc$ and
\[
 A=Y^3+(B_0+s)Y^2+(C_0+t)Y+v,\qquad
 D=Y^3+B_0Y^2+C_0Y.
\]
The block calculation holds directly for any of our forms.
In particular $P-1$ is divisible by $v$ by setting $N=1$.
The block equation has the form
\begin{equation}\label{eq:localclass}
 \mathcal L Q=P e^R(1+A J)-1,\qquad
 R=\sum_i\big(B(Y+U_i)-B(U_i)-B(Y+V_i)+B(V_i)\big).
\end{equation}
Here $J$ is the sum of the partial-block factors $J_t/A$ in
Lemma~\ref{lem:affine}, using a dummy index in place of $t$.
All denominators of $J$ are units near the origin. Hence
\[
             P e^R-1+D Q(Y)\equiv0\pmod A.
\]
All congruences in this argument are in the formal ring at the
origin, separated by total degree since $A$ is homogeneous.
Write $\delta_j=\sum(U_i^j-V_i^j)$, and let $R_j$ denote the
homogeneous part of degree $j$. At degree three
$R_3=3b_3(sY^2+\delta_2Y)$, where
$\delta_2=s^2+2B_0s-2t$. Reducing $D$ to $-sY^2-tY-v$ and
equating the two positive powers of $Y$ gives, with $q_0=Q(0,0)$,
\[
              sq_0=3b_3s,\qquad tq_0=3b_3\delta_2 .
\]
If $s=0$ we are in \eqref{eq:sumplane}. Otherwise
\begin{equation}\label{eq:cthree}
          q_0=3b_3,\qquad 3t=s^2+2B_0s .
\end{equation}
The next test will determine $v$.

Write the degree two part of $Q$ as
\[
                    Q^{[2]}=30b_5Y^2+L Y+q,
\]
where $L,q$ have parameter degrees one and two. Indeed setting
the parameters to zero in \eqref{eq:localclass} gives
\[
 \Delta Q(\mathbf0,Y)=\sum_{i=1}^{p-1}(Y+i/p)^{-3}
                     =\tfrac12\Delta B'''(Y).
\]
The difference of the two primitives is constant, giving the
claimed quadratic coefficient.

We determine $L$ without making a conjecture on double periods.
At parameter degrees zero and one, keeping $Y$ arbitrary, the
right side of \eqref{eq:localclass} depends only on $s,B_0$.
Indeed $P=1$ in these degrees, and every other factor or sum
of products is separately symmetric in the upper and the lower
parameters, so its first variation involves only the two sums.
Compare with the Dixon family having the same lower shifts and
$a=(s+2B_0)/3$. Its upper sum is $3a-B_0=s+B_0$, and it satisfies
\eqref{eq:cthree} with $v$ replaced by
$v_*=a(a-b)(a-c)$. Even when a specialized upper form is zero,
the universal Dixon block identity can be specialized.
Its constant $q_0$ is the same by the universal computation.
The two primitives agree at parameter degree zero by the preceding
difference formula. Subtracting the equations in parameter degree
one therefore leaves $Y^3\Delta(Q-Q_{\rm Dixon})^{[1]}_{\rm par}=0$,
where the subscript indicates only parameter degree. The difference
in that degree is constant in $Y$. Thus both primitives have the
same $L$.

To make the elimination explicit put
\[
 K=R_5+D Q^{[2]},\quad
 R_5=b_5\sum_{i=1}^4\binom5i \delta_iY^{5-i},\quad
 \Phi(K)=s[Y](K\bmod A)-t[Y^2](K\bmod A).
\]
Since $P-1$ and $R$ start at degree three, the degree five
congruence gives $\Phi(K)=0$. The remaining term of $P-1$
is independent of $Y$, and the term $qD$ contributes zero
to $\Phi$. For the reduction put $l=B_0+s$ and $j=C_0+t$.
The entries of the following table are the coefficients of $Y,Y^2$
in the remainder.
\[
 \begin{array}{c|cc}
    &Y&Y^2\\\hline
  Y^3&-j&-l\\
  Y^4&lj-v&l^2-j\\
  Y^5&j^2-l^2j+lv&2lj-l^3-v
 \end{array}
\]
For $\delta_3,\delta_4$ subtract the values at $(B_0,C_0,0)$
from the values at $(l,j,v)$ of
\[
         l^3-3lj+3v,\qquad l^4-4l^2j+2j^2+4lv
\]
respectively. The table follows by multiplication by $Y$ and
replacement of $Y^3$ by $-lY^2-jY-v$.
First substitute $v=v_*$ and $3t=s^2+2B_0s$. The table gives
\[
 0=\Phi(K)=-\frac{s(s-B_0)}{27}
  \big((40B_0+45s)b_5-2L\big)
  \big(s^2+B_0s-2B_0^2+9C_0\big).
\]
Use this identity in the universal Dixon family, where $s,b,c$
are independent. The first and last polynomial factors are
nonzero, so $L=(20B_0+45s/2)b_5$. By the comparison just proved
this formula holds on our family, including the loci where those
factors vanish. With this $L$, the table for general $v$ gives
\[
                    0=\Phi(K)=\tfrac{45}{2}b_5s^2(v-v_*).
\]
Thus $v=v_*$ and $A=(Y+a)(Y+a-b)(Y+a-c)$. Factorization gives
\eqref{eq:dixonlist} including multiplicities.

At five the bound for the terms of $\Delta B$ after
antidifferencing in Section~\ref{sec:three} leaves, modulo $5^4$,
only degrees $1$ through $4$ before antidifferencing.
The first four power sums with zero initial value give
$b_3\equiv-5^2h_2/6$ and
$b_5\equiv-5^3h_4/4\bmod 5^4$.
Here $h_2/5\equiv4$ and $h_4\equiv4\bmod5$.
Thus both coefficients have valuation three.
This completes Theorem~\ref{thm:threeclass}.

\subsection{Fixed lower parameters and uniform consequences}
These obstructions also apply to families of arbitrary rank.
In particular the full homogeneous classification over rational
forms with fixed lower parameters only needs the cubic test.

\begin{corollary}\label{cor:rationalclass}
Suppose $V_i=0$ for all $i$ and the nonzero $U_i$ have rational
coefficients integral at $p$. If $b_3\ne0$, scalar transfer holds
exactly in ranks one and two and in the two cubic cases
\[
       U_1+U_2+U_3=0,\qquad\text{or}\qquad U_1=U_2=U_3.
\]
Consequently for integer forms these are exactly the families with
scalar transfer at every prime $p\ge5$, without any nonvanishing
assumption. For rank three with moving integral lower shifts and
integer upper forms the corresponding uniform list is
\eqref{eq:sumplane} and \eqref{eq:dixonlist}.
\end{corollary}
\begin{proof}
For rank three if $s\ne0$ the equation $3t=s^2$ says
$\sum_{i<j}(U_i-U_j)^2=0$. Evaluate at every coordinate vector
over the rationals to see that the forms coincide.
For $r\ge4$ use \eqref{eq:localclass} in rank $r$. The relation
$P-1\in(\prod U_i)$ at the first cutoff and the degree $r$ of
$A,D$ force $R_3=0$. In particular $\sum_i U_i^2=0$, impossible
over the rationals. Sufficiency is by specialization of the
positive cases above and of the rank one and two transfers.
For simultaneous transfer simply test at five and apply those
same constructions at every prime. For \eqref{eq:dixonlist} the
common $a$ must itself occur among the upper forms.
\end{proof}

\subsection{All ranks with moving lower shifts}
The same local test has a connection with equal sums of like
powers. Return to the unweighted homogeneous setting of
Section~\ref{sec:unweighted}. Put $v=\prod_iU_i$. The condition
\begin{equation}\label{eq:idealPTE}
 A-D=v
 \quad\Longleftrightarrow\quad
 \sum_i U_i^j=\sum_i V_i^j\qquad(1\le j<r)
\end{equation}
follows from Newton's identities. In one variable with integer
coefficients this is the ideal Prouhet--Tarry--Escott problem,
allowing multisets. For background see
\href{https://arxiv.org/abs/2304.11254}{Coppersmith, Mossinghoff,
Scheinerman and VanderKam}. For instance
$(1,2,8,9)X$ and $(0,5,5,10)X$ give $A-D=144X^4$.
The next result characterizes transfer without requiring a
parametrization of the solutions of that Diophantine problem.

\begin{theorem}\label{thm:highclass}
Let $r\ge4$. Assume the following coefficients of $B$ are nonzero,
\[
\begin{array}{c|c}
 r & \text{indices}\\\hline
 \text{even} & r-1,\ r+1\\
 5 & 3,\ 5,\ 7,\ 9\\
 \text{odd},\ r\ge7 & r-2,\ r+2 .
\end{array}
\]
Then scalar transfer holds precisely under \eqref{eq:idealPTE}
or in the following additional family of rank five,
\begin{equation}\label{eq:rank5reflection}
 a=\tfrac25\sum_i V_i,\qquad
       \{U_i\}=\{a-V_i\}\quad\text{as multisets}.
\end{equation}
In the latter case $a$ occurs among the $U_i$ and so is integral
even at five. Both constructions give overconvergent $P,Q$ with
$Q$ divisible by $p^3$ for every $p\ge5$, regardless of the
nonvanishing hypotheses.
\end{theorem}

\subsubsection*{The constant difference and the first obstruction}
For \eqref{eq:idealPTE}, telescoping gives $v S_N=D(N)c_N$.
Dilation cancels $p^r$ between $v$ and $D$. Thus take
\[
                    P=1,\qquad Q=(e^R-1)/v .
\]
Indeed all $\delta_j$ are integrally divisible by $v$, since the
power sums are integer polynomials in the elementary symmetric
functions, and only the final elementary symmetric functions
differ. The degree $j$ term of $R$ is
$b_j\sum_{i=1}^{j-1}\binom ji\delta_iY^{j-i}$, so dividing by $v$
preserves the factor $p^3$ and overconvergence, shifting the
degrees by $r$. Multiplication by $(e^R-1)/R$ preserves both
properties as well.

Conversely, \eqref{eq:localclass} implies
$\log P+R\in(A,D)$ and $P-1\in(v)$, with formal logarithm at
the origin. If $j<r$ is one of the indicated indices, degree $j$
forces $\delta_i=0$ for $1\le i<j$. Thus
\[
  A-D=\begin{cases}
   tY+v&\text{for even }r,\\
   sY^2+tY+v&\text{for odd }r.
  \end{cases}
\]
We also have
\begin{equation}\label{eq:primitivezero}
 Q(\mathbf0,Y)=\mathrm{constant}
      +\frac{(-1)^{r-1}}{(r-1)!}B^{(r)}(Y)
\end{equation}
by setting the parameters to zero and taking differences.
The positive powers in the next two degrees are decisive.

\subsubsection*{Even rank}
Here $\delta_{r-1}=(r-1)t$ by Newton's identities. At total
degree $r+1$ the congruence modulo $A$ reduces to
\[
 (P-1)^{[r+1]}+
 b_{r+1}\left\{\binom{r+1}{2}(r-1)tY^2+(r+1)\delta_rY\right\}
 -(tY+v)Q^{[1]}\equiv0\pmod A .
\]
The brackets denote total degree as before. No product of
nonconstant terms of $P,e^R$ occurs in this degree, and the
displayed expression has $Y$-degree below $r$. By
\eqref{eq:primitivezero}, $[Y]Q^{[1]}=-r(r+1)b_{r+1}$.
The coefficient of $Y^2$ therefore gives
$r(r+1)^2b_{r+1}t/2=0$. This forces $t=0$.

\subsubsection*{Odd rank}
We have $\delta_{r-2}=(r-2)s$. In degree $r+2$ the
positive powers of $Y$ in
\[
 R_{r+2}-(sY^2+tY+v)Q^{[2]}
\]
must vanish. Indeed this polynomial has $Y$-degree at most
four, below $r$, and products of two terms of degree at least
$r$ cannot contribute. By \eqref{eq:primitivezero},
$[Y^2]Q^{[2]}=r(r+1)(r+2)b_{r+2}/2$.
Consequently the coefficient of $Y^4$ gives
\[
 0=\left(\binom{r+2}{4}(r-2)-\frac{r(r+1)(r+2)}{2}\right)b_{r+2}s
   =\frac{r(r+1)(r+2)^2(r-5)}{24}b_{r+2}s .
\]
If $s=0$, then $\delta_{r-1}=-(r-1)t$. The coefficient of $Y^3$
now gives
\[
 0=-\left(\binom{r+2}{3}(r-1)+\frac{r(r+1)(r+2)}2\right)b_{r+2}t .
\]
This forces $t=0$, leaving only $r=5$, $s\ne0$ to consider.

\subsubsection*{The exceptional coefficient in rank five}
For this calculation alone work formally over $\Q_p$ and put
$h=\sum V_i/5$, $Z=Y+h$, $u_i=U_i-h$, $w_i=V_i-h$.
Both lists have sum zero. Write
\[
 D=Z^5+\alpha Z^3+\beta Z^2+\gamma Z+d,\qquad
 A-D=sZ^2+t'Z+e-d .
\]
Here $d,e$ are the respective constant terms in $Z$. Put
$\eta_j=\sum(u_i^j-w_i^j)$. The positive powers of $Z$ in $R_j$
are $b_j\sum_{i=1}^{j-1}\binom ji\eta_i Z^{j-i}$.
Neither $P-1$ nor $R$ has terms below degree five.
For computations of the moments use the formal identity at infinity
\[
 \log(A/D)=\sum_{j\ge1}(-1)^{j-1}\eta_j Z^{-j}/j .
\]
In particular $\eta_3=3s$ and $\eta_4=-4t'$. Comparing $Z^2,Z$
in degree five gives $q_0s=30b_5s$ and $q_0t'=-20b_5t'$,
so $t'=0$.

In these coordinates the part of $Q$ linear in the parameters
is independent of $Z$. In fact, in \eqref{eq:localclass}
both leading polynomials are $Z^5$ through parameter degree one.
The partial blocks depend on the shifted lists through $Z+u_i$
and $Z+w_i$. Their first variations vanish by separate symmetry
and the vanishing of both sums. The degree one part of $P e^R$
in the parameters is zero for the same reason, since also
$\sum_i(U_i-V_i)=0$. Consequently $Z^5\Delta$ annihilates the
linear part of $Q$. This reasoning with $Z$ as analytic variable
uses only a finite Taylor expansion in the parameters at zero.
It remains valid if $h$ has a denominator at five, since each
parameter coefficient is a finite sum of derivatives of restricted
series in $Z$.

Now $\eta_6=6\beta s+3s^2$ by the logarithm above, since
$[Z^{-6}](A/D)=-\beta s$ and the quadratic term of the
logarithm subtracts $s^2/2$. The coefficient of $Z$ in degree
seven gives $7b_7\eta_6=0$, as $Q^{[2]}$ has no $Z$ term.
Hence $s=-2\beta\ne0$ and
\[
 A=Z^5+\alpha Z^3-\beta Z^2+\gamma Z+e.
\]
The last test distinguishes the two constant terms. We have
$\eta_8=-8\beta(d+e)$, obtained by subtracting $[Z^{-8}]$
in the logarithms of $A/Z^5$ and $D/Z^5$.
By \eqref{eq:primitivezero} and the first variation,
\[
 Q^{[4]}=630 b_9 Z^4+q_2 Z^2+q_3 Z+q_4 .
\]
Reduce $R_9+(2\beta Z^2+d-e)Q^{[4]}$ modulo $A$.
The coefficient before reduction of $Z^6$ is
$( -6\binom93+1260 )\beta b_9=756\beta b_9$ and that of
$Z^5$ is zero. Use
$Z^6\equiv-\alpha Z^4+\beta Z^3-\gamma Z^2-eZ$.
Since $\eta_6=0$, the coefficients of $Z^3,Z$ give
\begin{align*}
 0&=756\beta^2 b_9+2\beta q_3,\\
 0&=-72\beta(d+e)b_9-756\beta e b_9+(d-e)q_3 .
\end{align*}
Eliminating $q_3$ gives $-450\beta b_9(d+e)=0$.
Thus $e=-d$ and the centered upper list is the negative of the
centered lower list, as asserted in \eqref{eq:rank5reflection}.

\subsubsection*{Removing the Dougall weight}
Conversely set $h=a/2$ in \eqref{eq:rank5reflection} and write
the upper forms as $2h,b_1,b_2,b_3,b_4$, with $\sum b_i=3h$.
First work universally in $h,b_1,b_2,b_3$, setting
$b_4=3h-b_1-b_2-b_3$. In the last family of
Theorem~\ref{thm:affine} the auxiliary forms $u,v$ both equal
$h$. The extra upper and lower $1+h$ cancel. The remaining
weight is $2(Y+h)^2$ and the endpoint acquires one extra
factor $N+h$. Denote the weighted sum by $\widetilde S_N$
and its transfer functions by $P,\widetilde Q$.

In centered coordinates $A(Z-h)=-D(-Z-h)$.
The centered lists have sum zero, so
\[
 A(Y)-D(Y)=s(Y+h)^2+H,\qquad
 H=2h\prod_{i=1}^4(b_i-h).
\]
Telescoping now gives
\[
 \tfrac{s}{2}\widetilde S_N+H S_N=D(N)c_N.
\]
Under dilation $s$ has degree three and $H$ degree five.
Subtracting the two identities with the indicated factors gives
\begin{align*}
 H\big(P S_{pN}(p\mathbf x)-S_N(\mathbf x)\big)
    &=D(N)c_N G(\mathbf x,N),\\
 G(\mathbf x,Y)&=P e^R-1-\tfrac{s}{2}(Y+h)\widetilde Q(\mathbf x,Y).
\end{align*}
As in the cubic case $\mathcal L G=H f$. On $h=0$ cancel
the common factor $Y$ of $A,D$. Among the four remaining upper
forms $b_i$ with sum zero take $b_1$. It is distinct from all
remaining lower shifts $-b_i$. On $b_i=h$ cancel the common
factor $Y+h$. Among the three other $b_j$ with sum $2h$, choose
one of them. It is distinct from zero and from all three shifts
$2h-b_j$ as forms in the free variables. In either case evaluate
at the negative of the chosen form and then at its negative minus
each positive integer. The same iteration as in rank three forces
$G=0$ on the hyperplane. The five factors of $H$ are primitive
and pairwise nonproportional. Successive division thus gives
$Q=G/H$ overconvergent and divisible by $p^3$.
Specializing the universal parameters finishes the proof of
Theorem~\ref{thm:highclass}.

\subsection{An unconditional classification simultaneous in the prime}
For the uniform problem it suffices to use one prime for all
the obstructions. We give the valuation argument so that no
general conjecture on $p$-adic $L$-values enters the result.

Write $\mathcal B_k$ for the Bernoulli numbers defined by
$T/(e^T-1)=\sum_{k\ge0}\mathcal B_k T^k/k!$.
We use Kummer's Bernoulli criterion as the convention for
regularity, namely $\mathcal B_k$ is a $p$-adic unit at every
even $2\le k\le p-3$. In particular five is regular.

\begin{lemma}\label{lem:allfive}
For every odd $s\ge3$, $b_s\ne0$ at every regular $p\ge5$.
At arbitrary $p\ge5$ the same conclusion holds when $p-1\mid s-1$,
or when the even representative $k$ of $1-s$ between $2$ and
$p-3$ has $\mathcal B_k$ a $p$-adic unit.
\end{lemma}
\begin{proof}
Set $m=s-1$, $e=v_p(m)$ and
$T_j=\sum_{1\le k<p^j,\ p\nmid k} k^{-m}$. Lift each $k$ to
$k+\lambda p^j$ for $0\le\lambda<p$. We claim
\[
 T_{j+1}\equiv pT_j\pmod{p^{j+2+e}}\qquad(j\ge1).
\]
Indeed the linear term contains $mp^j\sum\lambda$
and the sum of $k^{-m-1}$ vanishes modulo $p$ by pairing.
The quadratic term contains $p^{2j}\binom{-m}2\sum\lambda^2$
of valuation at least $2j+1+e$. In degree $i\ge3$ use
$v_p\binom{-m}i\ge e-v_p(i)$ and
$ij-v_p(i)\ge j+2$. If $p-1\mid m$ then
$T_1\equiv-1\bmod p$, so $T_j/p^j$ has valuation $-1$
for every $j$.

Otherwise take $k\equiv-m\bmod(p-1)$ with $2\le k\le p-3$.
For $1\le i<p$ write $i=\omega(i)(1+\xi_i)$ with
$\xi_i\in p\Z_p$. The same binomial bound gives
$(1+\xi_i)^{-m}\equiv1-m\xi_i$ modulo $p^{2+e}$.
Since $\sum_i\omega(i)^{-m}=\sum_i\omega(i)^k=0$, expanding
both negative and positive powers gives
\[
 \frac{T_1}{pm}\equiv-\sum_{i=1}^{p-1}\omega(i)^k\frac{\xi_i}{p}
 \equiv-\frac1{pk}\sum_{i=1}^{p-1}i^k
 \equiv-\frac{\mathcal B_k}{k}\pmod p .
\]
For the last step compare the coefficient of $T^k/k!$ in
\[
 \sum_{i=0}^{p-1}e^{iT}=\frac{e^{pT}-1}{T}\frac{T}{e^T-1}.
\]
Through degree $k$, the second factor is integral by inversion
of the series for $(e^T-1)/T$ and the first is $p$ modulo $p^2$.
If $\mathcal B_k$ is a unit, the lifting congruence thus keeps
$T_j/(p^jm)$ a unit. In both cases \eqref{eq:avg} and
$b_s=-p^s L_s/s$ prove the claim.
\end{proof}

\begin{corollary}\label{cor:classificationfive}
Let all forms have integer coefficients, with $V_1=0$ and no
identically zero upper form. For unweighted homogeneous parameters
scalar transfer at five is equivalent to scalar transfer at all
$p\ge5$. The same list also classifies
transfer at any single regular $p\ge5$ for forms over $\Z_p$.
\[
 \begin{array}{c|l}
 r & \text{condition}\\\hline
 1,2 & \text{arbitrary}\\
 3 & \eqref{eq:sumplane}\ \text{or}\ \eqref{eq:dixonlist}\\
 5 & \eqref{eq:idealPTE}\ \text{or}\ \eqref{eq:rank5reflection}\\
 4\ \text{and all }r\ge6 & \eqref{eq:idealPTE}.
 \end{array}
\]
\end{corollary}
\begin{proof}
For rank two put $(U_1,U_2)=(x,y)$ and $V_2=b$.
Use the two terminating faces
$x=-m$ and $y=-m$ with independent parameters $x,y,b$.
The Chu--Vandermonde formula on the first face gives
$(1+b-y)_m/(1+b)_m$, and the product rule in
Theorem~\ref{thm:affine} gives the required value of
$\log P$ at $x=-m$ as
\[
 B(b+m)-B(b)-B(b-y+m)+B(b-y)
              =-\nabla_{x,y}B(b).
\]
Take $P=\exp(-\nabla_{x,y}B(b))$. Symmetry gives the other face, so
Lemma~\ref{lem:affine} applies, followed by specialization.
Rank one follows from \eqref{eq:idealPTE}. For all other ranks
use Theorems~\ref{thm:threeclass} and \ref{thm:highclass} at
five by Lemma~\ref{lem:allfive}. All resulting identities of
integer forms hold over the rationals and the distinguished
parameter $a$ in either reflection is itself an upper form.
The positive constructions therefore apply at every prime.
For the single-prime assertion run the two theorems over
$\Z_p$ directly, using the lemma at that regular prime.
\end{proof}

There is also a restriction at a single arbitrary prime which
uses none of the small nonvanishing hypotheses. If transfer holds with $V_i=0$ and
$r\ge3$, every pair of upper forms must span all the others over
$\Q_p$. Indeed set the chosen two forms to zero in
$\log P+R\in(A,Y^r)$. Now $Y^2$ divides both generators.
The coefficient of $Y$ gives $\sum_i(B'(U_i)-B'(0))=0$ on
that intersection. In each degree $m=(p-1)p^j$,
Lemma~\ref{lem:allfive} forces $\sum_i U_i^m=0$ there.
If any form survived, choose a point on the intersection with
a nonzero value, then scale so all values are integral and at
least one is a unit. As $j\to\infty$ the sum tends to the
positive number of units, a contradiction. This proves the
span assertion by linear algebra. The classification above
does not cover arbitrary affine offsets or polynomial weights.

\subsection{Homogeneous polynomial weights in arbitrary rank}
\label{sec:weights8}
The gap between the rank and the degree in the summation index
controls a much larger class of problems. The point is that a
weight produces one order at infinity, while the discrepancy
between the two parameter lists produces a second order. Except
at a specific pair of orders the two must agree.

Keep the hypotheses on $U_i,V_i$ from
Section~\ref{sec:unweighted}. All offsets are zero for now.
Take a nonzero homogeneous polynomial $\Omega(\mathbf x,Y)$ of
total degree $e$ over $\Z_p$, and use $S_N$ as in
Section~\ref{sec:moving}. Write
\[
 T=A-D,\quad l=\deg_Y\Omega,\quad m=r-l,\quad
 n=r-\deg_Y T,\qquad W=\Omega/D,\quad H=T/D .
\]
The polynomial $T$ is nonzero since $T(0)=\prod_i U_i$.
A transfer for this weight means \eqref{eq:affine} with
$\ell=e$ and restricted $P,Q$ over $\Q_p$. We allow $e>l$.
For example, a common parameter factor in the weight can
change $e$ without changing $m$.

\begin{theorem}\label{thm:weightgap8}
Let $p\ge5$ be regular and $m\ge4$. If a transfer exists,
one of the following holds over the field of rational functions
of the parameters.
\begin{enumerate}
\item $T$ is proportional to $\Omega$ as a polynomial in $Y$.
In this case transfer holds with $P=1$ and integral overconvergent
$Q\in p^3\Z_p\langle\mathbf x,Y\rangle$ at every $p\ge5$ at
which the data are integral.
\item $(m,n)=(5,3)$ and $T/\Omega$ is a quadratic polynomial in
$Y$ with nonzero leading coefficient. This is a necessary
condition in this exceptional case.
\end{enumerate}
The same alternatives are necessary for simultaneous transfer
of integer data, by testing at five. For $m\ne5$ this gives
a complete criterion for simultaneous transfer.
\end{theorem}

\begin{proof}
The proof has four steps. We first record the block identity in
a form where both orders can be read off. We then justify removal
of a common power of a parameter. This is needed because a
primitive could a priori acquire a pole in that division.

\smallskip\noindent\emph{The block.}
With $R$ as in \eqref{eq:localclass}, put
\[
 J_W=\sum_{t=1}^{p-1}W(Y+t/p)\prod_{j=1}^{t-1}(1+H(Y+j/p)).
\]
Each shifted denominator is invertible in the restricted algebra
over $\Q_p$, since its factors have nonzero constant term of
absolute value $p$ and integral linear part. For $k\ge0$ and
$1\le t<p$, splitting off the first numerator and last denominator
in the block gives
\[
 \frac{c_{pk+t}(p\mathbf x)\Omega(p\mathbf x,pk+t)}
      {p^e c_k(\mathbf x)}
 = e^{R(\mathbf x,k)} A(k) W(k+t/p)
                 \prod_{j=1}^{t-1}(1+H(k+j/p)).
\]
The term at $t=0$ is $e^R\Omega(\mathbf x,k)$. Subtract consecutive
lengths in the transfer, cancel $c_k$ generically, and interpolate
in $k$. The result and its division by $D$ are
\begin{align}
 \Omega(Pe^R-1)+D Q&=A\{Q(Y+1)-Pe^R J_W\},\label{eq:weightblock8}\\
 \Delta Q+H Q(Y+1)&=W(Pe^R-1)+(1+H)Pe^R J_W.\label{eq:weightpole8}
\end{align}
The second equation will be read in Laurent series in $Y$
coefficient by coefficient in the parameters.

\smallskip\noindent\emph{Removal of parameter factors when $m\ne n$.}
Specialize $\mathbf x=z\mathbf c$ with $\mathbf c\in\Z_p^t$,
where $t$ is the number of variables, away from the zeros of the
leading coefficients of $\Omega,T$ and $\prod_i U_i$. Such
directions are Zariski dense. Write $a\ne0$ for the coefficient
of $Y^l$ in $\Omega(\mathbf c,Y)$ and $\tau\ne0$ for that of
$Y^{r-n}$ in $T(\mathbf c,Y)$. Replace $\Omega$ by
$\Omega/(a z^{e-l})$ and $Q$ by $Q/(a z^{e-l})$, using the
same letters below. These operations preserve both block equations.
Now $\Omega$ is monic of degree $l$, homogeneous of total
degree $l$ in $z,Y$. We have
\[
 W=Y^{-m}+O(z),\qquad H=\tau z^n Y^{-n}+O(z^{n+1}),
 \qquad R=O(z^n).
\]
Indeed expansion of the logarithm of $A/D$ at infinity gives
\[
 \log(1+H)=\sum_{j\ge1}\frac{(-1)^{j-1}}j\delta_j Y^{-j},
 \qquad \delta_j=\sum_i (U_i^j-V_i^j).
\]
Thus $\delta_j=0$ for $j<n$ and
$\delta_n=(-1)^{n-1}n\tau z^n$. The assertion on $R$ follows
by expanding each $B(Y+U_i)-B(U_i)$ and subtracting the
corresponding lower terms.

Suppose the divided $Q$ starts with $z^{-b}q(Y)$, $b>0$.
Its coefficients in $z$ remain restricted series in $Y$.
Equation~\eqref{eq:weightpole8} forces $\Delta q=0$, whence
$q$ is a nonzero constant by the identity principle. Up to degree
$n-1$ in $z$, the earliest pole on the left is therefore
$\tau q Y^{-n}$ in degree $n-b$. On the right, $J_W$ has no
pole in $Y$. The first possible pole before degree $n$ must
come from $P-1$, and at its first such degree the pole is a
nonzero multiple of $Y^{-m}$. Since $m\ne n$ the two earliest
poles cannot agree, even if their degrees in $z$ coincide.
Thus the divided primitive is restricted.

\smallskip\noindent\emph{Comparing the two orders.}
Continue to suppose $n\ne m$. Equation~\eqref{eq:weightblock8}
in total degrees less than $r$ gives $Pe^R-1$ of order at least
$m$ at the origin. In particular $P(0)=1$. At $z=0$,
\eqref{eq:weightpole8} gives
\[
 \Delta Q(0,Y)=\sum_{t=1}^{p-1}(Y+t/p)^{-m},\qquad
 Q(0,Y)=\text{constant}+\frac{(-1)^{m-1}}{(m-1)!}B^{(m)}(Y).
\]
The second identity follows by differentiating $\Delta B$.

Let $s$ be the smallest odd integer strictly greater than $n$.
The top $Y$-power of $R_s$, the homogeneous component of degree $s$,
is
\[
        b_s\binom{s}{n}(-1)^{n-1} n\tau z^nY^{s-n}.
\]
It is nonzero by Lemma~\ref{lem:allfive}. If $s<m$ this contradicts
the order of $Pe^R-1$, since $P$ is independent of $Y$.
In particular $n=1,2$ are excluded.

For any odd $j$ with $\max(m,n)<j<m+n-1$, take the part of
degree $l+j$ in \eqref{eq:weightblock8} modulo $A$. It gives
\[
 \Omega[Pe^R-1]^{[j]}-T Q^{[j-m]}\equiv0\pmod A,
\]
where square superscripts denote total degree. Both terms have
$Y$-degree at most $l+j-n<r$, since every parameter term of
$R$ has degree at least $n$ in $z$. Hence this is a polynomial
identity. The coefficient of $z^nY^{l+j-n}$ in the first term
comes only from the leading term of $\Omega$ and $R_j$.
In the second it comes only from the leading term of $T$ and
$Q(0,Y)$. Cancelling $b_j\tau$ gives
\[
 (-1)^{n-1} n\binom{j}{n}
       =(-1)^{m-1} m\binom{j}{m}.
\]
The absolute values are $j$ times binomial coefficients of
order $j-1$. Strict increase up to the middle and symmetry
imply $n=m$ or $m+n=j+1$, both excluded.
If $\min(n,m)\ge4$, the first odd integer strictly greater
than $\max(n,m)$ lies in this interval. For $n=3$ the first
test was $s=5$, leaving $m=4,5$ only. At $m=4$ choose $j=5$.
Thus only $n=3,m=5$ survives. In that case degree $l+5$ yields
\[
 \Omega\{P^{[5]}+R_5\}=TQ(0,0).
\]
Indeed the earlier degrees of $P-1$ vanish since $R$ starts
in total degree five, and the two sides have $Y$-degree at most
$l+2<r$. The leading term forces $Q(0,0)=30 b_5\ne0$ in the
normalized variables. Polynomial division over the parameter
fraction field now gives $\Omega\mid T$, since the remainder
vanishes on all the chosen directions.

\smallskip\noindent\emph{Equal orders and sufficiency.}
Suppose $m=n$. Return to the original weight and write $a_0,\tau_0$
for the leading coefficients of $\Omega,T$ in $Y$.
Telescoping gives
\[
 \sum_{k<N} c_k T(k)=D(N)c_N .
\]
Hence $T$ admits transfer with any $P$ and primitive $Pe^R-1$.
Multiplication of a weight by a homogeneous parameter polynomial
preserves transfer with that same $P$, since its dilation factor
cancels against the new normalization. Therefore
$\tau_0\Omega-a_0 T$ admits transfer as well. If nonzero, its
smaller $Y$-degree would give a new gap strictly greater than
$n\ge4$, which we have just excluded. Thus $T$ and $\Omega$
are proportional.

Write $T=g T_0$ with $g$ the content in $\Z_p[\mathbf x]$
and $T_0$ primitive as a polynomial in $Y$. By Gauss's lemma
$\Omega=d T_0$ with $d\in\Z_p[\mathbf x]$. Both $g,d$ are
homogeneous, since the factors of a homogeneous polynomial
in a polynomial ring over a domain can be chosen homogeneous.
Every $\delta_i$ belongs to the ideal of the coefficients of
$T$, by the integral Newton recursions. Consequently $R/g$
is overconvergent and divisible by $p^3$ by the estimates on
$B$. Explicitly the quotient in each degree is formed from
integral polynomials $\delta_i/g$ and the original coefficient
$b_j$, with a fixed shift of degrees. The telescoping identity
gives the desired choice
\[
                 P=1,\qquad Q=\frac d g (e^R-1).
\]
The factor $(e^R-1)/R$ is integral and overconvergent, which
finishes the proof.
\end{proof}

\begin{corollary}\label{cor:irreg8}
For an arbitrary prime $p\ge5$, let $L$ be the maximum length of
a run of consecutive indices in $2,4,\ldots,p-3$ at which
$\mathcal B_i$ is not a $p$-adic unit. Set $L=0$ for an empty
set. If $m\ge4L+6$, transfer is equivalent to proportionality
of $T$ and $\Omega$, even when $p$ is irregular.
\end{corollary}
\begin{proof}
Among any $L+1$ consecutive odd indices $s\ge3$ at least one
$b_s$ is nonzero by Lemma~\ref{lem:allfive}. Indeed the residue
of $1-s$ moves by $-2$, and the residue zero is always allowed.
Repeat the proof of Theorem~\ref{thm:weightgap8}. For $n\ne m$
the removal of parameter factors is independent of regularity.
If $n\le2L+3$, choose an odd $s$ with $b_s\ne0$ and
$n<s\le n+2(L+1)<m$. The term of $Y$-degree $s-n$ in $R_s$
is nonzero and the total degree test fails. If $n\ge2L+4$,
choose instead $j$ with $b_j\ne0$ and
\[
 \max(m,n)<j\le\max(m,n)+2(L+1)<m+n-1.
\]
The same binomial contradiction applies. Subtraction of the
leading term when $m=n$ only increases the gap.
\end{proof}

\subsection{The quadratic exception and a sixth parameter}
\label{sec:fiveweight8}
The restriction to a quadratic quotient at gap five leads to a
second reflection. It can be extracted from the same Dougall
summation as the unweighted quintuple. An extra term of that
summation must be retained when the weight is linear.

\begin{theorem}\label{thm:fiveweight8}
Let $m=5$, and suppose $T$ and $\Omega$ are not proportional.
Remove the monic greatest common divisor $C$ of $A,D,\Omega$
in the index $Y$, writing $A_*=A/C$, $D_*=D/C$,
$\Omega_*=\Omega/C$. Let $k=\deg_Y A_*$. At a regular prime
$p\ge5$, transfer holds precisely under the following conditions.
\begin{enumerate}
\item $k=5$ or $6$. For some linear form $h$ the two remaining
lists each have sum $kh$, and the upper list is the reflection
of the lower list by $v\mapsto 2h-v$.
\item $\Omega_*$ is a parameter multiple of $1$ for $k=5$,
and of $Y+h$ for $k=6$.
\end{enumerate}
The sufficient conditions work for all $p\ge5$ with integral
forms and weights. Together with Theorem~\ref{thm:weightgap8}
this classifies all homogeneous weights of gap at least four
for integer data simultaneously in the prime.
\end{theorem}
\begin{proof}
Since $C$ is a product of matched factors with nonzero shifts,
$c_j C(j)=C(0)c^*_j$ and $D(N)c_N=C(0)D_*(N)c_N^*$.
Thus one may cancel $C(0)$ on both sides after accounting for
its homogeneous degree. By the preceding proof $T/\Omega$ is
quadratic. Consequently $\Omega_*$ is coprime to $A_*$ in
the index, since any shared index factor would divide $D_*$ too.

\smallskip\noindent\emph{Bounding the remaining rank.}
Work along a generic ray $\mathbf x=z\mathbf c$ and normalize
the reduced weight to be monic as in the proof of
Theorem~\ref{thm:weightgap8}. The same pole argument applies
since $m=5,n=3$. For this proof omit stars and put $L=T/\Omega$.
By \eqref{eq:weightblock8},
\[
                 Pe^R-1-LQ\equiv0\pmod A .
\]
Indeed $D=A-\Omega L$, and in each homogeneous degree one
cancels $\Omega$ over the fraction field of the parameters and
then uses monic division. Write $Z=Y+h$, choosing $h$ so that
\[
 W=\Omega/D=Z^{-5}(1+O(Z^{-2})),\qquad
 h=\tfrac15\bigg(\sum_i V_i-[Y^{k-6}]\Omega\bigg),
\]
with a negative-index coefficient read as zero. Write
$L=s Z^2+t Z+e_0$, with $s\ne0$. In centered coordinates set
$\eta_j=\sum_i((U_i-h)^j-(V_i-h)^j)$.
As $\log(1+LW)=\sum_{j\ge1}(-1)^{j-1}\eta_j Z^{-j}/j$,
we have $\eta_1=\eta_2=0$, $\eta_3=3s$ and $\eta_4=-4t$.
The positive powers of $Z$ in $R_j$ are obtained by binomial
expansion using these $\eta_i$. Degree five in the congruence
gives $30 b_5 s=Q(0,0)s$ and $-20 b_5 t=Q(0,0)t$, so $t=0$.

In the centered variable the parameter-linear part of $Q$ is
constant in $Z$. Indeed $W$ has no parameter-linear term and
$H=LW$ starts in parameter degree three. Equation
\eqref{eq:weightpole8} in degree one in $z$ gives zero forward
difference. At five this change of variables is used only
coefficientwise in $z$, so its possibly nonintegral slope is
harmless. Also the formula for $Q(0,Y)$ above gives
\[
 Q^{[4]}=630 b_9 Z^4+q_2 Z^2+q_3 Z+q_4 .
\]
Both $P-1$ and $R$ start in total degree five. Thus in degree
nine the polynomial $(P-1)^{[9]}+R_9-LQ^{[4]}$ is divisible
by $A$. Its degree in $Z$ is at most six, with coefficients
of $Z^6,Z^5$ equal to $-378s b_9,0$, since
$3\binom93-630=-378$ and $\eta_4=0$. The leading coefficient
is nonzero, proving $k\le6$. Each statement on generic rays is
an identity of rational functions by density.

\smallskip\noindent\emph{The two possible reflections.}
At $k=5$ the reduced weight is a parameter factor. After
the normalization above its primitive is restricted on the ray.
The degree-five calculation in the proof of
Theorem~\ref{thm:highclass} applies there and gives the
unweighted reflected list. At $k=6$ the degree-nine polynomial
equals $-378s b_9 A$. Its zero coefficient at $Z^5$ shows that
the centered lists have sum zero. By the definition of $h$
the monic weight is then $Z$. Write
\[
 D=Z^6+\alpha Z^4+\beta Z^3+\gamma Z^2+dZ+f_0,\qquad
 A=D+s Z^3+e_0 Z .
\]
In degree seven the congruence has $Z$-degree at most four.
By the vanishing of the parameter-linear variation just proved,
the coefficient of $Z$ is $7b_7\eta_6=0$. Expanding the logarithm
at infinity gives $\eta_6=6\beta s+3s^2$, hence $s=-2\beta$.
The same expansion gives $\eta_8=-8\beta(2d+e_0)$.
For clarity, at degree eight in $\log(A/Z^6)-\log(D/Z^6)$
the product of the cubic and quintic coefficients contributes
$\beta(2d+e_0)$, the term with two cubic coefficients cancels,
and the remaining terms agree.
Now the $Z^3,Z$ coefficients of the degree-nine identity give
\begin{align*}
 2\beta q_3&=-756\beta^2 b_9,\\
 -72\beta(2d+e_0)b_9-e_0 q_3&=756\beta(d+e_0)b_9 .
\end{align*}
Eliminating $q_3$ gives $2d+e_0=0$, so $A(Z-h)=D(-Z-h)$
in the original index notation. This proves necessity.

\smallskip\noindent\emph{Producing the linear weight.}
At rank five use Corollary~\ref{cor:classificationfive}.
At rank six a zero lower shift forces $a=2h$ to occur in the
upper list. Work universally with upper entries
$a,b_1,\ldots,b_4,u$ where $u=2a-\sum b_i$ and lower shifts
the reflections in $h$. Set $c=u-h$, $v=a-u$, and $Z=Y+h$.
The difference $T$ is odd in $Z$ with degree at most three,
since the centered lists have sum zero. Write $T=sZ^3+e_0 Z$.
The fourth family in Theorem~\ref{thm:affine}, on undoing
the shift of $u$, gives transfer for the weight
\[
 (Y+u)(a+2Y)(Y+v)=2Z(Z^2-c^2)
\]
with primitive $(Y+u)\widetilde Q$ and its multiplier $P$.
Subtracting $s/2$ times this weight from $T$ leaves $K Z$ with
\[
 K=e_0+sc^2=2u\prod_{i=1}^4(a-b_i-u).
\]
The last equality follows by evaluating $T$ at $Y=-u$.
Hence $KZ$ has primitive
$G=Pe^R-1-(s/2)(Y+u)\widetilde Q$ for the same $P$.
On every factor of $K$ the block equation reduces to
$A G(Y+1)=D G(Y)$. In each case some upper entry $b_j$
is different as a form from every lower shift. On $u=0$ use
$b_1$ with $\sum b_i=2a$. On $a-b_i-u=0$ the other three
$b_j$ have sum $a$, and any of them works. Substitution of
$Y=-b_j,-b_j-1,\ldots$ forces $G$ to vanish there identically.
The factors of $K$ are distinct primitive linear forms, so
successive division is integral and preserves overconvergence
and the factor $p^3$. This gives $G/K$ for the weight $Z$.
The argument specializes even if $K$ vanishes. Finally a
homogeneous parameter multiplier of the weight multiplies the
primitive by that same factor, and the matched factors removed
at the start can be restored. This proves sufficiency.
\end{proof}

\subsection{A classification with upper offsets zero and one}
\label{sec:offsets8}
The extra quadratic case can be excluded entirely for unweighted
sums with a mixture of the two offsets in
Section~\ref{sec:moving}. A factor cancelled in the summand
must still be retained in the endpoint. This imposes a reflection
condition even on an otherwise telescoping family.

\begin{theorem}\label{thm:offset8}
Let all $U_i$ be nonzero forms, $V_1=0$ and $\Omega=1$ in
Section~\ref{sec:moving}, without any primitivity or coprimality
assumptions. Let $m\ge4$ upper offsets be zero and $l\ge1$
be one. Denote the forms carrying offset one by
$u_1,\ldots,u_l$. At any regular $p\ge5$ transfer holds if
and only if the following three conditions hold.
\begin{enumerate}
\item The multiset of $u_j$ is contained in that of the $V_i$.
Remove the corresponding pairs, leaving lists $U'_i,V'_i$
of length $m$.
\item The reduced lists have equal sums of powers through $m-1$.
\item Either $l=1$, or $l=2$ and $m$ is odd with
\[
          \{U'_i\}=\{u_1+u_2-V'_i\}
          \qquad\text{as multisets}.
\]
\end{enumerate}
These sufficient conditions give an integral overconvergent
primitive divisible by $p^3$ at every $p\ge5$. Thus for integer
forms they also classify simultaneous transfer at all $p\ge5$.
\end{theorem}
\begin{proof}
In this proof let $A,D,c_k$ first denote the data with all offsets
reset to zero. Set $C(Y)=\prod_{j=1}^l(Y+u_j)$. Restoring the
offsets multiplies the $k$th coefficient by $C(k)/C(0)$.
Multiplying the proposed transfer by $C(0)$ therefore gives
a transfer of weight $C(Y)$ with primitive $C(Y)Q$, because
$C(0)$ has parameter degree $l$. This weight is monic, and
its primitive vanishes at the origin. The exceptional comparison
$Q(0,0)=30 b_5$ in the preceding proof for a monic weight is
impossible. Hence $A-D$ is a parameter multiple of $C$.
As $C\mid A$, we obtain $C\mid D$ and the first condition.
The difference of the reduced products is constant in $Y$,
which gives the second one. Since every $u_j$ is nonzero,
a zero lower shift remains.

Let $R'$ be the function $R$ for the reduced lists and
$v=\prod_i U'_i$. Denote the reduced products by $A',D'$
and coefficients by $c'_k$. Now the original summands with
offsets equal $c'_k$, while the endpoint is $C(N)D'(N)c'_N$.
By $A'-D'=v$ the short sum is $D'(N)c'_N/v$.
The long sum is this same quantity times $e^{R'(\mathbf x,N)}$.
Cancelling and interpolating shows that the required identity
is equivalent to
\begin{equation}\label{eq:offset8}
              P e^{R'(Y)}-1=v C(Y)Q(Y).
\end{equation}
Consequently $P=\exp(-R'(-u_1))$.

Set $S=\sum_i V'_i$. The first nonzero homogeneous term of
$R'/v$ is
\[
 \begin{cases}
 -m(m+1)b_{m+1}Y & (m\text{ even}),\\[2pt]
 (m+1)(m+2)b_{m+2}(mY^2/2+SY) &(m\text{ odd}).
 \end{cases}
\]
Indeed $\log(A'/D')=\log(1+v/D')$ has first terms
$vY^{-m}-SvY^{-m-1}$. Comparing power sums as before gives
the formula, with nonzero coefficients by regularity. The leading
term of $(Pe^{R'}-1)/v$ is the same polynomial minus its value
at $-u_1$. Divisibility by $C$ forces $l\le1$ in even rank
and $l\le2$ in odd rank. In the remaining case $l=2$ we have
$S=m(u_1+u_2)/2$ by comparing both roots with multiplicity.

Put $h=(u_1+u_2)/2$, $z=(u_2-u_1)/2$, and
$\eta_i=\sum_j((U'_j-h)^i-(V'_j-h)^i)$. Up to a term constant
in $Z$, $R'(Z-h)$ is the difference of the two sums of $B$ at
the shifted arguments $Z+U'_i-h$ and $Z+V'_i-h$.
If $z\ne0$, its values at $Z=z,-z$ agree by \eqref{eq:offset8}.
If $z=0$, its derivative at zero vanishes by the repeated
factor in that equation. Taking the divided difference in
both cases, the homogeneous part from each odd $j\ge3$ gives
\[
         b_j\sum_{\substack{2\le i<j\\i\ \mathrm{even}}}
                  \binom ji \eta_i z^{j-i-1}=0 .
\]
Each last coefficient is $jb_j\ne0$. Induction gives
$\eta_{2i}=0$ for all $i\ge1$. Thus the centered squares
of the two lists agree as multisets by Newton's identities.
With $G(Z)=D'(Z-h)$, equality of the corresponding products gives
\[
 (G(Z)+v)(G(-Z)+v)=G(Z)G(-Z),\qquad G(Z)+v=-G(-Z).
\]
Since $m$ is odd this is exactly the reflection required.

Conversely, $R'/v$ is integral overconvergent and divisible
by $p^3$ by the same Newton calculation used above. Take
$P=\exp(-R'(-u_1))$. For a single shift the quotient
$(Pe^{R'}-1)/v$ vanishes at $-u_1$. For two shifts the reflected
lists and oddness of $B$ give evenness of $R'(Z-h)$ in $Z$.
This supplies both roots, including the double root when they
coincide. Successive division by $Y+u_j$ preserves overconvergence
and the factor $p^3$, by translating each root to zero with an
integral linear change. Equation~\eqref{eq:offset8} follows.
\end{proof}

For example, take $U'=(1,2,8,9)X$, $V'=(0,5,5,10)X$ and
append any nonzero form $u$ to both lists, with offset one
on the appended upper form. The multiplier is
$\exp(-R'(-u))$. Its dependence on $u$ is forced by the
extra factor in the endpoint, even though the summand itself
is unchanged.

\subsection{Leading digits in all telescoping families}
\label{sec:ptedigit8}
The previous classification singles out polynomial differences.
At integer cutoffs they admit a stronger uniform calculation
than the estimate from division alone. The first two possible
digits depend only on the degree gap, the two leading weight
coefficients and the sum of the lower shifts.

\begin{theorem}\label{thm:digit8}
Use the zero offsets and notation of Section~\ref{sec:weights8}
with $m\ge2$ and $T$ proportional to $\Omega$. Take the primitive
$Q=(\Omega/T)(e^R-1)$ with $P=1$. Write
$a=[Y^l]\Omega$, $a_1=[Y^{l-1}]\Omega$ (zero if $l=0$),
$S=\sum_i V_i$. Then for every $p\ge5$ and $N\ge1$,
coefficientwise in the integral parameters,
\begin{align*}
 Q(\mathbf x,N)&\equiv p^m h_m a N
                              &&\pmod {p^{m+2}}\quad(m\text{ even}),\\
 Q(\mathbf x,N)&\equiv p^{m+1} h_{m+1}
          \big((a_1-Sa)N-maN^2/2\big)
                              &&\pmod {p^{m+3}}\quad(m\text{ odd}).
\end{align*}
In particular the transfer retains its full factor $D(N)c_N$.
The respective gains are at least $m$ and $m+1$, with one
further digit when $p-1$ does not divide $m$ and $m+1$,
respectively.
\end{theorem}
\begin{proof}
For $0\le k<N$, $1\le t<p$ write $y_{k,t}=k+t/p$.
The complete product gives
\[
 e^{R(\mathbf x,N)}=\prod_{k,t}(1+H(y_{k,t})).
\]
Since $H$ has order $m$ at infinity and the denominators at
these arguments are $p$-units after scaling, each $H(y_{k,t})$
is divisible by $p^m$. The same holds for $W(y_{k,t})$.
Expand the product minus one, multiplying the first factor in
each nonempty subproduct by $\Omega/T$, a scalar independent
of $Y$. This changes that factor from $H$ to $W$ and avoids
dividing by a possible nonunit. Consequently
\[
 Q(\mathbf x,N)\equiv\sum_{k,t} W(y_{k,t})\pmod {p^{2m}} .
\]
The series for $W$ at infinity has first terms
$aY^{-m}+cY^{-m-1}+d_2Y^{-m-2}$ with
$c=a_1-Sa$ and $d_2$ integral. Thus the sum for one $k$ equals
\begin{align*}
 &p^m a h_m+p^{m+1}(c-mka)h_{m+1}\\
 &\quad+p^{m+2}
    \big(d_2-(m+1)kc+\tbinom{m+1}2 k^2a\big)h_{m+2}
                          \pmod{p^{m+3}} .
\end{align*}
For even $m$ the second term vanishes modulo $p^{m+2}$.
For odd $m$ the third term vanishes modulo $p^{m+3}$, and
pairing $t$ with $p-t$ gives
$2h_m\equiv-mp h_{m+1}\bmod p^3$ since $p\mid h_{m+2}$.
The remaining linear factor sums using
$\sum_{k<N}(k+1/2)=N^2/2$. The discarded product terms have
the required precision also at $m=2,3$. Reduction of $h_i$
modulo $p$ in the cyclic multiplicative group proves the last
assertion.
\end{proof}

For an ideal solution of \eqref{eq:idealPTE} take $\Omega=1$,
so $m=r$, $a=1$ and $a_1=0$. This gives a supercongruence for
every such solution, including repeated entries, at all lengths.
In particular $(1,2,8,9)X$ and $(0,5,5,10)X$ give
$Q(X,N)\equiv p^4 h_4 N\bmod p^6$. More generally, one may start
from any lists agreeing through only the first $m-1$ power sums,
with distinct $m$th sums, and take the weight $A-D$.
This yields examples of unbounded gap without solving the ideal
problem in unbounded rank. For $m\ge2$, take the even and odd
binary digit parity classes of $0\le j<2^m$ times a variable,
placing zero in the lower list. The difference generating
polynomial up to sign is $\prod_{i=0}^{m-1}(1-z^{2^i})$.
Its zero at one has order exactly $m$. Applying
$(z\,d/dz)^k$ there proves the required statements on the
power sums. These examples use the classical Prouhet construction
and a weight whose finite sum is explicitly telescoping.

\section{The central binomial specialization}\label{sec:application}
Put $C_n=\binom{2n}n$ and $S_n=\sum_{j=0}^{n-1}(21j+8)C_j^3$.
On the diagonal of the three-variable identity a finite transformation
replaces the truncated product by a single binomial cube.
\subsection{Andersen's identity}
For $a_k(x)=(x)_k/k!$ put $T(n)=\sum_{k=0}^{n-1}a_k(n)^2$.
K.~Andersen's identity, recorded in Z.-W.~Sun,
\href{https://arxiv.org/abs/1001.4453}{arXiv:1001.4453},
Lemma~4.1, is
\begin{equation}\label{eq:and43}
                 S_n=4nC_n T(n).
\end{equation}
Here is a direct verification. With $A_k=a_k(n+1)^2$ and $A_{-1}=0$,
\[
 (4n+2)A_k-na_k(n)^2
   =(2k+3n+2)A_k-(2k+3n)A_{k-1}.
\]
Divide by $A_k$ and use $A_{k-1}/A_k=k^2/(n+k)^2$ and
$a_k(n)^2/A_k=n^2/(n+k)^2$. Summing through $n-1$ and adding
$(4n+2)A_n$ gives
\[
 (4n+2)T(n+1)-nT(n)
  =5nC_n^2/4+(4n+2)C_n^2=(21n+8)C_n^2/4.
\]
Since $(n+1)C_{n+1}=(4n+2)C_n$, the two sides of
\eqref{eq:and43} have the same differences and value at $1$.

\begin{corollary}\label{cor:sunbeta}
For $p\ge5$ there is an overconvergent integral series $V$ with
\[
 S_{pn}-pS_n=(pn)^4 C_n^3 V(n),\qquad
 V(x)=6L_3+54p^2 L_5x^2+x^3 R(x),\quad R\in\Z_p\langle x\rangle .
\]
Each coefficient of $V$ belongs to $\mathcal H_p$.
\end{corollary}
\begin{proof}
From \eqref{eq:and43} the difference is
$4pn C_n(P(n,n)T(pn)-T(n))$. Apply \eqref{eq:beta} with
$N=a=b=n$. Since $c_n(n)=C_n/2$, the result equals
$p^4n^3 C_n^3 W(n,n,n)$. The series $W(x,x,x)$ has zero constant
and zero quadratic term, so $V(x)=W(x,x,x)/x$ is integral with no
linear term. Its constant is $6L_3$. The cubic of $Q(x,x,x)$
equals $-270b_5 x^3$ by Proposition~\ref{prop:cubic}, giving
$54p^2 L_5$ after division by $p^3$. The coefficient assertion
follows from Theorem~\ref{thm:words}.
\end{proof}
This proof at base one uses neither modular parametrization nor
a comparison of Frobenius actions. It applies also when $p\mid n C_n$.

\subsection{A finite residue at every even weight}
The distinction from a product of single values also has a numerical
consequence that requires no motivic independence hypothesis. We give
a formula using only sums of length at most $p-1$. Throughout this
calculation $h_r=H_r(p)=\sum_{i=1}^{p-1}i^{-r}$, and $B_j$ with
a subscript denotes a Bernoulli number, with $B_1=-1/2$.

\begin{theorem}\label{thm:weight8digit}
Let $n\ge4$ be even, $p\ge n+3$ prime and $m=n-1$. Define
\[
 T_m=\sum_{a=1}^{m-2}(m-1-a) H_{a,m-a}(p),\qquad
 S_m=\sum_{\substack{a+b=m-1\\a,b\ge2\ {\rm even}}}
       \frac{b-1}{a}h_a h_b.
\]
Then $pT_m-mh_{m-1}/(m-1)-S_m\in p^2\Z_p$, and
\begin{equation}\label{eq:weight8digit}
 -(n-3)\zeta_p^{\rm De}(2,n-2)
 \equiv \frac{p T_m-\dfrac{m}{m-1}h_{m-1}-S_m}{p^2}\pmod p .
\end{equation}
In particular, at $p=37$ the numbers $\zeta_p^{\rm De}(2,6)$
and $L_3 L_5$ have residues $7,0$ respectively.
\end{theorem}
\begin{proof}
First, for $1\le a<m$,
\[
 H_{a,m-a}(p)\equiv
  \frac{(-1)^{m-a}}m\binom ma B_{p-m}\pmod p .
\]
Indeed replace the two inverse powers by exponents $p-1-a$
and $p-1-m+a$, and apply Faulhaber's formula to the inner
sum up to $i<j$. The term in $B_t$ has outer exponent
$2p-1-m-t$ for $0\le t\le p-1-a$. The only positive multiple
of $p-1$ in this range occurs at $t=p-m$. Its contribution is
$-\binom{p-a}{p-m} B_{p-m}/(p-a)$, as claimed. Summing the
binomial coefficients with the indicated linear weight gives
$T_m\equiv B_{p-m}$. In fact the sum including $a=0,m$ vanishes
by the binomial theorem and its derivative, and the two omitted
terms add to $-m$ before division by $m$.
The calculation in the proof of Lemma~\ref{lem:allfive},
with $s=m$ and $k=p-m$, gives
$h_{m-1}/p\equiv(m-1)B_{p-m}/m$ modulo $p$. As $h_a,h_b$
in $S_m$ are multiples of $p$, this proves the divisibility.

Put $q=B'-B'(0)$ and $j=n-3$. To compute the projected
difference explicitly, write $U_r(Y)=\sum_{i=1}^{p-1}(Y+i/p)^{-r}$.
Then $\mathcal A_1=H_1+q$, $\Delta q=U_1$ and $U_2=-(\Delta q)'$.
In the difference of $\mathcal A_{1,2}$ the last index is either
$Y$, giving $\mathcal A_1/Y^2$, or $Y+r/p$. In the latter case
the first index is at most $Y$ or in the same open block.
Consequently the difference of $\mathcal A_{1,2}-H_{1,2}+H_1q'$
is analytic. Indeed $\Delta(H_1q')=H_1(\Delta q)'+q'(Y+1)/Y$
cancels the $H_1$ term and the contribution $U_2/Y$ cancels
$(\Delta q)'/Y$. The difference has an overconvergent primitive,
so fixing its value at one makes this combination analytic.
Projecting by Lemma~\ref{lem:projection} identifies the combination
with $\mathcal D_{1,2}$. We have obtained
\begin{align*}
 \Delta q(Y)&=\sum_{r\ge1}(-1)^{r-1}p^r h_r Y^{r-1},\\
 f(Y):=\Delta \mathcal D_{1,2}(Y)
  &=q(Y)/Y^2+q'(Y)/Y-q(Y)(\Delta q)'(Y)\\
  &\quad+\sum_{1\le i<r<p}(Y+i/p)^{-1}(Y+r/p)^{-2}.
\end{align*}
Here the first two terms are regular by evenness and $q(0)=0$.

For precision, count a factor $p^r$ in $\Delta q$ as order $r$
and the coefficient of $Y^t$ in the last double sum as order
$t+3$. Orders add in products. A term of total order $w$ loses
at most $2\lfloor\log_p w\rfloor$ in valuation on the way to
$\mathcal D_{1,2}$. Indeed there are at most two antidifferences, first
for $q$ and finally for $f$ itself. In each the input degree is
at most $w-1$, and the falling factorial calculation divides by
an integer at most $w$. Differentiation and coefficient shifts
cost nothing. For $w\ge n+1$ one has
$w-2\lfloor\log_p w\rfloor\ge n+1$, as seen at $w=n+1$ and at
successive powers of $p$. Thus orders beyond $n$ can be omitted
modulo $p^{n+1}$, and the remaining antidifferences have unit
denominators.

For even $2\le a\le n-2$, Faulhaber's formula in $\Delta q$
gives
\[
 [Y^a]q\equiv -p^a h_a/a\pmod {p^{a+3}} .
\]
The next two orders involve $h_{a+1}$ and $h_{a+2}$ respectively.
The latter is zero modulo $p$ by power sums, and pairing $i$
with $p-i$ makes the former zero modulo $p^2$. This argument
also gives $[Y^n]q\equiv0\bmod p^{n+1}$ from the term of order
$n$ alone. All odd coefficients of $q$ vanish.

It follows that the first two terms of $f$ contribute
$-m p^{n-2}h_{m-1}/(m-1)$ at degree $j-1$. The product term
contributes $-p^{n-2}S_m$, since
$[Y^{b-2}](\Delta q)'=-(b-1)p^b h_b$ for even $b$.
The double sum contributes $p^{n-1} T_m$ by expanding both
reciprocals. All higher degrees vanish modulo $p^{n+1}$.
Indeed in degree $j$ the product uses an odd $b$ with
$a+b=n-1$, so $h_b$ is divisible by $p^2$ and $h_a$ by $p$.
In that degree the double sum involves $H_{a,n-a}(p)$, zero
modulo $p$ by reversal and
$H_{a,n-a}+H_{n-a,a}=h_a h_{n-a}-h_n$. In degrees at least
$j+1$, the first two terms require $[Y^n]q$ or higher, the
product has $a+b\ge n$ with both harmonic factors divisible by
$p$ at equality, and the double sum has order at least $n+1$.

Thus $j[Y^j]\mathcal D_{1,2}\equiv [Y^{j-1}]f\bmod p^{n+1}$.
Insert \eqref{eq:addouble} and divide by $p^n$ to obtain
\eqref{eq:weight8digit}. For $n=8$,
$S_7=7h_2h_4/4$. At $p=37$, summing the indicated inverse
powers gives
\[
 (h_2,h_4,h_6)\equiv(14652,8214,16687)\pmod {37^3},
 \qquad T_7\equiv372\pmod {37^2}.
\]
The right side of \eqref{eq:weight8digit} is $2$ modulo $37$.
The formula for $[Y^a]q$ gives $L_3L_5\equiv h_2h_4/(8p^2)
\equiv0\bmod37$.
\end{proof}

\subsection{Boundary coefficients for ordered words}
To recover the two filtered leading terms below, we need more
than the ordered double value. We derive the requisite finite
linear systems from the projection itself. Write $|I|$ for the
sum of the entries of a word, and $\ell(I)$ for its length.
Use formal series in noncommuting letters $e_a$ for $a\ge1$,
with multiplication by concatenation. A subscript $I$ extracts
the coefficient of $e_{i_1}\cdots e_{i_d}$. Put
\[
 \mathcal I(Y)=1+\sum_{a\ge1}e_aY^{-a},\qquad
 \mathcal G(Y)=\prod_{r=1}^{p-1}\mathcal I(Y+r/p)
\]
in increasing order of $r$. The series with coefficients
$\mathcal A_I$ satisfies
\[
 \mathcal A(1)=\mathcal G(0),\qquad
 \mathcal A(N+1)=\mathcal A(N)\mathcal I(N)\mathcal G(N).
\]
Construct two series $\mathcal R,\mathcal T$ with empty coefficient
one, $\mathcal R_I\in\mathcal O$ and every nonempty
$\mathcal T_I\in Y^{-1}\Q_p[Y^{-1}]$, by imposing
\begin{equation}\label{eq:gauge43}
 \mathcal R(1)=\mathcal G(0),\qquad
 \mathcal R(Y)\mathcal I(Y)\mathcal G(Y)
             =\mathcal T(Y)\mathcal R(Y+1).
\end{equation}
For a nonempty word $I$ the equation is
$\Delta\mathcal R_I+\mathcal T_I=F_I$, with $F_I$ computed from
shorter words and the given series. It has only a finite pole at
zero. Take the strictly negative powers for $\mathcal T_I$ and
sum the analytic part by the falling factorials of
Section~\ref{sec:three}, fixing the constant at one. This proves existence
and uniqueness word by word. Now
\[
 \mathcal A(N)=\mathcal T(1)\cdots\mathcal T(N-1)\mathcal R(N).
\]
Choosing one polar monomial from each selected factor in the
product of the $\mathcal T$'s gives exactly an ordinary $H_J(N)$
times a constant. Thus the expansion exists and
$\mathcal R_I=\mathcal D_I$ by Lemma~\ref{lem:projection}.
Set $\mathcal M(Y)=\mathcal G(Y)\mathcal R(Y+1)^{-1}$.
It is analytic coefficient by coefficient, with
$\mathcal M(0)=1$ and $\mathcal R\mathcal I\mathcal M=\mathcal T$.
For a single letter $a$, summing the open blocks shows that
\[
 \mathcal D_a=\frac{(-1)^{a-1}}{(a-1)!}
        (q^{(a-1)}(Y)-q^{(a-1)}(0)),\qquad q=B'-B'(0).
\]
Indeed the difference is $U_a$ and the value at zero is zero.
For words $J$ and a letter $b$ let $\mathfrak P(J,b)$ be the
multiset of all insertions of $b$ into $J$ and all ways of adding
$b$ to a single letter of $J$. Sorting the two lists into one,
allowing ties, and applying $\pi$ gives
$\mathcal D_J\mathcal D_b=\sum_{K\in\mathfrak P(J,b)}\mathcal D_K$.

\subsection{A triangle identity with a word on one side}
For $t=u+v$, expanding at $u=0$ and $v=0$ gives
\begin{equation}\label{eq:cubtri}
 \frac1{u^av^b}=\sum_{i=1}^a\binom{a+b-i-1}{b-1}u^{-i}t^{i-a-b}
 +\sum_{i=1}^b\binom{a+b-i-1}{a-1}v^{-i}t^{i-a-b}.
\end{equation}
The difference has no poles and vanishes at infinity for fixed $t$.
The identity extends to two ordered lists. We specify
its coefficients recursively to avoid a separate partial fraction
calculation at each depth. For words $I,J$, define the multiset
$\mathfrak S(I,J)$ of words as follows. With one input empty,
return the other once. For $I=(I',a)$ and $J=(J',b)$, append
$a+b-i$ to every word in each of the following multisets, with
the indicated multiplicities, and take their union with repetitions.
\[
\begin{array}{ccc}
 \text{range}&\text{multiset}&\text{multiplicity}\\ \hline
 1\le i\le a &\mathfrak S((I',i),J')&\binom{a+b-i-1}{b-1}\\
 1\le i\le b &\mathfrak S(I',(J',i))&\binom{a+b-i-1}{a-1}
\end{array}
\]
Indeed, sum over two ordered lists whose last indices $u,v$
satisfy $u+v<N$, assigning last index zero to an empty list.
Apply the partial fraction formula \eqref{eq:cubtri}
to $u^{-a}v^{-b}$ and set $t=u+v$. In the first group of terms
the remaining lists end at $u$ and at the predecessor of $v$,
with sum of last indices less than $t$. Conversely this condition
recovers $v=t-u$ and the original inequalities. The second group
interchanges the roles. Iterating gives precisely
$\sum_{K\in\mathfrak S(I,J)}\mathcal A_K(N)$, or the same formula
with $H$ on the integer lattice.

\begin{proposition}\label{prop:triangle43}
For every word $I$ and positive integer $b$,
\[
 \sum_{K\in\mathfrak S(I,(b))}\mathcal D_K(Y)
 =(-1)^b\sum_{j\ge0}\binom{b+j-1}{j}Y^j\mathcal D_{I,b+j}(Y).
\]
The series converges on a disc of radius greater than one.
\end{proposition}
\begin{proof}
First consider the operation
\[
 \mathcal S_J[f](N)=\sum_{n=1}^{N-1} H_J(n)f(n)
\]
for $f\in\mathcal O[Y^{-1}]$. A polar monomial $Y^{-r}$,
$r\ge1$, gives $H_{J,r}$ and has zero projection. For analytic
$f$ take $\Delta g=f$ and $g(1)=0$. Summation by parts gives
\[
 \mathcal S_{\varnothing}[f](N)=g(N),\qquad
 \mathcal S_{J,r}[f](N)=g(N)H_{J,r}(N)
       -\mathcal S_J[Y^{-r}g(Y+1)](N).
\]
Thus these sums have finite expansions of the kind in
Lemma~\ref{lem:projection}. For fixed $J$ and bounded pole order
the possible harmonic words range over a fixed finite set.
The maps on the coefficients are bounded after an arbitrarily
small decrease in radius above one. In fact extracting polar
terms, shifting by one and dividing by a fixed monomial after
removing the pole are bounded on a fixed disc of radius greater
than one. Taking an antidifference of $Y^s$ costs at most a
factor $s+1$ in norm in addition to the one-degree increase,
as in Section~\ref{sec:three}. A finite number of decreases in radius
absorbs all these factors.

In the triangle sum with lists $I,(b)$ reflect the final variable
$v$ by $t=N-v$. The inner list now lies strictly below $t$.
Let $B_{I,d}(N)$ denote the part of $\mathcal A_{I,d}(N)$
with final $t$ nonintegral. This part of the reflected sum is
\[
 (-1)^b\sum_{j\ge0}\binom{b+j-1}{j}N^j B_{I,b+j}(N),
\]
since $|t|_p=p$. To justify projecting this series, write
$t=m+r/p$ with $1\le r<p$. For $m\ge1$ its inner coefficient
is that of $I$ in
\[
 \mathcal A(m)\mathcal I(m)
       \prod_{1\le s<r}\mathcal I(m+s/p).
\]
For $m=0$ use only the last product. In the former case expand
$\mathcal A(m)$ by Lemma~\ref{lem:projection} and sum over $m$
by $\mathcal S_J$. The word support and pole orders before this
summation are bounded independently of $d$. On any common disc
of radius strictly between one and $p$ inside the radii of the
finitely many coefficients, the norm of $(Y+r/p)^{-d}$ is $p^{-d}$.
The preceding bounds give coefficient norms $O(p^{-d})$ after
shrinking the disc. This proves convergence with finite harmonic
support, including after inserting the factors $N^j$.

For integral $t=n$ write the inner sum as
$\mathcal A_I(n)=\sum_J H_J(n)F_{I,J}(n)$. For a single
$F=F_{I,J}$ divide $F(n)$ by $(N-n)^b$. The pole terms are
\[
 \sum_{k=0}^{b-1}\frac{(-1)^k F^{(k)}(N)}{k!}(N-n)^{k-b}.
\]
Their sums against $H_J(n)$ project to zero. Indeed, for $r>0$,
$\sum_{n<N,\,n\ge1}H_J(n)(N-n)^{-r}$ is the ordinary integer
triangle for $J,(r)$ and has only nonempty harmonic words.
The part left after the division is
\[
 (-1)^b\sum_{j\ge0}\binom{b+j-1}{j}N^j
                 [Y^{-b-j}F(Y)]_{\ge0}\big|_{Y=n},
\]
where the brackets keep nonnegative powers. This follows by
polynomial division on each $Y^s$. For $1<\rho$ inside the
radius of $F$, the norm of the retained tail on any smaller
disc is $O(\rho^{-b-j})$. Hence summation by $\mathcal S_J$,
projection and summation in $j$ are compatible after shrinking
the disc. Finally, projecting $\mathcal S_J[Y^{-d}F]$ gives the
same answer as projecting the sum with its nonnegative powers
alone. Combining this with $B_{I,d}$ therefore yields exactly
$\pi\mathcal A_{I,d}=\mathcal D_{I,d}$ at $d=b+j$.
This proves the assertion by uniqueness of the finite harmonic
expansion. In particular we have never expanded in $N/n$ at
integer $n$.
\end{proof}
\subsection{One double sum in weight eight}
The next coefficient distinguishes the information supplied by
our identities from a conjectural reduction to single values.
In the following result the remaining quantity is a coefficient
of the projected sum in Theorem~\ref{thm:weight8digit}.
Here and below CG~43 denotes the specialization of
Corollary~\ref{cor:sunbeta}.

\begin{theorem}\label{thm:quintic43}
For every prime $p\ge5$, put $Z=[Y^5]\mathcal D_{1,2}(Y)$.
Then in CG~43 one has
\[
                 p^3[X^5]V=1620 b_3 b_5+108 Z .
\]
The product equations with a single letter, the triangles with a
single letter and the boundary equations used below, truncated at
depth four and weight eight, leave $Z$ undetermined.
\end{theorem}
\begin{proof}
Write $R_I(n)=[Y^{n-|I|}]\mathcal D_I$ and
$M_I(n)=[Y^{n-|I|}]\mathcal M_I$, with negative coefficients
understood to be zero. Both empty words give $1$ at $n=0$ and
zero otherwise. For a product of two coefficient functions
use convolution in the weight, for example
\[
 (R_JM_K)(n)=\sum_{t=|J|}^{n-|K|}R_J(t)M_K(n-t).
\]
For a letter $a$ and $n\le8$ we obtain from the derivatives of $q$
\[
 R_a(n)=
 \begin{cases}
 (-1)^{a-1}n\binom{n-1}{a-1}b_n & n\in\{3,5,7\},\ a<n,\\
 0 &\text{otherwise}.
 \end{cases}
\]
For nonempty $I$ and $n\ge |I|$, the nonnegative part of
$\mathcal R\mathcal I\mathcal M=\mathcal T$ gives
\begin{equation}\label{eq:boundary8}
 M_I(n)=-R_I(n)
   -\!\!\sum_{\substack{I=JK\\J,K\ne\varnothing}}\!(R_JM_K)(n)
   -\!\!\sum_{I=JaK}(R_JM_K)(n).
\end{equation}
The final sum marks one letter $a$ in $I$. Its polar monomial
is $Y^{-a}$, so the weight of the two surviving factors is still
$n$. The identity $\mathcal M(0)=1$ gives $M_I(|I|)=0$.

Here are the exact elimination details, including the ranges for
a finite check. At each weight $n=2,\ldots,8$ take one variable
$R_I(n)$ for each $2\le\ell(I)\le4$, $|I|\le n$. For each such
$I=(J,b)$ use the rows
\[
 \begin{aligned}
 \sum_{K\in\mathfrak P(J,b)}R_K(n)&=(R_J R_b)(n),\\
 \sum_{K\in\mathfrak S(J,(b))}R_K(n)
   &=(-1)^b\sum_{j=0}^{n-|I|}\binom{b+j-1}{j}R_{J,b+j}(n).
 \end{aligned}
\]
If $|I|=n$, add the row $M_I(n)=0$ using \eqref{eq:boundary8}
recursively on shorter words. In every convolution where both
words are nonempty all weights are smaller than $n$, so these
rows are linear. One can check the calculation with rational
operations only. In order of increasing $n$ the possible monomials
on the right are
\[
       0,\quad b_3,\quad 0,\quad b_5,\quad b_3^2,\quad b_7,\quad
       b_3b_5 .
\]
Keep the monomials formal throughout. For each $n$ order the
columns first by length, then by sum of indices, then
lexicographically, moving $(1,2)$ to the end at $n=8$.
In this order of words, before moving $(1,2)$, process the
boundary row when present and then the two displayed rows.
For every previous pivot column subtract its entry times the
normalized pivot row, visiting columns from left to right.
Normalize the first new nonzero column to one and save its row.
If all variable entries vanish, check that the right side is zero.
The resulting counts are
\[
\begin{array}{c|rrrrrrr}
 n &2&3&4&5&6&7&8\\ \hline
 \text{rows}&3&11&29&64&125&223&371\\
 \text{variables}&1&4&11&25&50&91&154\\
 \text{pivots}&1&4&11&25&50&91&153
\end{array}
\]
Back substitution in reverse column order, keeping
$R_{1,2}(8)=Z$ free and writing $U=b_3 b_5$, gives
\[
\begin{aligned}
 R_{2,2}(8)+4R_{1,1,2}(8)&=7Z-30U,\\
 2R_{1,2,2}(8)+2R_{2,1,2}(8)+8R_{1,1,1,2}(8)&=23Z+450U,\\
 R_{5,1,1,1}(8)&=-3Z/4-135U .
\end{aligned}
\]
The function \texttt{solve8} in \texttt{depththree.py} gives
the full calculation and checks every zero row. No division
by a period occurs.

It remains to explain how these entries give the diagonal.
In upper degree $i$ the two elementary symmetric functions
specialize to $2x,x^2$, giving $2^{\nu_1(w)}$ for each word
of weight $i$ before multiplication by $P$. The term $(P-1)/x^2$
contributes only to the pure power of $x$, determined below
by reflection.
Write $Q^{[6]}=\sum_{i=0}^6 c_i x^i y^{6-i}$ for the part of total
degree six. By \eqref{eq:words}, $c_0=0$, $c_1=2Z$,
$c_2=7Z-30U$ and $c_3=23Z+330U$. The last term includes
$[x^3]P\,[Y^3]\mathcal D_2=6b_3(-20b_5)=-120U$.
Put $L_s^*(x,y)=(2^s-2)x^s+2((x+y)^s-x^s-y^s)$.
The part of degree eight in the reflection identity in Proposition~\ref{prop:cubic} is
\[
 y^2 Q^{[6]}(x,y)+(x+y)^2 Q^{[6]}(x,-x-y)
           =-U L_3^*(x,y)L_5^*(x,y).
\]
Indeed $\log F(x,x,y)$ is odd with first terms $b_3L_3^*+b_5L_5^*$.
Direct substitution gives the remaining three coefficients
\[
 c_4=40Z+900U,\qquad c_5=29Z+570U,\qquad c_6=7Z-150U.
\]
For uniqueness a homogeneous difference would be divisible by
$x^4$ and also by $(x+y)^2(x+2y)$ by the same antisymmetry
since $y^2$ times the difference is antisymmetric under
$y\mapsto-x-y$. Their product has degree seven. Thus the
difference is zero. Summing the coefficients gives the assertion.
\end{proof}

The remaining freedom refers only to the specified finite set of
identities. It gives no claim of algebraic independence of periods.
In particular a different identity could still express $Z$ in terms
of single values. The missing parameter does not prevent a further
exact evaluation.

\subsection{A further single-value formula at weight nine}
A product involving the undetermined part of weight eight would
need a complementary factor of weight one. There is no such
nonzero coefficient for a nonempty word. The next calculation
therefore closes independently of the preceding free parameter.

\begin{theorem}\label{thm:sextic43}
For every prime $p\ge5$ the coefficient of degree six in CG~43 is
\[
 [X^6]V=p^6\left(36L_3^3+\frac{2203}{2}L_9\right).
\]
\end{theorem}
\begin{proof}
Continue the elimination above with $n=9$ and
$2\le\ell(I)\le5$. The single-letter row now reads
$R_a(9)=9(-1)^{a-1}\binom{8}{a-1}b_9$ for $a<9$, with
$R_9(9)=0$. Each convolution of two nonempty words uses lengths
at most four. The factor of weight one vanishes, so terms of weight
eight in these convolutions disappear even before substitution.
The induction through weight seven suffices. In particular, products
on the right can contribute only a multiple of $b_3^3$.

For explicit verification keep two right sides, with formal
coefficients of $b_3^3$ and $b_9$ respectively. Use the same
row order and the ordinary column order without moving $(1,2)$.
There are $\sum_{j=2}^5\binom{9}{j}=372$ variables and
$2\cdot372+\sum_{j=2}^5\binom8{j-1}=906$ rows, with $372$ pivots.
The implementation in \texttt{solve8} checks all rows for both
right sides. For $0\le i\le4$ the entries needed after back
substitution come from \eqref{eq:words}. Let $\nu_1(w)$ count the ones in $w$. Define
\[
 t_i=\sum_{\substack{w\in\{1,2\}^*\\|w|=i}}
       2^{\nu_1(w)}R_{w,2}(9)
     +6b_3\!\sum_{\substack{w\in\{1,2\}^*\\|w|=i-3}}
       2^{\nu_1(w)}R_{w,2}(6).
\]
The second sum is empty for $i<3$. Each $t_i$ is the coefficient
of $x^iy^{7-i}$ in the part $Q^{[7]}$ of total degree seven.
Here are the two resulting rows, extended in the last three
columns by reflection.
\[
\begin{array}{c|rrrrr|rrr}
 i&0&1&2&3&4&5&6&7\\ \hline
 {[b_3^3]}t_i&0&0&-36&-144&-252&-288&-180&-72\\
 {[b_9]}t_i&-72&-333&-\frac{1685}2&-\frac{5579}4&
 -\frac{3563}2&-\frac{13951}8&-\frac{8023}4&-\frac{13921}8
\end{array}
\]
Use the reflection identity in Proposition~\ref{prop:cubic}. In degree nine the
displayed columns satisfy, by substitution,
\[
 y^2 Q^{[7]}(x,y)+(x+y)^2 Q^{[7]}(x,-x-y)
   =-b_9 L_9^*-\frac{b_3^3}{6}(L_3^*)^3 .
\]
The logarithm contains no even powers, so the only contributions
are the indicated linear and cubic ones. Uniqueness follows since
a difference would be divisible by $x^5(x+y)^2(x+2y)$.
On the diagonal the two row sums give
\[
       p^3[X^6]V=-972b_3^3-\frac{19827}{2}b_9 .
\]
Substitution of $b_3=-p^3L_3/3$ and $b_9=-p^9L_9/9$ proves
the formula.
\end{proof}

\subsection{Two filtered leading terms}\label{sec:filters18}
For $m,r\ge1$ put $N=mp^{r-1}$, $d_r=S_{pN}-pS_N$ and
$(\mathcal S d)_r=d_{r+1}$. For $h=5,6$ set
\[
 I_h=\{0,\ldots,h-1\}\setminus\{1\},\quad
 R_h(T)=\prod_{i\in I_h}(p^{4+i}-T).
\]
Take $(\lambda_5,\lambda_6)=(34,44)$ and put
\[
 F_h=\frac{(R_h(\mathcal S)d)_r}{p^{\lambda_h}N^{4+h}C_m^3}.
\]
\begin{corollary}\label{c:filter18}
At every prime $p\ge13$ both quotients are integral and
\begin{align*}
 F_5&\equiv108(5L_3L_5-\zeta_p^{\rm De}(2,6))\pmod p,\\
 F_6&\equiv36L_3^3+(2203/2)L_9\pmod p .
\end{align*}
\end{corollary}
\begin{proof}
Set $D_*(x)=\prod_{\ell\ge0}P(p^\ell x,p^\ell x)^3$.
The logarithm starts in degree three, so the product converges.
Since $P(n,n)=C_{pn}/C_n$, cancellation gives
$C_N^3=C_m^3D_*(m)/D_*(N)$, even when $p\mid C_m$.
Write $v_j=[x^j]V$ and $a_j=[x^j](V/D_*)$. We need the bound
\[
 v_p(a_j)\ge\min(j,7).
\]
Here are the precision details. Modulo $p^k$, $4\le k\le10$,
the nonlinear part of $B$ has degree at most $k-1$.
For $1\le s\le 9$ in $\Delta B$ the harmonic sum gains a factor
$p$, and the primitive increases the degree by one with unit
denominator. For $s\ge10$ the bound in Section~\ref{sec:three}
is at least ten, by checking $10,11,12,13$ and the successive
thresholds $p^a-1,p^a$. This degree bound is preserved by the
exponentials defining $F$ and $D_*^{\pm1}$ because terms of
order four and higher in the exponential have valuation at least
$3l-v_p(l!)\ge10$ for $l\ge4$.
The term of total degree $j$ in $J$ is divisible by $p^{j+2}$
by expansion of the reciprocals. Thus $f$ also has degree at
most $k-1$. For a nonzero top homogeneous term of $Q\bmod p^k$,
the top of $\mathcal LQ$ is that term times $XZ+(X+Z)Y$,
a non-zero-divisor since its leading coefficient is a unit.
It follows that $Q$ has degree at most $k-3$. After division on
the diagonal by $p^3x$, $V\bmod p^{k-3}$ has degree at most
$k-4$. Multiplication by $D_*^{-1}$ proves the bound.

We supply the remaining low coefficient. The weight-six rows
above give $R_{1,2}(6)=-9b_3^2$. Thus the coefficients at $y^4$
and $xy^3$ of $Q^{[4]}(x,x,y)$ are $0,-18b_3^2$.
The polynomial
\[
 -18b_3^2(xy^3+3x^2y^2+3x^3y+2x^4)
\]
has these coefficients and gives $-b_3^2(L_3^*)^2/2$ on the
right in the reflection identity. A difference would be divisible
by $x^2(x+y)^2(x+2y)$, of degree five. Hence $v_3=-18p^3L_3^2$.

For $s=3,5$ put $u_s=-3(2^s-2)b_s/(1-p^s)$.
These are the coefficients of $-\log D_*$ through degree six.
Since $v_1=a_1=0$,
\[
 a_5=v_5+u_3v_2+u_5v_0,\qquad
 a_6=v_6+u_3v_3+u_3^2v_0/2 .
\]
Using Corollaries~\ref{cor:doubleall} and~\ref{cor:sunbeta}
and Theorems~\ref{thm:quintic43} and~\ref{thm:sextic43},
the product coefficient in $a_5/p^5$ reduces to
$108+6\cdot54+18\cdot6=540$. In $a_6/p^6$ the corrections
cancel since $6(-18)+6^2\cdot6/2=0$. All the single values here
are integral by the same bounds for $B$.
Finally $d_r=p^4C_m^3D_*(m)\sum_j a_jN^{4+j}$.
The shift acts on each term by $p^{4+j}$, so the filter removes
all terms below $h$ and $\lambda_h=4+h+\sum_{i\in I_h}(4+i)$ gives
\[
 F_h=D_*(m)\sum_{j\ge h}N^{j-h}\frac{a_j}{p^h}
       \prod_{i\in I_h}(1-p^{j-i}).
\]
All factors outside $a_h/p^h$ in the first term reduce to one,
and all higher terms vanish modulo $p$.
\end{proof}

\subsection{Exact orders at the prime three}
The restriction $p\ge5$ entered when the full digit was divided by
$p^3$. At three the operator still gives an integral primitive.
We delay division until after taking its diagonal. This also
identifies an extra zero in the first difference.

\begin{theorem}\label{thm:threebeta}
Let $d(n)=S_{3n}-3S_n$ for $n\ge1$. There is an overconvergent
$V\in\Z_3\langle X\rangle$ with
\[
 \begin{aligned}
 d(n)&=(3n)^4 C_n^3 V(n),\\
 V(X)&\equiv233+81X^2+108X^3+81X^4\pmod{243}.
 \end{aligned}
\]
There is a unique zero $\xi$ of the normalized factor defined below
in $\Z_3$, with $\xi\equiv138\bmod243$. For all $n\ge1$,
\begin{align*}
 v_3(d(n))&=4+4v_3(n)+3v_3(C_n),\\
 v_3(d(3n)-81d(n))&=11+6v_3(n)+3v_3(C_n)+v_3(n-\xi).
\end{align*}
\end{theorem}
\begin{proof}
Repeat the construction of $B$ at three. The valuation bound for
the $s$th summand is at least $(s+1)/3$. For $1\le s\le6$ the
respective lower bounds $2,1,2,3,5,4$ suffice, using
$3\mid h_s$ for odd $s$. For $s\ge7$ use
$s-2\log_3(s+1)\ge(s+1)/3$, first at seven and then by differentiation.
Thus $B$ is divisible by three and its degree-$j$ coefficient has
valuation at least $j/3$. The exponential converges on an enlarged
disc since $1>1/(3-1)$. The product argument for the factorials,
the terminating tests and Theorem~\ref{main:image} apply without
dividing $f$ by $27$. Denote the resulting primitive by $Q$.
Equation~\eqref{eq:face} still gives zero constant and the same
two-face calculation gives zero quadratic. In particular
$A(X)=Q(X,X,X)/X$ has no linear term. The diagonal telescoping
identity now reads $d(n)=3n^4 C_n^3 A(n)$.

Here are uniform bounds to certify a short interpolation. The
logarithm of $F$ has minimum degree three and valuation at least
$j/3$ in degree $j$. A product of $k$ terms contributing to
degree $j$ in its exponential loses at most $v_3(k!)\le k/2\le j/6$.
Thus the degree-$j$ bound for $F$ is $j/6$. A term of degree $j$
in $(X+Y)(Z+Y)J$ has valuation at least $j$, by expansion of
the unit denominators. Consequently the coefficients of $f$
have the bound $j/6$, those of $Q$ have $(j+2)/6$ by
Corollary~\ref{cor:degree}, and those of $A$ have $(j+3)/6$.
The series $\Phi(X)=P(X,X)^3$ has the same bound $j/6$ as $F$.

Interpolate $A(n)=d(n)/(3n^4C_n^3)$ and
$\Phi(n)=(C_{3n}/C_n)^3$ at $n=1,\ldots,42$.
The interpolants agree coefficientwise with $A$ modulo $3^8$
and with $\Phi$ modulo $3^5$. Indeed every omitted power, starting
in degree $42$, vanishes at the indicated precision. Reducing a
monomial by the monic $\prod_{n=1}^{42}(X-n)$ has integral
coefficients, so taking exact remainders cannot decrease this
precision. For either input $g$ compute
$\sum_{i=0}^{41}\Delta^i g(1) E_i(X-1)/i!$ over $\Q$.
The nonzero entries, with all omitted ones zero, are
\[
 \begin{array}{c|rrrrr}
 &0&1&2&3&4\\ \hline
 A\bmod 3^8&6291&0&2187&2916&2187\\
 \Phi\bmod 3^5&1&0&0&27&0
 \end{array}
\]
This proves $27\mid A$ and the stated formula for $V=A/27$,
which is a unit on the entire disc.

Since $\Phi(0)=1$, $\Phi'(0)=V'(0)=0$, one can divide exactly by $X^2$.
The table gives an integral restricted series
\[
 K(X)=\frac{\Phi(X)V(3X)-V(X)}{27X^2}
          \equiv-3+4X-3X^2\pmod9 .
\]
Its slope modulo three is one. Each digit of the unique zero
therefore lifts uniquely and $v_3(K(n))=v_3(n-\xi)$ by factoring
$K(n)-K(\xi)$ and observing that the quotient is a unit.
To check the stated lift it suffices to substitute $n=138$ in
\[
 K(n)=\frac{d(3n)-81d(n)}{3^{11}n^6 C_n^3}
\]
and reduce modulo $243$. Direct summation gives zero. This identity
and the unit property of $V$ prove both valuations.
\end{proof}
The extra term concerns precisely the arguments divisible by three
at the first digit. At arguments divisible by nine the distance
has valuation one. The proof works at this prime because it keeps
the primitive integral before dividing on the diagonal.

In particular $\xi$ is not a positive integer. Indeed consecutive
summands of $S_n$ have ratio greater than eight, so
$S_{9n}>8^{6n} S_{3n}$. Therefore
$d(3n)-81d(n)=S_{9n}-84S_{3n}+243S_n>0$ in the real embedding.

\subsection{The error in Sun's first central binomial congruence}
The preceding formulas answer a more precise question than the
original congruence. For each odd prime let $V$ denote the normalized
series of Corollary~\ref{cor:sunbeta} or Theorem~\ref{thm:threebeta}.
Set $h_j=\sum_{i=1}^{p-1}i^{-j}$ as in the factorial calculation,
and put $E_p(X)=V(X)+6h_1/p^2$. Sun's Conjecture~21(i)
\cite{ZWS} asks for $E_p(n)\equiv0\bmod p^2$ when $p\ne2,5$.
This was addressed in \cite[Theorem F and Section 12]{SP}.
We give a proof by independent parameters and study the extra
powers beyond the proposed precision.

\begin{theorem}\label{thm:sunerror}
For every odd prime the following congruences hold coefficientwise.
\[
 V(X)\equiv
 \begin{cases}
  17 &p=3,\\
  32+20X^2 &p=5,\\
  -6h_1/p^2+\frac32 p h_4(9X^2-1)&p\ge7
 \end{cases}\pmod{p^3}.
\]
For $p=5$, or $p\ge7$ with $v_p(h_4)=1$, there are precisely two
zeros $\alpha_+,\alpha_-$ of $E_p$ on $\Z_p$. Their reductions
are $\pm2$ at five and $\pm1/3$ otherwise. With
$\delta_5=1$ and $\delta_p=2$ at the other such primes, one has
\[
 v_p(E_p(n))=\delta_p+v_p(n-\alpha_+)+v_p(n-\alpha_-)
             \qquad(n\ge1).
\]
At $p=3$ the valuation is always two. At $p=37$ it is always
three. For other $p\ge7$ with $v_p(h_4)>1$ the congruence gives
at least three.
\end{theorem}
\begin{proof}
At three the preceding theorem applies and $6h_1/9=1$. At all
larger primes we first show $\deg(V\bmod p^3)\le2$. In the
construction of $B$, the summands of index $s\ge8$ have valuation
at least six. For $8\le s\le10$ substitute directly, and for
$s\ge11$ use $s-2\log_5(s+1)>6$. At index seven the bound is
also at least six, using $7\mid h_7$ at seven. At index six
the only possible degree above five in the odd series $B$ is
seven, and at five the bound $v_5(h_6)\ge1$ removes it. At
$p\ge11$ the same term vanishes by $p\mid h_6$. At seven the
degree-seven coefficient has valuation at least five, but all
mixed terms of $(X+Y)^7-X^7-Y^7$ have the extra factor seven.
Hence $\log F$ has degree at most five modulo $p^6$.
The exponential equals $1+\log F$ at that precision. In the term
$(Y+X)(Y+Z)J$ every coefficient of degree $d$ is divisible by
$p^d$, and the whole term is divisible by $p^3$. Therefore $f$
has degree at most five modulo $p^6$. Theorem~\ref{main:image}
reduces this to three for $Q$ and the diagonal division to two
for $V$ modulo $p^3$. Its linear term vanishes. At five the
evaluations at $1,2$ give $52,112$ modulo $125$, determining the row.

For $p\ge7$, pairing opposite residues gives $p^2\mid h_3$ since
$p\mid h_4$. The elementary expansions needed are
\[
 \begin{aligned}
 6L_3&\equiv 3h_2/p+3h_3+\tfrac32p h_4\pmod {p^3},\\
 54p^2 L_5&\equiv \tfrac{27}2p h_4\pmod {p^3},\\
 -6h_1/p^2&\equiv3h_2/p+3h_3+3p h_4\pmod {p^3}.
 \end{aligned}
\]
For the first two split units as $i+pt$ in \eqref{eq:avg}. The
averages of $t^k$ on $0\le t<p^\ell$ tend to the Bernoulli
numbers $B_k$ defined by $z/(\exp z-1)=\sum B_k z^k/k!$.
Indeed the generating series of the averages is
$(\exp(p^\ell z)-1)/(p^\ell(\exp z-1))$, which converges
coefficientwise. Each average has valuation at least $-1$,
first for $\ell=1$ and then by induction on splitting $t$ into
$t_0+p^\ell j$. Every correction in the average of a positive
power gains at least $\ell$ and loses at most two by induction.
Thus passage to the binomial series gives
\[
 L_s=\frac1{p(s-1)}\sum_{k\ge0}\binom{1-s}k p^k h_{s-1+k}B_k.
\]
For $s=3$ the terms through $k=2$ give the displayed expression,
$B_3=0$, $B_4=-1/30$ is integral and $k\ge5$ costs at most
two powers. For $s=5$ use $p\mid h_5$ and $p$-integrality of
$B_2$. The last expansion follows by adding $1/i$ and $1/(p-i)$,
using $p\mid h_5$. Subtraction proves the required formula.

At five $6h_1/25=1/2$, so $E_5/5\equiv-1-X^2\bmod5$.
For $p\ge7$ with $v_p(h_4)=1$ the reduction of $E_p/p^2$
is a unit times $9X^2-1$. Each simple zero lifts uniquely by
successive digits. Outside these classes the quotient is a unit.
Inside either class the divided difference with the lifted zero
is a unit since it reduces to the derivative. This proves the
distance formula, with the other distance always of valuation zero.

At $37$ the preceding degree calculation through precision $37^7$
gives $\deg V\le3\bmod 37^4$. Indeed the summands of index
$s\ge6$ of $B$ have valuation at least seven by $37\mid h_6$
and the previous bound with base $37$. The square of $\log F$
can contribute only in degree six, and the product of its cubic
with the $J$ term only in degrees at most six. For clarity, the
degree-four and higher terms of either factor have valuation at
least four. Evaluating the exact sums at $n=1,2,3,4$ gives
$1123768,1225074,921156,1528992$ modulo $37^4$.
Interpolation with unit differences and addition of $6h_1/37^2$
give
\[
 E_{37}(X)/37^3\equiv9(9X^2-1)+29X^3\pmod{37}.
\]
This cubic is nonzero at each of $0,\ldots,36$, proving the last
equality. All the finite operations are reproduced in
\texttt{third\_digit.py}.
\end{proof}

Thus the excluded prime five admits a precise replacement. At
the generic primes the original modulus can be improved on exactly
two classes. Neither lifted zero is a positive integer, since
$S_{pn}>8^{(p-1)n} S_n>p S_n$ and $h_1>0$ in the real embedding.
The exceptional prime $37$ exhibits uniform improvement
with no further class at the following precision.

\section{Weighted endpoints and division by the cutoff}\label{sec:weighted}
We now keep the full endpoint under changes of the summand.
The zero-offset results just proved are used only in the
necessity argument outside the telescoping case and in the
reduction at gap three. We restate the conventions explicitly.
Fix $p\ge5$. Let $U_i,V_i$ be homogeneous linear forms over
$\Z_p$ in parameters $\mathbf x$, $1\le i\le r$, with $V_1=0$
and all $U_i$ nonzero. Choose $\epsilon_i\in\{0,1\}$ and put
\[
 A=\prod_i(Y+U_i),\quad D=\prod_i(Y+V_i),\quad T=A-D,\quad
 C=\prod_{\epsilon_i=1}(Y+U_i).
\]
In particular $T(0)=\prod_i U_i\ne0$ with $Y$ set to zero.
Let $\Omega\ne0$ be homogeneous of total degree $e$ in $\mathbf x,Y$.
Write $(a)_k=\prod_{j=0}^{k-1}(a+j)$ and
\[
 c_k=\prod_i\frac{(U_i+\epsilon_i)_k}{(1+V_i)_k},\quad
 S_N=\sum_{0\le k<N}c_k\Omega(\mathbf x,k),\quad
 m=r-\deg_Y(C\Omega).
\]
Transfer means that $P(\mathbf x)$ and $Q(\mathbf x,Y)$ are restricted
series over $\Q_p$ with
\begin{equation}\label{eq:end}
 p^{-e}P(\mathbf x)S_{pN}(p\mathbf x)-S_N(\mathbf x)
       =D(N)c_N(\mathbf x)Q(\mathbf x,N)\quad(N\ge1)
\end{equation}
after clearing denominators. Restricted means the coefficients tend
to zero with total degree. We assume the weight is integral.
A bar on a list below denotes deletion, with multiplicity.

\begin{theorem}\label{wt:criterion}
Suppose $C\ne1$. Under the telescoping hypothesis $T\propto C\Omega$
over $\Q_p(\mathbf x)$, transfer holds precisely as follows.
Remove each shifted upper form from the upper list and one matching
copy from the lower list. This removal is always possible. Write
$\mu=\sum[\bar U_i]-\sum[\bar V_i]$ as a signed multiset.
\begin{enumerate}
\item One shifted form always works.
\item Two shifted forms $u,w$, possibly equal, work if and only if
reflection $x\mapsto u+w-x$ sends $\mu$ to $-\mu$.
\item Three or more shifted forms never work.
\end{enumerate}
The constructions give $P$ integral and $Q$ divisible by $p^3$,
both overconvergent. If $p$ is regular and $m\ge4$, the telescoping
hypothesis is necessary, using the zero-offset obstruction of
Theorem~\ref{thm:weightgap8}. It is also necessary for integer data with $m\ge4$
and simultaneous transfer at all primes $p\ge5$.
\end{theorem}
Here and below proportionality means a nonzero scalar independent
of $Y$. For zero offsets the next result strengthens the digit
calculation of Theorem~\ref{thm:digit8}.
\begin{theorem}\label{wt:precision}
Suppose $C=1$, $m\ge2$ and $T\propto\Omega$. Use $P=1$ and the
telescoping primitive $Q$. Let $a,c$ be the first two coefficients
of $\Omega/D=aY^{-m}+cY^{-m-1}+\cdots$ at infinity and
$h_i=\sum_{t=1}^{p-1}t^{-i}$. Coefficientwise in
$\Z_p\langle\mathbf x,N\rangle$ one has
\begin{align*}
 Q/N &\equiv p^m h_m a\pmod {p^{m+2}} &&(m\ {\rm even}),\\
 Q/N &\equiv p^{m+1}h_{m+1}(c-maN/2)\pmod {p^{m+3}}
                                      &&(m\ {\rm odd}).
\end{align*}
If $\mu=\sum[U_i]-\sum[V_i]$ changes sign under reflection about
a linear form $h$, then $m$ is odd and
\[
  \frac{Q}{N(N+2h)}\equiv-\frac{ma}{2}p^{m+1}h_{m+1}
                      \pmod{p^{m+3}}.
\]
All quotients extend over their zero loci.
\end{theorem}
In particular the improvement for an integer $N$ includes $v_p(N)$
additional digits, even if the original modulus is smaller than $N$.
At a reflected pair it includes both valuations when both factors
are nonzero.
\subsection{Nonvanishing in all sufficiently large odd degrees}
Normalize the factorial logarithm by
\[
 B(0)=0,\qquad B(Y+1)-B(Y)=\sum_{i=1}^{p-1}\log(1+pY/i).
\]
It is odd, overconvergent and divisible by $p^3$ as in
Section~\ref{sec:three}. Indeed the
antidifference of $Y^j$ vanishing at zero loses at most
$\lfloor\log_p(j+1)\rfloor$ digits by expansion in falling
factorials. Apply this to the coefficient
$(-1)^{j-1}p^jh_j/j$, using $p\mid h_j$ for $p-1\nmid j$
and $2h_1\equiv-ph_2\bmod p^2$. The loss is sublinear and the
resulting valuation is at least three, including $j=4,5$ when $p=5$.
The product inside the logarithm is invariant under $Y\mapsto-1-Y$,
so uniqueness by interpolation gives oddness.

\begin{lemma}\label{wt:odd}
At every fixed $p\ge5$ only finitely many odd $s\ge3$ have
$b_s=[Y^s]B=0$.
\end{lemma}
\begin{proof}
For an even residue $a\in\{0,2,\ldots,p-3\}$ define restricted
series in $z$ by
\[
 I_j(z)=p^{-j}\sum_{\substack{1\le u<p^j\\p\nmid u}}
             u^{-a}(u^{1-p})^z,\qquad j\ge1.
\]
The powers are exponentials of $z$ times logarithms in $p\Z_p$,
hence integral with coefficients tending to zero. Put $M=a+(p-1)z$.
Lift $u$ to $u+\lambda p^j$, $0\le\lambda<p$. After removing the
constant term of $(1+\lambda p^j/u)^{-M}$, the linear term in
$I_{j+1}-I_j$ is
\[
 -\frac{p-1}2 M\sum_u u^{-a-1}(u^{1-p})^z .
\]
It is divisible by $p^j$ in the coefficient norm by pairing $u$
with $p^j-u$. The remaining terms of degree $k\ge2$ in the
binomial expansion have valuation at least
$jk-j-1-v_p(k!)$, tending uniformly to infinity as $j\to\infty$.
Thus $I_j$ converges in the complete ring of bounded-denominator
restricted series to $I$. For $a=0$ use $I(0)=1-p^{-1}$.
Otherwise choose $d=p-1-a>0$ and evaluate at $z=-1$. Power
summation gives $I(-1)=(1-p^{d-1})\mathcal B_d$ where
$\sum \mathcal B_i t^i/i!=t/(e^t-1)$. Indeed the normalized
full sum of $d$th powers tends to $\mathcal B_d$ by expanding
$(e^{p^jt}-1)/(p^j(e^t-1))$, and removing the multiples gives
the stated factor. This Bernoulli number is nonzero. For example
$F=x\coth x$ satisfies $xF'=F+x^2-F^2$, so the coefficient
$f_1$ of $x^2$ is $1/3$ and
$(2k+1)f_k=-\sum_{i=1}^{k-1}f_if_{k-i}$ for $k>1$.
The alternating signs give nonvanishing, and
$F=x+2x/(e^{2x}-1)$.

A nonzero restricted series has finitely many zeros in $\Z_p$.
Indeed division at a root $z_0$ uses the tail sums
$\sum_{l>i}a_l z_0^{l-1-i}$ for the quotient coefficients. It
decreases by one the last index of maximal absolute coefficient.
For odd $s\ge3$ put $s-1=a+(p-1)z$ with integer $z\ge0$.
Differentiating the difference equation $s-1$ times and summing at
$0,\ldots,p^{j-1}-1$, then dividing by $p^{j-1}$, gives in the limit
\[
 s!b_s=-(s-2)!\,p^s I(z).
\]
The finitely many residue classes give the result.
\end{proof}
This argument does not locate individual zeros. The interpolation
is a direct use of classical $p$-adic averaging.

\subsection{Determining the shifted factors}
Set
\[
 R(Y)=\sum_i\big(B(Y+U_i)-B(Y+V_i)-B(U_i)+B(V_i)\big).
\]
Cancellation of equal pairs leaves this function unchanged. With
zero offsets, separating multiples of $p$ gives
$c_{pN}(p\mathbf x)=e^{R(N)}c_N(\mathbf x)$.
Also $A(k)c_k=D(k+1)c_{k+1}$, so the weight $T$ telescopes
to $D(N)c_N$. Write $T=gT_0$ with $g$ its homogeneous content
in $\Z_p[\mathbf x]$ and $T_0$ primitive in $Y$. Then $R/g$
is overconvergent and divisible by $p^3$. Indeed Newton's recursions
express each difference of power sums in the ideal of coefficients
of $T$. After division by $g$, the degree shift in the binomial
expansion of $B$ is fixed and the same exponential decay persists.
These facts apply also to the reduced lists with their own content.

\begin{proof}[Proof of Theorem~\ref{wt:criterion}]
First suppose $T\propto C\Omega$. Since $C\mid A$ and $C$ is monic
we have $C\mid D$ with multiplicity. Removing the corresponding
pairs leaves a lower zero since all upper forms are nonzero.
Each original shifted fraction cancels identically. The original
endpoint remains $C(N)\bar D(N)\bar c_N$. Write
$\bar A-\bar D=gT_0$ for the reduced content factorization and
$\Omega=dT_0$ by Gauss's lemma. Telescoping the short and long
sums gives the necessary and sufficient identity
\begin{equation}\label{wt:forced}
 g C(Y)Q(Y)=d\big(Pe^{R(Y)}-1\big).
\end{equation}
Indeed $d/g$ has degree $e-\deg_Y\bar D$, and interpolation in
the cutoff after clearing denominators is valid on the unit disc.
Every shifted $u$ forces $P=e^{-R(-u)}$. Two shifts $u,w$
therefore require equality of $R$ at $-u,-w$, or vanishing of
$R'(-u)$ when they coincide. The exponential is injective on
$p^3$ times the integral restricted algebra by its logarithm.

Work in the parameter fraction field and let
$S(t)=\sum_x\mu(x)e^{xt}$ as a formal exponential polynomial.
For $u\ne w$, comparing homogeneous terms in $R(-u)-R(-w)$
shows by Lemma~\ref{wt:odd} that all sufficiently large odd
coefficients of $(e^{-ut}-e^{-wt})S(t)$ vanish. This expression
is even. Indeed for any finite exponential sum, grouping nonzero
frequencies up to sign, the successive odd moments are linear
combinations of powers of the distinct nonzero squares of the
frequencies. A square Vandermonde system starting at any sufficiently
large exponent forces each difference of multiplicities to vanish.
Thus
\[
 S(t)=-e^{(u+w)t}S(-t).
\]
For repeated $u=w$ the derivative condition kills the sufficiently
large even coefficients of $e^{-ut}S(t)$. The same argument forces
the nonzero frequencies to have opposite multiplicities and the
constant term vanishes since $S(0)=0$. This gives the same identity.
Independence of distinct exponentials follows by the ordinary
Vandermonde determinant. We obtain exactly the signed reflection.
Conversely, the reflection and oddness of $B$ make
$R(Y-(u+w)/2)$ even in $Y$, giving both required zeros.
For one or two factors use the forced $P$ and divide
$d(e^{R(Y)-R(-u)}-1)/g$ by $C$. Translation of each root
to zero is an integral change of variables preserving
overconvergence and divisibility by $p^3$.

If there are three shifts, every pair has the same sum since
$S\ne0$ and the formal exponential is injective on linear
exponents. Thus all shifts coincide at $u$. One would need
$R''(-u)=0$, forcing all sufficiently high odd moments of
$e^{-ut}S(t)$ to vanish as well. Evenness and oddness together
give $S=0$, contrary to $\bar A-\bar D\ne0$.

Finally, reset the offsets to zero. The original coefficients are
the new coefficients multiplied by $C(k)/C(0)$. Multiplying
\eqref{eq:end} by $C(0)$ yields zero-offset transfer for $C\Omega$
with primitive $C Q$, since $C$ is homogeneous. Use
Theorem~\ref{thm:weightgap8} and its proof at a regular prime with $m\ge4$.
The only alternative to proportionality would have $m=5$,
$r-\deg_Y T=3$. On a generic parameter line $\mathbf x=z\mathbf b$
normalize $C\Omega$ to be monic by dividing it and its primitive
by a nonzero scalar times $z^{e-\deg_Y\Omega}$. The proof cited
above shows that the normalized primitive has no pole in $z$
and has value $30 b_5\ne0$ at the origin. But $C\bmod z$ is
$Y^{\deg C}\ne0$. Thus absence of a pole for the product implies
absence of a pole for its quotient by $C$ by the lowest $z$-term.
The normalized primitive still vanishes at the origin, a contradiction.
For simultaneous transfer apply the argument at five and observe
that proportionality and signed multiset equality of integer data
descend to $\Q$.
\end{proof}

\subsection{Precision after division by the cutoff}
\begin{proof}[Proof of Theorem~\ref{wt:precision}]
Let $H=T/D$ and $W=\Omega/D$. In the fraction field put
$\lambda=\Omega/T$. The expressions
\[
 Q=\lambda(e^R-1),\qquad L=\lambda R
\]
are overconvergent by the content argument. In particular $R(0)=0$.
For integer $N$, separating a complete block and taking logarithms gives
\[
 L(N)=\sum_{k=0}^{N-1}\sum_{t=1}^{p-1}
       \big(\lambda\log(1+H)\big)(k+t/p).
\]
There is no loss from a nonunit leading coefficient of $T$. In fact
\[
 \lambda\log(1+H)=
 W\sum_{i\ge1}(-1)^{i-1}H^{i-1}/i=\sum_{j\ge0}d_jY^{-m-j},
 \qquad v_p(d_j)\ge-\lfloor\log_p(1+\lfloor j/m\rfloor)\rfloor
\]
in the coefficient norm, since $H$ has order $m$ at infinity.
Here $d_0=a$, $d_1=c$. Expanding in powers of $pk/t$ now gives
\[
 L(N)=\sum_{d\ge0}p^{m+d}h_{m+d}
 \sum_{j=0}^d d_j\binom{-m-j}{d-j}F_{d-j}(N),
 \qquad F_i(N)=\sum_{k=0}^{N-1}k^i .
\]
The polynomial $F_i/N$ has coefficients of valuation at least
$-\lfloor\log_p(i+1)\rfloor$. Indeed for the falling factorial of
degree $l$ the sum is the falling factorial of degree $l+1$
at $N$ divided by $l+1$. The expansion in falling factorials is
integral. Thus after division by $N$, the $d$th term has valuation
at least $m+v_p(h_{m+d})+E_d$, with
\[
 E_d=d-\lfloor\log_p(1+\lfloor d/m\rfloor)\rfloor-
                    \lfloor\log_p(d+1)\rfloor.
\]
This proves convergence in the restricted algebra and equality
by interpolation. For $d=2,3,4$ we have $E_d\ge2,3,3$
respectively. At $d=5$ the bound is at least four. For $d\ge6$
use $d-2\log_5(d+1)>3$, increasing thereafter.

The first terms of $L/N$ are
$p^m h_m a+p^{m+1}h_{m+1}(c-ma(N-1)/2)$.
When $m$ is even the second term vanishes modulo $p^{m+2}$.
When $m$ is odd the term at $d=2$ vanishes modulo $p^{m+3}$
because $p\mid h_{m+2}$. Pairing $t$ with $p-t$ gives
$2h_m\equiv-mp h_{m+1}\bmod p^3$ in this case, since the
quadratic term is a multiple of $p^2h_{m+2}$. This gives the
claimed expressions for $L/N$. Multiplication by
$(e^R-1)/R\in1+p^3\Z_p\langle\mathbf x,N\rangle$ preserves both.

For the reflected case, $A/D$ at $Z-h$ inverts under $Z\mapsto-Z$
by the signed symmetry. Its logarithm is odd at infinity, hence
$m$ is odd. Since $m\ge3$, the first two terms of $H$ and of that
logarithm coincide. The expansion of $W=\lambda H$ at $Z-h$
therefore has zero coefficient at $Z^{-m-1}$, giving $c=-mah$.
The same symmetry makes $R(N-h)$ even, so $Q$ vanishes at
$0,-2h$. For $h\ne0$ the quotient $Q/N$ vanishes at $-2h$
by cancellation in the parameter domain. If $h=0$, evenness
itself gives the double zero. The predicted leading polynomial
of $Q/N$ contains $N+2h$ as well. Translate this factor to $N$
and divide the difference by $N$, preserving the coefficientwise
modulus. This proves the final formula.
\end{proof}

For instance take upper forms $(1,2,6)X$ and lower forms
$(0,4,5)X$. They are reflections about $3X$, agree through
the quadratic power sum and give $T=12X^3$. With $\Omega=1$,
\[
 Q/(N(N+6X))\equiv-\tfrac32 p^4 h_4\pmod{p^6}.
\]
At five this has valuation exactly four since $h_4$ is a unit.
Taking $N=25$ and $X=5$ gives valuation seven for $Q$, with
two digits from $N$ and one from $N+6X$.

\subsection{A reduction at equal gap three}
At a regular prime one can also treat a boundary case of
Theorem~\ref{thm:weightgap8} by subtracting one leading term.
For zero offsets assume
\[
 \deg_Y T=\deg_Y\Omega=r-3,\qquad
 \tau=[Y^{r-3}]T,\quad a=[Y^{r-3}]\Omega,\quad J=\tau\Omega-aT .
\]
The polynomials $J,\tau\Omega,aT$ have the same total degree when
nonzero. In the following criterion all divisibility is in restricted
series over $\Q_p$, so it includes entire parameter divisors.
\begin{proposition}\label{wt:three}
If $J=0$ there is transfer. Otherwise transfer requires
$\deg_Y J=r-5$. Remove the monic greatest common divisor of
$A,D,J$ in $Y$. The reduced rank must be five or six, with the
two lists reflected around their common mean $h$. The reduced
weight must be a parameter multiple of $1$ or $Y+h$, respectively.
Under these conditions take a transfer $(P,Q_J)$ for $J$.
This multiplier works for $\Omega$ if and only if
\[
           \tau\mid Q_J(\mathbf x,0)+a(P-1).
\]
In particular the test uses only one value of the primitive
at each parameter, even at repeated divisors of $\tau$.
\end{proposition}
\begin{proof}
The case $J=0$ follows from the content argument. The weight
$T$ admits arbitrary $P$ with primitive $Pe^R-1$. For a given
multiplier the primitive is unique by evaluation at positive integer
cutoffs with generic parameters, followed by interpolation.
Multiplying a weight by a homogeneous parameter polynomial
multiplies its primitive by the same polynomial. Thus transfer for
$\Omega$ implies transfer for $J$. The gap of $J$ is at least
four and $J$ cannot be proportional to $T$. The two zero-offset
results Theorems~\ref{thm:weightgap8} and~\ref{thm:fiveweight8} give the stated conditions
and conversely supply a transfer for $J$ in those cases.

Put $G=Q_J+a(Pe^R-1)$. This is the primitive for $\tau\Omega$.
Transfer for $\Omega$ with this $P$ holds precisely when $\tau\mid G$
by cancellation and uniqueness. Subtracting consecutive cutoffs
and using the complete block gives
\[
        A(Y)G(Y+1)-D(Y)G(Y)\equiv0\pmod{\tau}.
\]
Indeed all terms for the weight $\tau\Omega$ contain the factor
$\tau$, after removing the homogeneous scaling, and the shifted
denominators $i+p(Y+V_j)$ for $1\le i<p$ are units. Suppose
$\tau\mid G(0)$ with the parameters understood. Work successively
in homogeneous parameter degrees modulo $\tau$. If all lower
degrees vanish, the current degree $g$ satisfies
$Y^r(g(Y+1)-g(Y))=0$ since both index products reduce to $Y^r$
in degree zero. Each coordinate in the finite dimensional
homogeneous quotient is restricted in $Y$, hence constant by
interpolation, and vanishes at zero. This proves formal divisibility.
It is restricted divisibility as well. For each homogeneous
coefficient in the parameters and each $Y$-degree, the quotient
norm is the original norm divided by the fixed Gauss norm of
$\tau$, by multiplicativity for polynomials. These norms still
tend to zero. Since $R(0)=0$, the displayed test follows.
\end{proof}
The test will be automatic by Theorem~\ref{thm:gapthree}.
We retain the argument since reduction modulo an entire parameter
divisor can be useful even when a reflected construction is unavailable.

\subsection{Checking the two precision statements}
The standalone script \texttt{endpoints.py} evaluates complete products
independently of the logarithmic expansion. It reserves all digits
lost when dividing by the cutoff, its translate and the constant
difference in the unweighted examples. For the ten primes from five
through 37 and gaps two through nine, it checks $4\,845$ first
quotients and $1\,628$ second quotients. In 159 of the latter both
cutoff factors are divisible by $p$. The tests are at integer
specializations and do not prove coefficientwise divisibility.

\section{A finite coefficient test and the complete gap-three case}
\label{sec:gapthree}

\subsection{Which primes are needed?}
The following normalization identifies the exceptional coefficients.
The identification with a classical $L$-value is already contained
in Shapiro~\cite[Lemma 4.1]{Shapiro}.
\begin{proposition}\label{prop:branches12}
With the convention \eqref{eq:avg}, Morita's gamma function and
the $p$-adic logarithm on units, one has
\[
 B(Y)=\log\Gamma_p(pY)-Y\log\Gamma_p(p),\qquad
 b_s=-p^s L_s/s\quad(s\ge3\text{ odd}).
\]
Write $T_j=\sum_{1\le u<p^j,\,p\nmid u}u^{1-s}$ and $e_s=v_p(s-1)$.
Then
\[
 v_p\big(L_s-T_j/(p^j(s-1))\big)\ge j .
\]
In particular $T_j\not\equiv0\bmod p^{2j+e_s}$ certifies
$b_s\ne0$ and gives its exact valuation.
\end{proposition}
\begin{proof}
At $Y=n\ge1$ the quotient $\Gamma_p(pn)/\Gamma_p(p)^n$
is the product of $i$ for $1\le i<pn$, $p\nmid i$, divided by
$((p-1)!)^n$. Indeed the signs are $(-1)^{pn}$ and $(-1)^{pn}$
in the integer product definition of the two gamma factors.
The logarithm of this quotient is the telescoped difference
equation of $B$. Continuity and density give the equality on
$\Z_p$. For $s-1=a+(p-1)z$, the average $I(z)$ in
Lemma~\ref{wt:odd} equals $(s-1)L_s$. Its derivative computation
gives the coefficient formula, including the minus sign.
The lifting estimate of Lemma~\ref{lem:allfive} gives
$v_p(T_{j+1}-pT_j)\ge j+2+e_s$. Dividing by $p^{j+1}(s-1)$
and summing the differences proves the error bound. When the
residue in the statement is nonzero the approximation has
valuation strictly below $j$, proving the assertion.
\end{proof}

Write $\mathcal B(r)$ for the finite condition
\[
       b_3 b_5 b_7\cdots b_M\ne0,\qquad
       M=\text{largest odd integer at most }\max(9,r+2).
\]
Here $r$ is the initial rank. In Theorems~\ref{thm:weightgap8},
\ref{thm:fiveweight8}, \ref{wt:criterion} and
Proposition~\ref{wt:three}, $\mathcal B(r)$ suffices in place of
regularity. Indeed the unequal-order comparison takes the first
odd index above $n$ and, when the indicated interval is nonempty,
the first odd index above $\max(m,n)$. Both are at most $r+2$.
Subtraction in the equal-order case increases the gap to at most
$r$ unless the remainder vanishes. The reflected rank calculation
requires only indices $3,5,7,9$. Finally the signed multiset
argument at the endpoint uses Lemma~\ref{wt:odd}, valid for every
$p\ge5$, independently of this finite list.

For example \texttt{branches.py} computes the indicated residues
for each of the 52 primes from 5 to 251 and the 15 odd indices
from 3 through 31. All 780 pairs are certified. Precisely
$(37,5),(59,15),(67,9),(149,19)$ require $j=2$ instead of $j=1$.
For these four pairs $v_p(L_s)=1$. Thus in this range of primes
all ranks through 30 pass the test, since the largest odd index
at most 32 is 31. A failed test at fixed precision would give
no vanishing assertion. We use no conjecture on regulators.

\subsection{The list at gap three}
Throughout this subsection all offsets are zero. Keep the
conventions of Section~\ref{sec:weights8}, with $m=3$. Remove
the monic common divisor $E=\gcd(A,D,\Omega)$ in the index.
Put $k=r-\deg E$ and denote the quotients by $A_*,D_*,\Omega_*$.
The gap $n$ of $T$ is unchanged since $T_*=T/E$.
Here and below reflection about $h$ means $U=2h-V$ as multisets
after the indicated deletion.

\begin{theorem}\label{thm:gapthree}
Assume $p\ge5$ and $\mathcal B(r)$. Transfer holds if and only if
at least one of the following conditions is satisfied.
\begin{enumerate}
\item $\Omega$ is proportional to $T$ over the parameter field.
\item $k=3$ and the two reduced lists either have equal sum
or are reflections about some $h$.
\item $k=4$, the reduced lists are reflections about $h$, and
$\Omega_*$ is a parameter multiple of $Z=Y+h$.
\item $k=5$ or $6$, the reduced lists are reflections about $h$,
both of sum $kh$, and
\[
            \Omega_*= Z^{k-5}(aZ^2+b),\qquad a\ne0,
\]
where $a,b$ are homogeneous parameter polynomials of the
appropriate degrees, allowing $b=0$.
\end{enumerate}
All constructions work for every $p\ge5$ for integral data,
with integral overconvergent multiplier and primitive, the latter
divisible by $p^3$. For integer data the list therefore characterizes
simultaneous transfer at all these primes. Outside the proportional
case both multiplier and primitive are unique.
\end{theorem}

\begin{proof}
We spell out the changes of rank, the orders at infinity and
the two boundary calculations. The notation $Q^{[i]}$ denotes
total degree $i$. A degree in the parameters alone will be
specified separately.

\smallskip\noindent\emph{Cancellation and construction.}
As in Theorem~\ref{thm:fiveweight8},
$c_j E(j)=E(0)c_j^*$ and $D(N)c_N=E(0)D_*(N)c_N^*$.
Since $E(0)\ne0$ and $E$ is homogeneous, both problems have
exactly the same pairs $(P,Q)$. The content argument covers
the first case. In rank three use Theorem~\ref{thm:threeclass},
and in rank four use the third family in Theorem~\ref{thm:affine}
divided by two. In a reflected system $2h$ is an upper form
because a lower shift is zero, so $h$ is integral.

For ranks five and six the two weights $Z^{k-5}$ and $Z^{k-3}$
have the \emph{same} multiplier. In rank five the construction
in Theorem~\ref{thm:highclass} first gives $2Z^2$ by specializing
Dougall with $u=v=h$ and then removes the weight with that very
multiplier. In rank six Theorem~\ref{thm:fiveweight8} constructs
$2Z(Z^2-c^2)$ and $Z$ for one multiplier. Halving the first and
adding $c^2$ times the second yields $Z^3$. The universal
divisions there precede specialization, even if the specialized
divisor is zero. Multiplication by a homogeneous parameter factor
multiplies the primitive by the same factor, since its degree
accounts exactly for the change of normalization in \eqref{eq:end}.
This proves all sufficiency claims.

\smallskip\noindent\emph{The equal orders.}
If $n=3$ and $\Omega$ is not proportional to $T$, apply
Proposition~\ref{wt:three}. Its common divisor for
$J=\tau\Omega-aT$ equals $E$ because $\tau$ is a nonzero scalar
over the parameter field and every common factor of $A,D$ divides
$T$ to the common multiplicity. In the resulting ranks five and six,
reflection and zero centered sums give
$T_*=Z^{k-5}(\tau Z^2+d)$ by parity. Since $J/E$ is a parameter
multiple of $Z^{k-5}$, the fourth case follows by comparing
$\tau\Omega_*=aT_*+J/E$ coefficient by coefficient in $Z$.
The only possible exponents are $k-3,k-5$, and the coefficients
are integral because $\Omega_*$ is obtained by monic division
and $h$ is integral. The construction above thus supplies transfer
directly, without a residual divisibility hypothesis.

\smallskip\noindent\emph{Unequal orders.}
Suppress stars after cancellation. On a generic ray normalize the
weight to be monic and divide $Q$ by the same factor as in
Theorem~\ref{thm:weightgap8}. That proof removes every possible
parameter pole when $m\ne n$ and applies unchanged for $m=3$.
We obtain
\[
 P e^R-1=O_{\rm tot}(3),\qquad
 Q(\mathbf0,Y)=\text{constant}+\tfrac12 B'''(Y).
\]
By \eqref{eq:weightblock8}, for $j\ge3$ we have
\begin{equation}\label{eq:index12}
 \Omega[Pe^R-1]^{[j]}-TQ^{[j-3]}\equiv0\pmod A.
\end{equation}
In degree $j=3$ both terms have index degree below $k$.
If $n\le2$, the coefficient of $Y^{3-n}$ in $R_3$
is $b_3\binom3n(-1)^{n-1}n\tau$, where $\tau=[Y^{k-n}]T$.
Consequently $Q(0,0)$ is $3b_3$ or $-6b_3$ for $n=1$ or $2$,
respectively, and $\Omega$ divides $T$. Set $L=T/\Omega$.
The weight is coprime to $A$ because any common index factor
would divide $A,D,\Omega$ after cancellation. Thus
\[
       P^{[5]}+R_5-LQ^{[2]}\equiv0\pmod A .
\]
This uses the fact that the first possible products of positive
degrees in $Pe^R$ have degree six. Its leading index term is
$-25\tau b_5Y^4$ if $n=1$ and $-50\tau b_5Y^3$ if $n=2$.
Indeed $[Y^2]Q^{[2]}=30b_5$. Hence $k\le4$ or $k\le3$
respectively. Rank three is exactly Theorem~\ref{thm:threeclass},
applied on the generic ray. The reflection parameter there is
determined by the sums of the lists, so the resulting polynomial
identities descend by density.

\smallskip\noindent\emph{Rank four with $n=1$.}
Write the normalized weight as $Z=Y+h$. Until integrality of $h$
is proved we translate coefficientwise in the ray variable, so
each coefficient uses only finitely many derivatives of a restricted
series. Write
\[
 D=Z^4+B_0Z^3+cZ^2+dZ+f,\qquad
 T=Z(sZ^2+tZ+v),\quad s\ne0.
\]
Let $\eta_i=\sum((U_j-h)^i-(V_j-h)^i)$.
For positive powers of $Z$ the coefficient of $Z^{j-i}$ in
$R_j$ is $b_j\binom ji\eta_i$. We have $\eta_1=s$ and
$\eta_2=s^2+2B_0s-2t$. The coefficient of $Z$ in the degree-three
identity after cancellation gives $\eta_2=t$.
For the degree-five comparison use
\[
 Q^{[2]}=30b_5Z^2+(20B_0+45s/2)b_5 Z+q .
\]
To justify the middle coefficient, in the centered form of
\eqref{eq:weightpole8} the expansions through parameter degree one
are $W=Z^{-3}-B_0 Z^{-4}+\cdots$, $H=s Z^{-1}+\cdots$ and
$R=s(B'(Z)-B'(0))+\cdots$. These are exactly the data for the
rank-three Dixon comparison in Theorem~\ref{thm:threeclass}
with lower sum $B_0$ and upper sum $s+B_0$. The constants
$Q(0,0)$ agree. Thus after subtraction the first parameter
variation has zero difference and is constant in $Z$. The
coefficient follows from that comparison, a polynomial identity
valid over the parameter field.

The degree-five polynomial is $-25s b_5 A$. Comparing $Z^3$
and dividing by $b_5$ gives
\[
 10t-30t-s(20B_0+45s/2)=-25s(B_0+s).
\]
Substitution of $3t=s^2+2B_0s$ gives $B_0=-s/2$ and $t=0$.
Newton's identities now give $\eta_4=2s(2d+v)$. Comparing $Z$
gives $10s(2d+v)-25sv/2=-25s(d+v)$, hence $2d+v=0$.
This says $A(Z-h)=D(-Z-h)$ in the original notation.
In particular $2h$ is an upper form. Equivalently it is the
sum of both original lists divided by four. This gives a fixed
linear form and the identity descends from the generic rays.

\smallskip\noindent\emph{Why only $n=5$ remains.}
If $n>3$, then $R$ starts in total degree strictly above three.
Equation~\eqref{eq:index12} at $j=3$ forces $P^{[3]}=Q(0,0)=0$
by unequal index degrees. At $j=5$ both terms still have index
degree below $k$ since $n\ge4$. For $n=4$ their highest index
coefficients would be $-20\tau b_5$ and $30\tau b_5$.
For $n>5$ the identity would be
$\Omega P^{[5]}=TQ^{[2]}$, impossible since the right side has
index degree $k-n+2<k-3$ and is nonzero. For $n=5$ it gives
\[
           P^{[5]}=30\tau b_5,\qquad \Omega=(T/\tau)L,
           \qquad Q^{[2]}=30 b_5 L
\]
with $L$ monic quadratic. Here $T$ is coprime to $A$ after the
common cancellation because it divides $\Omega$ over the field.
At $j=4$ the same argument gives $P^{[4]}=Q^{[1]}=0$.
Consequently for $j=7,9$ one has the simpler congruence
\begin{equation}\label{eq:nfive12}
      L(P^{[j]}+R_j)/\tau-Q^{[j-3]}\equiv0\pmod A.
\end{equation}

\smallskip\noindent\emph{Centering at order five.}
Choose $Z=Y+h$ so that $W=Z^{-3}(1+O(Z^{-2}))$ at infinity,
that is, $3h=\sum V_i-[Y^{k-4}]\Omega$. Put $L=Z^2+lZ+e_0$.
Then $H=\tau W/L=\tau Z^{-5}(1-l/Z+O(Z^{-2}))$.
The same centered moments satisfy $\eta_5=5\tau$ and
$\eta_6=6\tau l$ by expansion of $\log(1+H)$. All earlier
moments vanish. There is no parameter-linear variation of $Q$
except a possible constant in $Z$, since the linear variation of
$W$ vanishes and $H,R,P-1$ start in parameter degree at least five.
Apply \eqref{eq:weightpole8} for this assertion.
At $j=7$ the index degree of \eqref{eq:nfive12} is at most four,
so the polynomial vanishes. Its $Z^3$ coefficient is
$(105+42)l b_7$, forcing $l=0$.
At $j=9$ the coefficients at $Z^6,Z^5$ are respectively
\[
 \left(5\binom95-3\binom93\right)b_9=378b_9,\qquad 0 .
\]
The polynomial is divisible by $A$, hence $k=5$ or $6$.
At $k=6$ its zero $Z^5$ coefficient forces zero centered sums.
At $k=5$ the constant $T=\tau$ and $\eta_6=0$ give the same
conclusion by expanding $H=T/D$ at infinity. Thus in either case
$T=\tau Z^{k-5}$, since at $k=6$ the $Z^{-6}$ term in $H$
is zero. We have
\[
 \Omega=Z^{k-5}(Z^2+e_0),\quad
 D/Z^{k-5}=Z^5+\alpha Z^3+\beta Z^2+\gamma Z+d+f/Z,
\]
where $f=0$ at $k=5$. The left side of \eqref{eq:nfive12}
at $j=9$ equals $378 b_9 Z^{6-k}A$ in both ranks.

\smallskip\noindent\emph{The two lower odd coefficients.}
At parameter degrees below five,
\eqref{eq:weightpole8} reduces to $\Delta Q=\sum_{i=1}^{p-1}W(Z+i/p)$.
The term $wZ^{-a}$ in $W$ thus contributes
$w(-1)^{a-1} B^{(a)}(Z)/(a-1)!$ to $Q$, modulo a constant in $Z$.
At parameter degree three the term is $-\beta Z^{-6}$,
so $[Z^3]Q^{[6]}=504\beta b_9$. The factor $Z^2$ of $L$
also picks up the linear term of $R_9$. Indeed
\[
 \log(1+H)=\tau Z^{-5}-\tau\alpha Z^{-7}
                    -\tau\beta Z^{-8}+O(Z^{-9}),
\]
since $H^2$ starts at $Z^{-10}$. Thus $\eta_8=8\tau\beta$,
whereas $\eta_6=0$. Consequently
\[
 [Z^3](LR_9/\tau)=
 b_9\left(9\eta_8+e_0\binom96\eta_6\right)/\tau=72\beta b_9 .
\]
The scalar term times $L$ has index degree at most two.
Comparison with $378 b_9 Z^{6-k}A$ gives
$(72-504)\beta=378\beta$, hence $\beta=0$.

To see the last coefficient without any undetermined period,
compare with the centered rank-five model
\[
 D'=Z^5-\tau/2,\quad A'=Z^5+\tau/2,\quad
 \Omega'=Z^2+e_0.
\]
It has a transfer by the construction at the start of the proof.
Indeed on the chosen ray $\tau$ is a constant times the fifth
power of the ray variable. Split the two polynomials over a finite
extension and translate one lower root to zero. If necessary scale
the ray variable by a power of $p$ before evaluating the universal
integral identity. Undo this scaling coefficientwise. The model
satisfies \eqref{eq:nfive12} and the same degree-nine equality,
since both were deduced using only the transfer identity and
the normalizations. In both systems the first parameter terms
of $H,R,P-1$ are identical. Those terms are respectively
\[
 \tau Z^{-5},\qquad
 \frac{5\tau}{5!}(B^{(5)}(Z)-B^{(5)}(0)),\qquad
 30\tau b_5 .
\]
For $R$ this follows by expanding the translated arguments and
using the vanishing moments through degree four, also in the
subtracted constant. Both primitives agree at parameter degree
zero since $Q(0,0)=0$. Consequently at parameter degree five
the difference equation for the difference of primitives keeps
only the difference in $W$ of degree five, summed over the
nonzero shifts. Indeed every other term involving $H,R,P-1$
uses only the common degree-zero quantities. As $\beta=0$, the
difference in $W$ at this degree is $-(d+\tau/2)Z^{-8}$.
The derivative formula above now gives
\[
 [Z]\big(Q^{[6]}-Q'^{[6]}\big)=72(d+\tau/2)b_9 .
\]
In the two degree-nine polynomials the contribution of $LR_9$
to $Z$ is zero, since $\eta_8=8\tau\beta=0$ by expansion at
infinity. The scalar $P^{[9]}$ contributes no linear term either.
Comparison gives $-72(d+\tau/2)=378(d+\tau/2)$,
so $d=-\tau/2$. This is exactly reflection for the displayed
polynomials in both ranks. The common mean determines $h$, and
$2h$ occurs among the upper shifts. Descent and monic division
give the asserted integral polynomial form.

\smallskip\noindent\emph{Uniqueness.}
If two different multipliers work, eliminate the long sum.
We obtain a short-sum identity
$B_0(\mathbf x) S_N=D(N)c_N G(N)$ with $B_0\ne0$.
On a generic ray divide by $B_0$ and the normalizing parameter
factor of the weight. The resulting $q$ has at worst a finite
parameter pole and restricted coefficients in $Y$. Taking
differences gives
\[
         \Delta q+H q(Y+1)=W .
\]
For any positive gap $m\ne n$ this is impossible. Indeed a pole
of order $b>0$ has constant nonzero leading coefficient by taking
differences. Its first contribution with a pole in $Y$ occurs at
parameter degree $n-b$ and has order $n$ in $Y$. The right side
starts with $Y^{-m}$ in degree zero. Neither a pole nor a regular
$q$ can match that term. In the remaining case $n=m=3$ subtract
the telescoping term as in Proposition~\ref{wt:three}. The two
multipliers would still work for the nonzero $J$, of gap five
with $n=3$, already excluded. With multiplier fixed, uniqueness
of $Q$ follows by interpolation. Thus the test of
Proposition~\ref{wt:three} holds for the only possible multiplier
of $J$. Finally all necessary conditions for integer data descend
by testing at five. This completes the proof.
\end{proof}

\section{Nonnegative upper offsets}\label{sec:alloffsets12}
We now allow arbitrary integers $\epsilon_i\ge0$ in the upper
parameters of \eqref{eq:end}. The lower parameters remain $1+V_i$.
Keep $A,D,T,c_j^0$ for the data with all offsets reset to zero.
Let $d=\deg_Y\Omega$ and put
\[
 \begin{aligned}
 C&=\prod_{\epsilon_i>0}(Y+U_i),&
 F&=\prod_{\epsilon_i>0}\prod_{a=1}^{\epsilon_i-1}(Y+U_i+a),\\
 \ell&=\deg C,\qquad m=r-d-\ell,&
 H_0&=C\Omega .
 \end{aligned}
\]
In particular $C$ takes just the first factor of each shifted
entry. The effective gap $m$ is defined before counting the
nonhomogeneous factors of $F$.

\begin{lemma}\label{lem:bigshift12}
If some $\epsilon_i\ge2$, there is no transfer with $P\ne0$,
at any $p\ge5$ and for any degree of the nonzero homogeneous
weight. If $m>0$, transfer is impossible also for $P=0$.
\end{lemma}
\begin{proof}
Write $C(0),F(0)$ for evaluation in $Y$ at zero. Multiplication
of the summand by $C(k)F(k)/(C(0)F(0))$ implements all offsets
in $c_k^0$. Clear the two parameter factors. Since
$C(p\mathbf x,0)=p^\ell C(\mathbf x,0)$, the new multiplier
and endpoint primitive are
\[
 \widetilde P=P F(\mathbf x,0)/F(p\mathbf x,0),\qquad G=CFQ .
\]
Use the displayed fraction only after clearing its denominator.
The long weight has homogeneous part $H_0$ of degree $e+\ell$
and additional factor $F(p\mathbf x,pY+t)$ in residue $t$.
Take consecutive cutoffs, divide by the generic $c_k^0$ and
interpolate as in \eqref{eq:weightblock8}. This gives
\begin{align*}
 A(Y)G(Y+1)-D(Y)G(Y)
 &=\widetilde P e^{R(Y)}\mathcal J(Y)-H_0(Y)F(Y),\\
 \mathcal J(Y)
 &=\sum_{t=0}^{p-1}H_0(Y+t/p)F(p\mathbf x,pY+t)
       \prod_{i=0}^{t-1}\frac{A(Y+i/p)}{D(Y+(i+1)/p)} .
\end{align*}
All denominators in the sum are invertible on the closed disc.
The additional parameter denominator is a nonzero polynomial,
so cancellation in the integral domain is legitimate.

Take $j=\max_i\epsilon_i-1\ge1$ and let $u$ be an upper form
realizing this maximum. At $Y=-u-j$ both $G(Y)$ and $G(Y+1)$
vanish, as does the short term. Hence if $P\ne0$ then
$\mathcal J(-u-j)=0$. On a generic ray $\mathbf x=z\mathbf c$,
write $a\ne0$ for the top index coefficient of
$\Omega(\mathbf c,Y)$. The coefficient of $z^{e-d}$ in that
putative zero equals
\[
  a(-j)^r\sum_{t=0}^{p-1}(-j+t/p)^{-m} F(\mathbf0,-pj+t).
\]
Here the product of successive ratios telescopes at $z=0$.
The sum is a nonzero rational number. Indeed $-j+t/p<0$ and
$pj-t\ge p(j-1)+1>j$ for $j\ge2$. Every factor in $F$ then
has the same strict sign for all $t$. For $j=1$ only $t=p-1$
can give zero, and the other summands still have one strict
sign. This proves the contradiction in characteristic zero.

If $P=0$, divide $G$ on the ray by $z^{e-d}$. A negative leading
power would have constant nonzero coefficient in $Y$ by taking
differences at $z=0$, whereas the root $Y=-u-j$ forces that
constant to vanish. With no pole, specialization gives
$Y^r\Delta q=-aY^{r-m}F(\mathbf0,Y)$ for a restricted $q$.
This is impossible when $m>0$ since $F(\mathbf0,0)\ne0$.
\end{proof}

\subsection{A universal divisibility in the two reflected ranks}
Consider the rank $k=5,6$ family of Theorem~\ref{thm:gapthree},
without any prior cancellation required. Write $A_*,D_*$ for
its products in the original index $Y$. For the common multiplier
constructed there let $Q_{\rm lo},Q_{\rm hi}$ be the primitives
of $Z^{k-5},Z^{k-3}$ respectively.
\begin{lemma}\label{lem:difference12}
Over the universal reflected family put
$G=Q_{\rm hi}-Z^2 Q_{\rm lo}$. Then
\[
 \begin{aligned}
 Z^{6-k}A_*&\mid G,\qquad
 G^{[6]}=-378 b_9\, Z^{6-k}A_*,\\
 Q_{\rm lo}(\mathbf0,0)&=30b_5 .
 \end{aligned}
\]
These statements survive arbitrary integral specialization,
including repeated factors and shared upper and lower shifts.
\end{lemma}
\begin{proof}
Use upper list $2h,b_1,\ldots,b_{k-1}$ with
$\sum b_i=(k-2)h$ and all but the last $b_i$ independent.
The lower list is its reflection. The upper factors are distinct
as forms and none is a lower factor. Indeed an upper-lower
coincidence would force the sum of two upper forms to be $2h$,
which is not an identity in these variables. Subtract the
congruences \eqref{eq:weightblock8} modulo $A_*$ for the two
weights after multiplying the lower-weight congruence by $Z^2$.
This gives $D_*G\equiv0\bmod A_*$. Evaluation at each upper
root and cancellation of the nonzero value of $D_*$ shows
$A_*\mid G$. Each division translates the root to zero and
divides by the index variable. A factor already removed is
nonzero on every remaining generic hyperplane, so all factors
can be removed successively. At rank five the construction of
$Q_{\rm hi}$ from Dougall contains $Y+h$ explicitly. Thus
$Z\mid G$ as well, and this is a distinct factor universally.
All divisions are made before specialization.

The divisor is homogeneous of degree six. Its quotient therefore
has constant coefficient given by $[Y^6]G(\mathbf0,Y)$.
At zero parameters the two difference equations give primitives
$B'''/2$ and $B^{(5)}/24$ up to constants. The required coefficient is
\[
             (3\binom93-5\binom95)b_9=-378b_9.
\]
For $Q_{\rm lo}(0,0)$ the universal $T_*$ has order three
at infinity relative to $D_*$. Indeed the first two centered
moments agree and the cubic difference is not identically zero,
as seen by choosing centered upper entries $1,1,-2$ and the
rest zero, with $h=1$. The degree-five identity of
Theorem~\ref{thm:weightgap8} now gives $30b_5$, without
requiring that coefficient to be nonzero. All asserted relations
specialize with the same total homogeneous components.
\end{proof}

\begin{theorem}\label{thm:offsets12}
Suppose $m\ge3$, $\ell>0$ and $\mathcal B(r)$ holds.
Then \eqref{eq:end} has a transfer precisely in the following
situations, always with every $\epsilon_i\in\{0,1\}$.
\begin{enumerate}
\item $T\propto H_0$ and the signed multiset test of
Theorem~\ref{wt:criterion} holds.
\item $m=3$, $T$ is not proportional to $H_0$, and deletion of
$E=\gcd(A,D,H_0)$ gives the reflected rank $k=5$ or $6$ of
Theorem~\ref{thm:gapthree}. Write $A_*=A/E$,
$H_0/E=Z^{k-5}(aZ^2+b)$. Both polynomial tests must hold,
\[
             C\mid aZ^2+b,\qquad C\mid Z^{6-k} A_* .
\]
\end{enumerate}
The divisibilities are in the index with multiplicity.
In particular $\ell\le2$. All affirmative cases work at every
$p\ge5$ with integral data and an integral overconvergent pair,
the primitive divisible by $p^3$. For integer data these tests
also characterize transfer simultaneously at all such primes.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:bigshift12} reduces to offsets zero and one.
In those offsets the original problem is equivalent to the
zero-offset problem of weight $H_0$ with primitive divisible
by $C$. This is the identity $c_k=C(k)c_k^0/C(0)$ and
homogeneous scaling. The first case and the exclusion of every
other case for $m\ge4$ follow from Theorem~\ref{wt:criterion}.
For $m=3$ apply Theorem~\ref{thm:gapthree}. In the nonproportional
reduced ranks three and four we have $n=1$ or $2$. Indeed in
rank three $n=3$ makes $T_*$ constant, and in reflected rank
four the odd difference of degree at most three would be
proportional to $Z$ if its cubic term vanished. In the two
remaining orders the normalized primitive has nonzero constant
$3b_3$ or $-6b_3$. It cannot be divisible by $C$, by the same
generic ray argument as in Theorem~\ref{wt:criterion}.

In the reflected ranks five and six both multiplier and primitive
are unique by Theorem~\ref{thm:gapthree}. Restoring the common
factors leaves the primitive unchanged. It equals
\[
          Q_*=(aZ^2+b)Q_{\rm lo}+aG .
\]
Its first homogeneous part is $30 b_5(aZ^2+b)$ since
$\deg b=\deg a+2$ when $b\ne0$ and $G$ starts in degree six.
Divisibility by homogeneous $C$ forces the first polynomial
test. After subtracting that multiple of $C$, divisibility of
$aG$ in its first possible degree forces the second test by
Lemma~\ref{lem:difference12} and $b_9\ne0$. Here a nonzero
parameter polynomial $a$ shares no index factor with monic $C$.
Conversely those two tests give divisibility of $Q_*$ by $C$
by the full lemma. Division by each linear factor through
translation preserves integrality, overconvergence and the
factor $p^3$. The same argument at five gives necessity for
simultaneous transfer of integer data.
\end{proof}

For example in a reflected rank-six system choose any upper
entry $u$ and put $c=u-h$. Shift exactly that entry by one
and take $\Omega=Z(Z-c)$. Then $C\Omega=Z(Z^2-c^2)$.
Whenever no common deletion occurs and the weight is not
telescoping, the two tests reduce to divisibility by $Z+c$.
They also explain why an unrelated common factor inserted in
both lists can obstruct an endpoint even when cancellation
preserves an identity for the sums.

\subsection{What the power-sum interpretation asserts}
For $T$ of index degree $r-n$ the first $n-1$ power sums
agree by Newton's identities. The ideal Prouhet--Tarry--Escott
condition in \eqref{eq:idealPTE} is precisely $n=r$.
A solution to that Diophantine problem supplies data for a
transfer. The classification does not construct ideal solutions
in arbitrary rank. Integer reflection in a particular list of
examples is not a proof of reflection for all ideal solutions.
Likewise the eigenrow interpretation of a scalar functional for
a specialized Frobenius matrix would require a separate
identification of that matrix. None is used in the endpoint
proofs here.

\section{Removing the dependence on the rank}
\label{sec:sparse13}

The necessary conditions admit a test which is uniform in the
number of parameters, the ambient rank, all multiplicities and the
degree of the weight. The main point is that a comparison with a
smaller index is also possible when the weight has the smaller gap.
This leaves only one unusable index in a long interval.

\begin{lemma}\label{lem:interval13}
Use the zero-offset hypotheses of Section~\ref{sec:weights8}.
Let $p\ge5$, $m\ge3$, $m\ne n$, $t=\min(m,n)$ and $u=\max(m,n)$.
If transfer holds, then $b_j=0$ at every odd index satisfying
\[
              t<j<m+n-1,\qquad j\ne u.
\]
\end{lemma}
\begin{proof}
Normalize on a generic ray as in Theorem~\ref{thm:weightgap8}.
The removal of parameter poles in that proof used only $m\ne n$.
The normalized weight is monic of total degree $l=r-m$ and
$[Y^{r-n}]T=\tau z^n$ with $\tau\ne0$. Put $F=Pe^R-1$.
Since $D=A-T$, equation~\eqref{eq:weightblock8} gives
$\Omega F\equiv TQ\bmod A$. Taking degrees below $r$ yields
$F^{[i]}=0$ for $i<m$, as $T$ and $A$ are homogeneous of degree
$r$. In particular $P(0)=1$. For $j\ge m$ we have
\begin{equation}\label{eq:interval13}
    \Omega F^{[j]}\equiv TQ^{[j-m]}\pmod A.
\end{equation}
This is a polynomial congruence, obtained by taking total degree
$l+j$ before passing to the quotient.

For $j>n$ the $Y$-degree of $F^{[j]}$ is at most $j-n$, and
\[
 [Y^{j-n}]F^{[j]}=(-1)^{n-1} n\binom jn b_j\tau z^n.
\]
Indeed each summand in $R$ has parameter order at least $n$.
A product with a second copy of $R$ or with $P-1$ has strictly
larger parameter order. A term of $P$ alone cannot contribute to a
positive power of $Y$. The assertion now follows by taking the
$n$th moment in $R_j$. For $j>m$ we also have
\[
 [Y^{j-m}]Q^{[j-m]}=(-1)^{m-1} m\binom jm b_j .
\]
To see this, set $z=0$ in \eqref{eq:weightpole8}. Then
$Q(0,Y)$ is $(-1)^{m-1}B^{(m)}(Y)/(m-1)!$ up to a constant.
The constant drops out since $j>m$. We use the two formulas separately before combining them.

If $n<j<m$, the first coefficient must vanish by the order of $F$.
If $m<j<n$, then $F^{[j]}=P^{[j]}$ because $R$ has parameter
order at least $n$. The right side of \eqref{eq:interval13}
has $Y$-degree at most $r-n+j-m<l$. The left side has degree
$l$ if $P^{[j]}\ne0$. Since $l<r$, the congruence is an equality.
It forces $P^{[j]}=0$, then $Q^{[j-m]}=0$ since $T\ne0$.
The second coefficient must therefore vanish.

Finally let $u<j<m+n-1$. Both sides have index degree at most
$r+j-m-n<r$, so again they agree as polynomials.
If $b_j\ne0$, comparison at the indicated degree and cancellation
of $j b_j\tau z^n$ gives
\[
       (-1)^{n-1}\binom{j-1}{n-1}=(-1)^{m-1}\binom{j-1}{m-1}.
\]
Successive binomial coefficients increase strictly up to the middle
and the row is symmetric. Hence $n=m$ or $n+m=j+1$, both impossible.
At $j=u$ one of the two positive powers used above is zero.
Our assertion deliberately leaves out this index.
\end{proof}

\begin{theorem}\label{thm:sparse13}
For a fixed prime $p\ge5$ assume
\begin{equation}\label{eq:sparse13}
 b_3 b_5 b_7 b_9\ne0,\qquad
 \#\{j\text{ odd}\mid t<j<2t,\ b_j\ne0\}\ge2
                    \quad\text{for each integer }t\ge4 .
\end{equation}
Then the classifications of
Theorems~\ref{thm:highclass}, \ref{thm:weightgap8},
\ref{thm:fiveweight8}, \ref{thm:offset8}, \ref{wt:criterion},
\ref{thm:gapthree} and \ref{thm:offsets12} hold at $p$ in every rank, with their other hypotheses unchanged.
In particular, \eqref{eq:sparse13} replaces regularity,
$\mathcal B(r)$ or the stated list of nonzero coefficients. For $p\ge11$ it suffices to
check $b_3$ and the following finite list of pairs, omitting
duplicates:
\[
 b_{2t_i-3}\,b_{2t_i-1}\ne0,\qquad
       t_i=3+2^i,\quad i\ge0,\quad 2t_i<p.
\]
There are $O(\log p)$ indices. For $p=5,7$ no checks are needed.
\end{theorem}
\begin{proof}
First let both orders be at least four. If they are unequal,
$m+n-1\ge2t$. Of the two nonzero indices in $(t,2t)$ at most
one can be $u$. The other contradicts Lemma~\ref{lem:interval13}.
If $m=n$, subtract the leading multiple as in
Theorem~\ref{thm:weightgap8}. The new weight
$\tau_0\Omega-a_0 T$, if nonzero, still admits transfer with the
same multiplier and has gap $m'>m=n$. The unequal case excludes it.
This leaves proportionality.

For $m\ge4$ and $n=1,2$, use $3$ in the first case of the lemma.
For $n=3$ use $5$ if $m>5$ and again $5$ if $m=4$, since then
$5<4+3-1$. At $m=5,n=3$, the leading comparison gives $30b_5$
as before, and the reflected calculation uses only indices through
nine. This completes the argument at gaps at least four.
For $m=n=3$ the subtraction of Proposition~\ref{wt:three} either
ends the argument or gives a weight with gap greater than three,
already treated. For $m=3$ and $n\ne3$ the proof of
Theorem~\ref{thm:gapthree} uses degrees $3,5,7,9$ only.
In particular the exclusion of $n>5$ uses $5$ even for
arbitrarily large $n$. At the endpoint, Lemmas~\ref{wt:odd},
\ref{lem:bigshift12} use no nonvanishing assumption at specified
indices. The two divisibility tests use $b_5,b_9$.
This accounts also for cancellations, since the same comparison
applies to every reduced rank.

For clarity, consider the unweighted specializations. With no
offset the gap equals the rank, so proportionality means
\eqref{eq:idealPTE} and the only extra rank above three is five.
With a nonempty list of unit offsets and $m\ge4$,
Theorem~\ref{wt:criterion} gives $T\propto C$. Thus $C$ divides
both products, and the two reduced products differ by a nonzero
constant in $Y$. They have disjoint roots. For two shifts the
signed reflection of the reduced lists therefore takes each
upper entry to a lower entry with its full multiplicity.
On writing $Z=Y+(u+w)/2$, their constant difference is sent
to itself times $(-1)^{m+1}$ under $Z\mapsto-Z$. Hence $m$ is
odd. Conversely these conditions give precisely the signed test.
This recovers Theorems~\ref{thm:highclass} and \ref{thm:offset8}
without invoking any large-index tests from their original proofs.

It remains to prove that the stated list suffices. The primes
$5,7$ are regular. Suppose $p\ge11$. By Lemma~\ref{lem:allfive},
the residues $1-j\equiv0,2,4\bmod(p-1)$ always work, since
$\mathcal B_2=1/6$ and $\mathcal B_4=-1/30$. For
$(p+1)/2\le t\le p-3$, take $j=p-2,p$. For $t=p-2$ take
$p,2p-5$, and for $t=p-1$ take $p,2p-3$. All these pairs lie
strictly between the two endpoints. For $t\ge p$ the interval
contains at least $p-1$ consecutive integers, so one may use
the two odd classes $j\equiv1,-1\bmod(p-1)$.

For $4\le t<(p+1)/2$ choose $i$ with $t_i\le t<t_{i+1}$.
Since $t_{i+1}=2t_i-3$, both $t_{i+1}$ and $t_{i+1}+2$ lie
strictly between $t$ and $2t$. These are the two indices tested
at $t_i$ and both are less than $p$. The first two pairs are
$(5,7)$ and $(7,9)$. This proves all of \eqref{eq:sparse13}.
\end{proof}

\begin{corollary}\label{cor:large13}
For every prime $p\ge5$, if $m\ge\max(6,p-9)$ in the zero-offset
problem, transfer is equivalent to proportionality. More generally
for $p\ge11$ it suffices that $m>J$ for one odd $J\ge(p+1)/2$
with $b_J\ne0$. The explicit bound needs no assumption about
irregular branches. At the same
effective gaps and with positive total upper offset as in
Theorem~\ref{thm:offsets12}, only the first case of that theorem
can occur and it remains sufficient.
\end{corollary}
\begin{proof}
The primes $5,7,11,13,17,19$ are regular, as is seen from
the even Bernoulli numbers of indices $2$ through $16$,
\[
 1/6,\ -1/30,\ 1/42,\ -1/30,\ 5/66,\ -691/2730,\
 7/6,\ -3617/510 .
\]
These follow successively from $\sum_{i=0}^v\binom{v+1}i
\mathcal B_i=0$ for $v>0$, and only indices at most $p-3$
are to be used for each prime.
For $p\ge23$ take $J=p-10\ge(p+1)/2$. Its coefficient
is nonzero by $\mathcal B_{10}=5/66$. For any allowed $J$,
if $n<J$ the index $J$ lies strictly between $n$ and $m$,
contradicting Lemma~\ref{lem:interval13}. Otherwise both orders
are at least $(p+1)/2$, where the two indices used in the proof
above exist unconditionally. The same is true after subtraction in the
equal case. Sufficiency follows by telescoping. For offsets first
exclude entries greater than one by Lemma~\ref{lem:bigshift12},
then apply the zero-offset assertion to $H_0$.
The proportional endpoint test in Theorem~\ref{wt:criterion}
holds for every $p\ge5$.
\end{proof}

\subsection{An exact certificate for all ranks at small primes}

\begin{corollary}\label{cor:range13}
For each of the $6540$ primes $5\le p\le65535$, the conclusions
of Theorem~\ref{thm:sparse13} hold unconditionally in every rank.
\end{corollary}
\begin{proof}
We give the finite calculation and the checks needed to reproduce it.
For $p\ge11$, let $j$ run over the distinct indices just specified,
put $a=j-1$ and set
\[
 S_v=\sum_{x=1}^{p-1}x^{-v},\qquad
 T_1=S_a,\qquad T_2=\sum_{\substack{1\le x<p^2\\p\nmid x}}x^{-a}.
\]
Here $0<a<p-1$ and $v_p(a)=0$. By
Proposition~\ref{prop:branches12} it suffices to show either
$T_1\not\equiv0\bmod p^2$ or $T_2\not\equiv0\bmod p^4$.

\smallskip\noindent\emph{First calculation.}
For $q=p^2$, set $I_1=1$ and, in increasing order,
$I_x=-\lfloor p/x\rfloor I_{p\bmod x}\bmod p$ for $1<x<p$.
This is an inverse of $x$ modulo $p$ by Euclidean division.
Then $v_x=I_x(2-xI_x)\bmod q$ is an inverse modulo $q$ since
$1-xv_x\equiv(1-xI_x)^2$. Put $w=v_x^2\bmod q$. Add $w$ for
$j=3$. Starting at $z=w$, add $wz,w^2z$ for the current pair,
then square $z$ modulo $q$ to pass to the next pair. Indeed
$z=w^{2^i}$ at step $i$, and $2t_i-3=3+2^{i+1}$.
Reduce the sums modulo $q$. This gives $T_1$ for every pair.

\smallskip\noindent\emph{Independent calculation by integer carries.}
This is the classical Bernoulli congruence in the half-length
form of Harvey~\cite[\S2, (2)--(4)]{Harvey}. We include the
derivation to specify the sign. Put $k=p-j$, even with $2\le k\le p-3$. Choose a generator $g$
modulo $p$ by checking $g^{(p-1)/d}\ne1$ for each prime divisor
$d$ of $p-1$. Set $c(x)=\lfloor gx/p\rfloor$. The residues
$gx-pc(x)$ permute $1,\ldots,p-1$. Expand their $k$th powers
modulo $p^2$ and sum. Using
$\sum x^k\equiv p\mathcal B_k\bmod p^2$ gives
\[
 (g^k-1)\mathcal B_k\equiv
       k g^{k-1}\sum_{x=1}^{p-1}x^{k-1}c(x)\pmod p.
\]
By Lemma~\ref{lem:allfive}, $T_1/(pa)\equiv-\mathcal B_k/k$.
Consequently
\[
 (g^k-1)T_1/p\equiv
       -a g^{k-1}\sum_{x=1}^{p-1}x^{k-1}c(x)\pmod p.
\]
This determines $T_1\bmod p^2$ since $g^k\ne1\bmod p$ and
$p\mid T_1$. For $x=g^i\bmod p$, $0\le i<(p-1)/2$, pair $x$
with $p-x$. Their combined term is
$(g^{k-1})^i(2c(x)-g+1)$ because $k-1$ is odd.
Evaluate by Horner's rule.

\smallskip\noindent\emph{Short second calculation.}
If $T_1\equiv0\bmod p^2$ then $k\ne2$ by the unit $\mathcal B_2$.
Thus $p-1\nmid a+2$ and $S_{a+2}\equiv0\bmod p$.
Replacing $x$ by $p-x$ in $S_{a+1}$ gives
\[
 2S_{a+1}\equiv-(a+1)pS_{a+2}\equiv0\pmod {p^2}.
\]
Expand $(x+py)^{-a}$ for $0\le y<p$ and sum modulo $p^4$.
For $d=1,2,3$ one has $p\mid\sum_y y^d$.
For $d=1$ use also $p^2\mid S_{a+1}$, and for $d=2$ use
$p\mid S_{a+2}$. Hence $T_2\equiv pT_1\bmod p^4$.
It suffices to repeat the short sum $T_1$ modulo $p^3$.

\smallskip\noindent\emph{Results.}
Trial division lists $6538$ primes from $11$ through $65535$.
The two first calculations agree in all $180810$ tests.
Exactly $19$ require the second calculation. Here are their
residues $v=T_1/p^2\bmod p$, the only entries at which
the first calculation does not suffice.
\[
\begin{array}{rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
p&j&v&p&j&v&p&j&v\\\midrule
37&5&6&877&9&90&16843&3&13520\\
67&9&25&3989&2053&3701&17191&261&10670\\
149&19&115&8369&21&7387&19079&69&7517\\
311&19&184&9311&11&8505&33149&261&24840\\
347&67&138&9883&261&8909&42019&11&10059\\
401&19&297&10133&19&936&&&\\
433&67&214&14401&1029&2999&&&\\
\bottomrule
\end{array}
\]
For example the irregular pair $(37,5)$ gives $T_1=8214\bmod
37^3$, hence $v=6$ and $v_{37}(L_5)=1$. All displayed residues
are nonzero. Theorem~\ref{thm:sparse13} completes the proof.
\end{proof}

The two implementations are \texttt{windows13.cpp} and
\texttt{voronoi13.cpp}. In the former, reduced products are
below $p^4<2^{64}$, and sums of unreduced products are below
$p^5<2^{80}$ in unsigned 128-bit accumulators. For $0\le x<2^{64}$
the estimate $\lfloor x\lfloor 2^{64}/q\rfloor/2^{64}\rfloor$
misses $\lfloor x/q\rfloor$ by at most one from below.
The latter program uses the same estimate with $2^{46}$ and
divisor $p$ on Horner steps below $p^2+3p$. The intermediate
product is less than $(p+3)2^{46}<2^{63}$.
The script \texttt{verify13.py} independently checks the index
coverage and computes each exceptional second sum twice, directly
and by pairing $x,p-x$. The bound $65535$ is an implementation
choice. No conclusion about the untested coefficients or a possible
zero at an untested prime is needed for this finite certificate.

\subsection{An unconditional interval from the Voronoi congruence}\label{s:band14}
For $p\ge11$ put $I_p=\{a\in\mathbb Z:p/6<a<p/4\}$ and
$L_p=\#I_p=\lfloor p/4\rfloor-\lfloor p/6\rfloor$.
Here $L_p$ denotes an integer.
\begin{lemma}\label{l:band14}
Every block of $L_p$ consecutive odd indices starting at an odd
$j\ge3$ contains an index $s$ with $b_s\ne0$.
\end{lemma}
\begin{proof}
The interval contains an integer for $p=11$ and for $p>12$.
Suppose $b_s=0$. By Lemma~\ref{lem:allfive} there
is an even $k$ between $2$ and $p-3$ congruent to $1-s$ modulo
$p-1$, with $p\mid\mathcal B_k$. The carry identity above used
only invertibility of the multiplier up to the last division. Hence
$\sum_{x=1}^{p-1}x^{k-1}\lfloor ax/p\rfloor=0$ in $\mathbb F_p$
for each $a=3,4,6$. Pair $x$ with $p-x$. The coefficient for
$1\le x<p/2$ is $2\lfloor ax/p\rfloor-a+1$. Subtract the
expressions for $3$ and $4$ from that for $6$. The constants
cancel. The remaining step function divided by two jumps by
one at $p/6$, by minus one at $p/4$, and by zero at $p/3$.
This is the short interval in Vandiver's classical congruence.
Thus $\sum_{x\in I_p}x^{-s}=0$ modulo $p$. If this holds for
$s=j+2i$, $0\le i<L_p$, then $(x^{-j})_{x\in I_p}$ is in
the kernel of the Vandermonde matrix $((x^{-2})^i)_{i,x}$.
Distinct members of $I_p$ are neither equal nor opposite modulo
$p$. The matrix is invertible, a contradiction.
\end{proof}

\begin{theorem}\label{t:band14}
In the zero-offset setting of Lemma~\ref{lem:interval13},
$p\ge11$, take $m\ge3$. If $m\ne n$, put $u=\max(m,n)$.
Transfer is impossible for $u\ge4L_p+2$.
More precisely it is impossible as soon as one of the two
open intervals $(t,u)$ and $(u,m+n-1)$ contains $L_p$ odd
indices, where $t=\min(m,n)$. In particular for
$m\ge4L_p+2$ transfer is equivalent to proportionality.
The same improvement of the bound in Corollary~\ref{cor:large13}
applies at positive offset, with $m$ the effective gap.
\end{theorem}
\begin{proof}
In each indicated interval all odd indices are zeros by
Lemma~\ref{lem:interval13}. Apply Lemma~\ref{l:band14}.
The entire open interval $(t,m+n-1)$ contains $u-2$ consecutive
integers. For $u\ge4L_p+2$ it includes at least $2L_p$ consecutive
odd indices, and at most one of them is $u$. Of two disjoint
blocks of length $L_p$ one avoids this index. This excludes
unequal gaps. For equal gaps, subtract the leading multiple as
in the proof of Theorem~\ref{thm:sparse13}. A nonzero remainder
would have larger gap, which has just been excluded.
Proportionality suffices by the telescoping identity.
As in Corollary~\ref{cor:large13}, apply the result to $H_0$
after excluding shifts greater than one, then apply the exact
endpoint test. Since $4L_p+2\ge6$, no gap-three exception enters.
\end{proof}
This gives a bound $p/3+O(1)$ in place of $p+O(1)$, and also
treats unequal gaps with just one large order. A direct check
of the implication and the interval lengths is in \texttt{band14.py}.

\subsection{An independent estimate for unbalanced orders}
The following application is relative to the preprint of Luo
\cite[Theorem 5.1]{Luo14}. Use upper density relative to the
primes. Fix distinct orders as above. For $J=u-1$ sufficiently
large and $t\le c_* J$, where $c_*$ is the absolute constant
of that theorem, the set of primes allowing such a transfer
has upper relative density $O(\log(2J)/J)$. All data other than
the orders may vary subject to the same hypotheses.

Indeed discard the finitely many $p\le J+2$. For every odd
$t<j\le J$, $j\ge3$, Lemma~\ref{lem:interval13} gives $b_j=0$,
so $\mathcal B_{p-j}/j=0$ modulo $p$ by
Lemma~\ref{lem:allfive}. Apply the cited theorem with lower
cutoff $t$, no omitted indices, affine subspace the origin,
and dimension parameter one. This proves the estimate. It
does not exclude a particular irregular prime in the residual band.

\subsection{Allowing one missing moment}\label{s:wr15}
The exceptional index $u$ in Lemma~\ref{lem:interval13} can split a
long interval into two shorter ones. A Wronskian of translates
prevents a loss of a factor two in the asymptotic bound.
We use ordinary derivatives in characteristic $p$ only at
degrees strictly less than $p$.

\begin{lemma}[A coefficient gap in a product over an interval]\label{l:wr15}
Let $I=[a,b]\cap\mathbb Z$ be nonempty with $1\le a\le b<p/2$.
Write $D=2\#I$, $R(X)=\prod_{x\in I}(X^2-x^2)$ over $\mathbb F_p$.
Suppose $R=U+V$ with $\deg U=m<n=\operatorname{ord}_0 V$
and both summands nonzero. For each positive integer $k$ satisfying
$D+2k<p$ and $2b+k<p$,
\[
                     k(n-m)\le D-n+2k^2+3k .
\]
\end{lemma}
\begin{proof}
Put $A(X)=(X-b)(X+a)$, $B(X)=(X-a+1)(X+b+1)$.
Cancellation of successive linear factors gives
$A(X)R(X+1)=B(X)R(X)$. For $0\le j\le k$ define
\[
 C_j(X)=\prod_{i=0}^{j-1} A(X+i)
          \prod_{i=j}^{k-1} B(X+i),\qquad V_j=C_j(X)V(X+j).
\]
All $C_j(X)R(X+j)$ equal the same polynomial $P=C_0 R$
of degree $D+2k$. Thus $V_j-V_0$ has degree at most $m+2k$.

These $k+1$ polynomials $V_j$ are independent. Divide by $P$.
The resulting translates of $V/R=1-U/R$ have a pole because
$0\ne U$ has degree less than $D$ and $R$ has distinct roots.
Represent the poles by integers in $[-b,b]$ and take the smallest
one $c$. In a nontrivial dependence take the largest shift $j$
occurring. Its pole at $c-j$ occurs in no earlier term. The
representatives in $[-b-k,b]$ do not collide modulo $p$ by the
hypothesis on $b$. This proves independence.

Let $W$ be their Wronskian, with derivatives of orders zero
through $k$. It is nonzero. Indeed choose a basis of their span
with distinct degrees by elimination. The leading determinant
is the product of leading coefficients times the Vandermonde
in the degrees, since falling powers are monic. The degrees
are distinct modulo $p$. Replacing the last $k$ columns by
differences and then reducing these to distinct degrees gives
\[
 \deg W\le D+2k+k(m+2k)-k(k-1)/2-k(k+1)/2 .
\]
Here the last subtraction is the sum of derivative orders.
Column $j$ in the original matrix is divisible by
$(X+j)^{\max(0,n-k)}$. The points are distinct. Consequently
$\deg W\ge(k+1)(n-k)$. Combining the two bounds proves the lemma.
\end{proof}

\begin{theorem}[Uniform exclusion with one exception]\label{t:wr15}
For $p\ge11$ let $L=L_p$ as in Lemma~\ref{l:band14}. Let $k\ge1$
satisfy $2L+2k<p$, $2\lfloor p/4\rfloor+k<p$ and set
\[
 B_k=L+\left\lfloor\frac{2L+2k^2+k-2}{2(k+1)}\right\rfloor .
\]
In any string of $B_k+1$ consecutive odd indices starting at an odd $s\ge3$,
at least two coefficients $b_s$ are nonzero.
In the setting of Theorem~\ref{t:band14}, unequal orders are
therefore impossible for $\max(m,n)\ge2B_k+4$. Proportionality is
necessary and sufficient at zero offset for $m\ge2B_k+4$.
At positive offset the first case of Theorem~\ref{thm:offsets12}
is then the only possibility at the effective gap, with its
endpoint conditions.
\end{theorem}
\begin{proof}
Suppose a string of length $M>L$ contains at most one nonzero
coefficient. Write the indices from largest $s$ downwards, and set
$T_i=\sum_{x\in I_p}x^{-s}(x^2)^i$ for $0\le i<M$.
By Lemma~\ref{l:band14} and its proof these sums vanish except
possibly at a single position $j$. Every consecutive $L$ sums
cannot vanish together, by the same Vandermonde argument, since
the initial weights are nonzero. Hence $T_j\ne0$ and
$M-L\le j\le L-1$.

Write $R(X)=\sum_{v=0}^L c_v X^{2v}$ for the product over $I_p$.
For $0\le i<M-L$ we have
$\sum_{v=0}^L c_v T_{v+i}=0$, by evaluating $R$ on $I_p$.
Only $c_{j-i}T_j$ can contribute. It follows that every
coefficient $c_v$ with $j-M+L+1\le v\le j$ vanishes.
Splitting at that gap gives the preceding lemma with
$m\le 2(j-M+L)$ and $n\ge2(j+1)$. Both pieces are nonzero
since $c_0c_L\ne0$. Thus $n-m\ge2(M-L+1)$ and
$n\ge 2(M-L+1)$. Substitution gives
\[
       2(k+1)(M-L+1)\le2L+2k^2+3k,
\]
equivalently $M\le B_k$. Finally the open interval of
Lemma~\ref{lem:interval13} contains $u-2$ consecutive integers,
hence at least $B_k+1$ odd indices for $u\ge2B_k+4$. At most one
can be exceptional. Subtract the leading multiple at equal
orders and apply the positive-offset reduction exactly as in
Theorem~\ref{t:band14}. This proves all assertions.
\end{proof}
One may take $k=\lfloor\sqrt L\rfloor$ since $L\le p/12+1$ and
$2L+2\sqrt L<p$, $p/2+\sqrt L<p$ for $p\ge11$. The sufficient gap
is now $p/6+O(\sqrt p)$. For a given prime take the smaller
of this bound and the one in Theorem~\ref{t:band14}.
This argument uses neither the density preprint nor regularity.

\subsection{An all-rank certificate from the short interval}\label{s:cert16}
The interval argument shortens the finite calculation. A vanishing
short sum is inconclusive, so we keep every such entry for a lift.

\begin{corollary}\label{c:cert16}
For all $78\,496$ primes $5\le p\le1\,000\,000$, the conclusions of
Theorem~\ref{thm:sparse13} hold in every rank with the remaining
hypotheses of that theorem.
\end{corollary}
\begin{proof}
Use regularity at $5,7$. For the other primes form the set
\[
 J_p=\{3\}\cup\bigcup_{i\ge1,\,2^i+6<p}\{3+2^i,5+2^i\}.
\]
These are the tests of Theorem~\ref{thm:sparse13}, since
$2t_{i-1}=6+2^i$. All indices are odd and less than $p$.
For $x\in I_p$ put $v=x^{-1}\bmod p$, $u=v^2$, $y=vu$. The
following recurrence specifies the calculation, starting all sums at zero.
\begin{enumerate}
\item For each $x$ add $y$ to $S(3)$ and initialize $z=u$.
For $h=2,4,8,\ldots$ while $h+6<p$ add $yz$ and $yzu$
to the two slots for $h+3,h+5$, respectively, then replace
$z$ by $z^2$. Keep the repeated index seven in two separate
slots and compare them before discarding the duplicate.
\item Reduce all slots modulo $p$. Since $z=v^h$, the entry
$S(j)$ is $\sum_{x\in I_p}x^{-j}$. By the proof of
Lemma~\ref{l:band14}, $S(j)\ne0$ implies $b_j\ne0$.
For each zero evaluate $T=\sum_{x=1}^{p-1}x^{1-j}\bmod p^3$
using inverses and repeated squaring. A nonzero residue modulo
$p^2$ suffices by the proof of Corollary~\ref{cor:range13}.
\item When $T=0\bmod p^2$, check $p-1\nmid j+1$ and repeat the
calculation modulo $p^3$ with the shorter expression
\[
 \sum_{x=1}^{(p-1)/2}x^{1-j}\left(2+(j-1)\frac p x+
                  \binom j2\frac{p^2}{x^2}\right).
\]
This is the expansion of the paired terms at $x,p-x$.
The argument for $T_2$ above gives $T_2\equiv pT\bmod p^4$.
\end{enumerate}
Trial division through the square root gives $78\,494$ primes
from $11$ onwards. There are $2\,797\,102$ distinct pairs,
$91$ zero short sums and $25$ zeros modulo $p^2$ in the second
step. The first nineteen final triples $(p,j,T/p^2\bmod p)$
are exactly the table following Corollary~\ref{cor:range13}.
The remaining six are
\[
\begin{array}{rrr@{\qquad}rrr}
104173&4101&52725&206021&21&75751\\
329297&16389&99456&333419&2053&254408\\
389447&35&258607&825947&1029&43026
\end{array}
\]
Both evaluations of each of the $25$ residues agree and none
vanishes. This verifies all required nonvanishings.
\end{proof}

\paragraph{Independent arithmetic checks.}
The device calculation used the PrimeLabCUDA 2.0.0 wheel sieve
in one batch on an NVIDIA GeForce RTX 3050 6GB Laptop GPU,
with no fallback and a separate trial-division check. The moment
kernel used one block of 128 threads per prime in 307 batches
of at most 256 active blocks. It evaluated $v=x^{p-2}$.
On the CPU prefix products $P_i=\prod_{a\le x\le i}x$,
$a=\min I_p$, $P_{a-1}=1$, were inverted backwards from
$P_{\max I_p}^{p-2}$, using $x^{-1}=P_{x-1}/P_x$ and
$1/P_{x-1}=x/P_x$. Every inverse passed multiplication by $x$. The CPU list was
also sieved by crossing out multiples from the square of each prime.
For the second entry the CPU grouped powers as $v^5v^h$ and the
device as $(v^3v^h)v^2$.
Reduced factors are below $p$ and sums of residues are below
$p^2<2^{40}$. Both calculations used the high half of the
product with $\lfloor2^{64}/p\rfloor$ as in the previous
certificate. The higher lifts used arbitrary precision.

For comparison, write each prime and its forty slots in decimal,
separated by commas, in increasing prime order with one LF after
each row. Use the index three first, then both slots at each
successive $h$, including the duplicate, padding on the right
with zeros. The common SHA-256 digest is
\begin{center}\footnotesize\ttfamily
c34cb560afabdcdb92284c38051e2d55756117733824f7c68364c29080e06a2d
\end{center}
The recurrence and the exceptional residues specify the calculation
independently of the digest. No conclusion at larger primes follows
from this finite certificate.

\subsection{Testing only the gaps left by irregular indices}
\label{s:cover17}
The sparse list works well when no test fails. A single failed
test on this list need not have any effect on the classification.
We give an adaptive alternative. Its input consists of classical
irregular indices and optional higher congruences.
For $p\ge11$ form
\[
 R=\{p-k:2\le k\le p-3,\ k\ \mathrm{even},\
                         p\mid\mathcal B_k\}.
\]
Delete any elements for which a higher lift has certified $b_j\ne0$.
Keep the name $R$ for the residual set. Put $i=\#R$ and let $g$
be the longest run in $R$ with step two, taking $g=0$ for the empty
set. Write $m_p=\min(2i+4,4g+4)$.

\begin{theorem}[An adaptive all-rank certificate]\label{t:adapt17}
For $4\le t\le (p-1)/2$ let $J(t)$ be the first two odd integers
strictly greater than $t$ outside $R$, allowing odd integers above $p$
when forming this auxiliary pair. The conclusions of
Theorem~\ref{thm:sparse13} follow if
\[
 R\cap\{3,5,7,9\}=\varnothing,\qquad
 \max J(t)<2t
\]
where the second condition is imposed only for $4\le t<m_p$,
$t\le(p-1)/2$, for which at least one of the first two odd
integers strictly greater than $t$ belongs to $R$.
In particular the tested range in $t$ is bounded independently of
$p$ for any collection with bounded runs of irregular indices.
\end{theorem}
\begin{proof}
For clarity the number of odd integers strictly between $t$ and
$2t$ is $\lfloor t/2\rfloor$. They all lie below $p$ for the
range in question. Every one outside $R$ is certified by
Lemma~\ref{lem:allfive} or a higher lift. For $t\ge2i+4$ at least
two survive by counting. For $t\ge4g+4$ the first $2g+2$ terms
split into two blocks of length $g+1$, each with a survivor.
At smaller $t$ it suffices to inspect the first two odd integers
after $t$. If both survive they already work, including at four
and five. Otherwise the stated test is exactly the requirement
of two certified indices. Above $(p-1)/2$ use the unconditional
pairs in the proof of Theorem~\ref{thm:sparse13}.
\end{proof}

\begin{corollary}[One exceptional set for all large orders]\label{c:density17}
Use Luo's restriction estimate \cite[Theorem~5.1]{Luo14}.
For a large integer $J$, there is one exceptional set of primes
of upper relative density $O(\log(2J)/J)$ outside which all
zero-offset transfers as in Lemma~\ref{lem:interval13} with
$t\le c_*J$ and $u>J$ are impossible. The orders and the parameters
may depend on the prime and $u$ has no upper bound.
\end{corollary}
\begin{proof}
Discard the finitely many $p\le J+2$. A single such transfer
forces simultaneous vanishing of all $b_j$ for odd $c_*J<j\le J$,
$j\ge3$, since $u$ is strictly larger and $m+n-1\ge u$.
By Lemma~\ref{lem:allfive} every corresponding $B_{p-j}/j$
is zero modulo $p$. The cited estimate with empty deletion set,
dimension parameter one and subspace the origin bounds this single
set of primes. There is no sum over the possible orders.
\end{proof}

\subsection{The exact two-successor condition}
A second successful index may in fact lie beyond $2t$. Let $E$
be any set of odd indices at which $b_j\ne0$ is known.
For $t\ge4$ write $a(t)<c(t)$ for the first two members of $E$
strictly larger than $t$, using $+\infty$ for a missing member.
\begin{proposition}\label{p:successors18}
The set $E$ meets
\[
       (t,t+u-1)\setminus\{u\}\qquad\text{for every integer }u>t
\]
if and only if
\[
            a(t)<2t,\qquad c(t)<t+a(t)-1.
\]
Consequently one may replace the count in \eqref{eq:sparse13}
by these two inequalities, retaining the four initial nonvanishings.
For $p\ge11$ include the odd indices with $1-j\equiv0,2,4\bmod(p-1)$
in $E$. It then suffices to test the inequalities at $4$ and at
the members of $E$ between $5$ and $(p-1)/2$.
\end{proposition}
\begin{proof}
Taking $u=t+1$ forces the first inequality. Taking $u=a(t)$
then forces the second because $a(t)$ itself is excluded.
Conversely, if $u\ne a(t)$, the first index works since
$t+u-1\ge2t$. If $u=a(t)$, the second works by hypothesis.
For example, at $t=8$ the pair $13,17$ suffices even if there
is no second known nonzero coefficient below $16$.
Apply Lemma~\ref{lem:interval13} for unequal orders.
Subtraction at equal orders and the low-order cases in the proof
of Theorem~\ref{thm:sparse13} are unchanged. Finally the pairs
in the last part of that proof handle $t\ge(p+1)/2$. Below
this point the two successors are constant from each tested
integer up to but excluding the next, while both upper bounds
increase. This proves the reduction.
\end{proof}
This condition is exact for the interval obstruction alone.
Failure of the test does not imply existence of a transfer.

\section{Reproducibility and scope}
\subsection{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{III/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

The program \texttt{code/depththree.py} derives the rational
rows of Theorems~\ref{thm:quintic43} and~\ref{thm:sextic43}
from the displayed recursions. The programs \texttt{interval.cpp}
and \texttt{lifts.py} regenerate Corollary~\ref{c:cert16}.
The script \texttt{gap15.py} checks the coefficient gap, recurrence
and all cyclic windows of the interval sums for $299$ primes
from $11$ through $2000$. It tests the short interval only.

The script \texttt{weights8.py} tests coefficient comparisons,
reflected sextuples, two offset patterns and power-sum digits.
The script \texttt{classification7.py} checks the symbolic
reductions for the cubic and quintic exceptions, the power-sum
conditions, unit lifts and rational examples.
The script \texttt{primitive.py} tests the division in the falling
factorial basis, the failure of the value-only test, the obstruction
in higher rank and the binomial identity at independent arguments.
It also checks the cubic by substitution. The exact rational interpolation at three, the lift and 240 checks
of both endpoints are in \texttt{three\_beta.py}. The program \texttt{third\_digit.py} adds 273 exact
comparisons, including the two small primes, and checks the cubic
at $37$. The script \texttt{dixon5.py} checks the three
Taylor coefficients of the terminating sums by rational arithmetic,
with a separate test when both values vanish. The program
\texttt{weight8.py} checks the word calculations. The script
\texttt{affine6.py} checks terminating specializations and moving
endpoints using rational products. These sample checks are independent
of the proofs. The finite range in Corollary~\ref{cor:range13}
is computer-assisted. Run \texttt{sh code/replay13.sh} to
regenerate and verify its exact certificate.
The additional script \texttt{check12.py} tests the eliminations,
the sign obstruction and the leading homogeneous piece of the
two-weight primitive by direct finite summation.

\subsection{Limitations and open problems}
Theorem~\ref{thm:collision} treats repeated parameters, and
Theorem~\ref{thm:dixon} gives the exceptional cubic diagonal.
Theorem~\ref{thm:affine} exhibits four systems with moving lower
parameters. Corollary~\ref{cor:classificationfive} settles the unweighted
homogeneous case simultaneously for integer forms. Theorems~\ref{thm:gapthree} and~\ref{thm:offsets12}
extend the study to gap three. Gaps below three, negative offsets,
nonhomogeneous weights and any primes outside the scope of
Section~\ref{sec:sparse13} and the earlier criteria remain
open in general. The two divisibility tests in the exceptional
shifted cases are polynomial tests including multiplicities. It would also be useful to determine
minimal matrix sizes in higher rank and to understand any primes
at which $L_3$ might vanish. The identification of period algebras
in Theorem~\ref{thm:adjoint} leaves the relations among specialized
numbers open. In particular, formal motivic independence would
require a separate argument to imply numerical independence.

\section*{Provenance statement}
The authors used ChatGPT and Codex assistance for mathematical exploration,
computational checks and exposition. The manuscript awaits independent
review of its proofs and of related work.

\end{document}